%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,enumitem}
\usepackage{newtxtext,newtxmath}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{link}{RGB}{21,65,102}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
 bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
 pdftitle={Tight Approximations for Bottleneck Multiple Knapsack and a 1/2-MMS Guarantee under Budget Constraints},
 pdfauthor={Lin Chen, Tingwei Hu, Yuchen Mao, Lili Mei, Guochuan Zhang},
 pdfkeywords={bottleneck multiple knapsack, maximin share, fair allocation, approximation algorithms}]{hyperref}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt,leftmargin=1.9em}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\eps}{\varepsilon}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\loc}[1]{\sref{sec:#1}}
\newcommand{\sect}[2]{\section{#2}\label{sec:#1}}
\newcommand{\sub}[2]{\subsection{#2}\label{sec:#1}}
\newcommand{\ssub}[2]{\subsubsection{#2}\label{sec:#1}}
\newcommand{\topic}[1]{\paragraph{#1.}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\newtheorem{claim}{Claim}
\theoremstyle{remark}

\newcommand{\segmentbox}[3]{\begingroup\setlength{\fboxsep}{0pt}%
 \colorbox{#1}{\makebox[#2pt][c]{\rule[-5pt]{0pt}{17pt}\small #3}}\endgroup}
\newcommand{\barname}[1]{\makebox[80pt][l]{\small #1}}
\definecolor{softblue}{RGB}{197,214,230}
\definecolor{softgreen}{RGB}{222,232,216}
\definecolor{softgold}{RGB}{241,222,186}
\definecolor{softrose}{RGB}{226,202,211}
\definecolor{emptyarea}{gray}{.95}
\title{Tight Approximations for Bottleneck Multiple Knapsack\\[4pt]
  and a $1/2$-MMS Guarantee under Budget Constraints}
\newcommand{\namedauthor}[3]{%
  \href{https://orcid.org/#2}{\textcolor{black}{#1}}\textsuperscript{#3}}
\newcommand{\zjumail}[1]{\href{mailto:#1@zju.edu.cn}{#1}}
\author{%
  \namedauthor{Lin Chen}{0000-0003-3909-4916}{1}\quad
  \namedauthor{Tingwei Hu}{0009-0005-0844-7506}{1}\quad
  \namedauthor{Yuchen Mao}{0000-0002-1075-344X}{1}\quad
  \namedauthor{Lili Mei}{0000-0002-6536-0328}{2}\quad
  \namedauthor{Guochuan Zhang}{0000-0003-1947-7872}{1}}
\makeatletter
\renewcommand{\maketitle}{%
\thispagestyle{plain}
\begingroup\centering
  \vspace*{-42pt}
  {\LARGE\bfseries\setlength{\baselineskip}{19pt}\@title\par}
  \vspace{.55em}
  {\large\@author\par}
  \vspace{.32em}
  {\small\textsuperscript{1}Zhejiang University, Hangzhou, China\qquad
   \textsuperscript{2}Hangzhou Dianzi University, China\par}
  \vspace{.12em}
  {\footnotesize\fontfamily{pcr}\selectfont
   \{\zjumail{chenlin198662},\zjumail{tingweihu},\zjumail{maoyc},\zjumail{zgc}\}@zju.edu.cn
   \qquad\href{mailto:meilili@hdu.edu.cn}{meilili@hdu.edu.cn}\par}
\endgroup}
\makeatother
\begin{document}
\maketitle
\input{introduction}
\input{preliminaries}
\input{arbitrary}
\input{identical}
\input{mms}
\input{ai-use}
\pdfbookmark[1]{References}{refs}
\input{references}
\end{document}

%% file: introduction.tex
\begin{abstract}
The bottleneck multiple knapsack problem asks how to pack indivisible
items to maximize the minimum total profit in any knapsack. Each item
has the same size and profit in every knapsack and may be used at most
once. We give deterministic polynomial-time algorithms that respect
all capacities and guarantee each knapsack at least $1/2$ of the
optimal minimum profit for arbitrary capacities and $2/3$ for
identical capacities. Both ratios are best possible unless
$\mathrm{P}=\mathrm{NP}$.

We also study fair allocation among $n$ agents whose budgets and
additive valuations may differ. An agent's \emph{maximin share} is
the largest minimum bundle value she can achieve by packing $n$
identical knapsacks, each with her own budget. We give a deterministic
polynomial-time algorithm that assigns every agent a bundle within
her budget worth at least half her maximin share.
\end{abstract}

\section{Introduction}\label{sec:intro}
Suppose we have a set of jobs, each with a fixed duration and a
fixed payment. Each worker has a time budget. We may leave a job
unassigned or give it to one worker who has enough time to complete
it. Even an assignment that maximizes total earnings may leave a
worker with nothing. How much can we guarantee to \emph{every}
worker?

View a worker's time budget as the capacity of a knapsack and
each job as an item whose size is its duration and whose profit is
its payment. We seek a packing that maximizes the minimum profit
over the knapsacks. This is the \emph{bottleneck multiple knapsack
problem} (BMKP). Moving an item to another knapsack that can hold
it leaves the total profit unchanged, yet it can reduce the minimum
to zero if the item was the only one in its original knapsack.

Now suppose that the payment for a job depends on who does it.
An earnings target that one worker can meet with a single job
may be out of reach for another even with her entire time budget.
We therefore give each worker her own benchmark. With $n$ workers,
ask her to form $n$ disjoint bundles of jobs, each within
\emph{her} time budget. How much can she guarantee herself if she
gets the bundle that pays her the least? The largest amount she
can guarantee in this way is her \emph{maximin share} (MMS).
We use this benchmark of Budish~\cite{budish} with capacity constraints.

\subsection{Results}\label{sec:results}
We have $m$ items of sizes $s_j$ and $n\ge1$ knapsacks of capacities
$C_i$. A packing consists of disjoint bundles $X_i$ with
$s(X_i)=\sum_{j\in X_i}s_j\le C_i$ for all $i$. Bundles may be empty
and items may be left unused. All sizes, profits and capacities are nonnegative rationals given in binary.

In BMKP item $j$ has profit $p_j$ in every knapsack.
Write $p(S)=\sum_{j\in S}p_j$ and let $\OPT$ be the maximum of
$\min_i p(X_i)$ over feasible packings. For each fixed $\varepsilon>0$,
Chen et al.~\cite[Theorems~1 and~2]{chen} give polynomial-time
algorithms with ratios $1/2-\varepsilon$ for arbitrary capacities
and $2/3-\varepsilon$ for identical capacities.

\begin{theorem}\label{thm:arbitrary}
For BMKP with arbitrary capacities, a deterministic polynomial-time
algorithm produces a feasible packing of minimum profit at least $\OPT/2$.
\end{theorem}
\begin{theorem}\label{thm:identical}
For BMKP with identical capacities, a deterministic polynomial-time
algorithm produces a feasible packing of minimum profit at least $2\OPT/3$.
\end{theorem}

Both proofs use the same reduction. Instead of computing $\OPT$,
we try a profit threshold and either attain the desired fraction
of it or certify that the threshold exceeds $\OPT$
(Lemma~\ref{lem:search}). Sections~\ref{sec:proofA}
and~\ref{sec:proofB} complete the proofs for arbitrary and
identical capacities, respectively.

Both ratios are tight unless $\mathrm P=\mathrm{NP}$. For arbitrary
capacities, the $1/2$ upper bound holds even for unit profits
\cite{friesen} (see also \cite[Theorem~3 and Section~6]{chen}).
For identical capacities,
the $2/3$ upper bound already holds when profit equals
size~\cite{caprara}.

For fair allocation, item sizes are common to all agents. Agent $i$ has
budget $C_i$ and values item $j$ at $p_{ij}$. Write
$p_i(S)=\sum_{j\in S}p_{ij}$. In the model of Deng and Li~\cite{deng},
agent $i$ considers $n$ copies of her own knapsack. Her maximin share is
\[
 \mu_i=\max_{\substack{P_1,\ldots,P_n\ \mathrm{pairwise\ disjoint}\\
                       s(P_k)\le C_i\ \mathrm{for\ all}\ k}}
                 \min_{1\le k\le n}p_i(P_k).
\]
Thus $C_i$ bounds \emph{every} hypothetical bundle $P_k$.
In the actual allocation, each $X_k$ must fit its recipient's budget
$C_k$. We call a maximizing collection an \emph{MMS partition} for
$i$. It may leave items unused. A feasible allocation is
$\beta$-MMS if $p_i(X_i)\ge\beta\mu_i$ for every $i$.
Hummel~\cite{hummel} proved that a $1/2$-MMS allocation exists.

\begin{theorem}\label{thm:mms}
For common item sizes, individual budgets and additive valuations,
a deterministic polynomial-time algorithm finds disjoint bundles
$X_1,\ldots,X_n$ with $s(X_i)\le C_i$ and $p_i(X_i)\ge\mu_i/2$ for every $i$.
\end{theorem}

Section~\ref{mms:divider} proves Theorem~\ref{thm:mms}.
Corollary~\ref{mms:nested} also allows agent-specific sizes when
the agents can be ordered so that every bundle feasible for one
agent is feasible for all later agents.

\begin{table}[htbp]
\centering\small
\caption{Polynomial-time guarantees under knapsack constraints.
The last column gives a bound on the attainable ratio assuming
$\mathrm{P}\ne\mathrm{NP}$. Here $\eps>0$ is an arbitrary constant.}
\label{tab:results}
\smallskip
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llccc@{}}
\toprule
Objective & Actual capacities & Previous ratio & This paper & Upper bound\\
\midrule
BMKP & Arbitrary & $1/2-\eps$~\cite{chen} & $1/2$ (Thm.~\ref{thm:arbitrary}) & $1/2$~\cite{chen,friesen}\\
BMKP & Identical & $2/3-\eps$~\cite{chen} & $2/3$ (Thm.~\ref{thm:identical}) & $2/3$~\cite{caprara}\\
MMS & Individual & $2/5$~\cite{hummel} & $1/2$ (Thm.~\ref{thm:mms}) & $2/3$~\cite{deng}\\
\bottomrule
\end{tabular*}
\par\smallskip
BMKP compares all knapsacks with $\OPT$, while MMS compares each agent $i$ with her own $\mu_i$.
\end{table}

\subsection{Related work}\label{sec:related}

\paragraph{From total profit to a guarantee for every knapsack.}
If profit equals size, maximizing total profit gives the multiple
subset sum problem. Caprara, Kellerer and Pferschy gave approximation
schemes for identical and for different capacities~\cite{caprara,capraraDiff}.
For general profits, Kellerer~\cite{kellerer} gave a polynomial-time
approximation scheme for identical capacities, and Chekuri and
Khanna~\cite{chekuri} gave one for arbitrary capacities.
Jansen~\cite{jansen,jansenFast} improved the running time.
These schemes allow a small loss in the \emph{sum}. Even with equal
capacities, leaving one of $n$ equally profitable knapsacks empty
costs only a $1/n$ fraction of that sum but destroys the entire
minimum guarantee.

\paragraph{What changes when profit and size are independent?}
With unit profits, the objective counts the items in the least
populated knapsack. Friesen and Langston~\cite{friesen} already
achieved the tight ratio $1/2$ for arbitrary capacities in this case.
When profit equals size, the minimum profit is the minimum load.
For this bottleneck version of multiple subset sum, the tight ratios
are $2/3$ for identical capacities~\cite{caprara} and $1/2$ for
arbitrary capacities~\cite[Theorems~3.6 and~4.2]{kripner}.

In BMKP a small item may account for almost all the profit of a
knapsack. Chen et al.~\cite{chen} grouped items by profit and size
and used matching and linear programming to obtain the two BMKP
ratios in Table~\ref{tab:results}. Their guarantees allow a loss of
$\varepsilon\OPT$ in each knapsack. To remove that loss we must
decide when even a tiny amount of profit is indispensable.
Section~\ref{sec:overview} explains how this affects which items
we can release for use elsewhere.

\paragraph{Maximizing a common minimum.}
If every knapsack can hold all the items, we obtain the machine
covering problem on identical machines. An item's profit is a job's
processing time, and we maximize the smallest load.
Woeginger~\cite{woeginger} gave a polynomial-time approximation
scheme for this problem. Azar and Epstein~\cite{azar} studied the
extension to machines of different speeds. With agent-dependent
values and no capacity constraints, maximizing the least value
received is the Santa Claus problem~\cite{bansal,chakrabarty}.
There every agent must reach a common value. Our fair allocation
guarantee instead compares each agent's value with what she could
secure under her own budget.

\paragraph{Maximin shares under constraints.}
A cardinality constraint limits how many items from each category
a bundle may contain~\cite{biswas,hummelCard}. A single category
corresponds to unit item sizes and a common integral budget.
Gourv\`es and Monnot~\cite{gourves} studied a different restriction
in which the items allocated to all agents together must form an
independent set of a matroid. Under a budget, feasibility is tested
separately for each bundle and depends on the sum of its item sizes.

For budget constraints, Deng and Li~\cite{deng} gave a polynomial-time
$1/3$-MMS algorithm. Hummel~\cite[Lemma~6.4]{hummel} obtained the
$2/5$ algorithm and the uniform $1/2$ existence guarantee.
The $2/3$ hardness bound of Deng and Li~\cite{deng} already holds
for a common budget and unit values. In this case $\mu_i=\OPT$ for
every agent, so the same bound holds for identical-capacity BMKP.
A separate line of work compares
an agent's bundle with the subsets of other bundles she can afford.
It studies the fairness of welfare-maximizing allocations~\cite{wu},
the welfare cost of fairness~\cite{hu} and the computation of
allocations that eliminate such envy up to one item~\cite{huEF}.

\paragraph{Where the algorithmic gap arises.}
We use the lone-divider method~\cite{envy,hummel}. Each agent has
a target value. Of the $r$ agents still waiting, one with the
smallest budget proposes $r$ disjoint bundles. Each bundle fits
her budget and hence that of every waiting agent. We join each
waiting agent to the bundles she values at or above her target.
An \emph{envy-free matching} leaves no unmatched agent
adjacent to a matched bundle. If the divider values every proposed
bundle at or above her target, we can find such a matching that
serves her in polynomial time~\cite{envy}. The difficulty is to
produce the bundles for the next round. Each agent left unmatched
values every allocated bundle from this round below her target.
Yet even one such bundle may intersect every part of her original
MMS partition. What information about that partition survives?

\section{Technical overview}\label{sec:overview}

Even knowing $\OPT$ does not tell us which items a knapsack can
safely take. Consider capacities $3$ and $9$, with three items of
size $1$ and three of size $3$. All six have profit $2/3$. Packing
each size class separately splits the total profit $6\cdot(2/3)=4$
evenly, so $\OPT=2$.
To earn $\OPT/2=1$, the larger knapsack could take two small items.
That would leave the smaller knapsack room for just one of the
remaining items, worth only $2/3$. The useful information is that
the smaller knapsack needs \emph{at least two} of the three small
items, even at half the optimum.

\paragraph{Reserve scarce items before assigning them.}
We try a threshold $T$ and call a packing earning at least $T$ in
every knapsack a \emph{witness}. We never see it. Instead we ask
what it implies about the demand for small items. Among items of
equal profit, any smaller item can replace a larger one. Thus a
knapsack can request an item by profit and size limit. For each
profit, the requests with limit at most $x$ must fit the supply
of items of size at most $x$, for every $x$.

A linear program chooses lists of requests for all knapsacks
jointly. Rounding a fractional choice to one list per knapsack can
overload a scarce supply. We fix the few requests at the most
restrictive cutoffs by enumeration. For larger counts we use the
gap between $T$ and our target to drop requests, spreading the
deletions across cutoffs so that the savings absorb the rounding
error (Section~\ref{sec:prelim}).

\paragraph{When can we release an item?}
Scale profits so that the witness and target are $2$ and $1$ for
arbitrary capacities. Suppose a witness bundle contains two items
worth $1-a$ and $1-b$, with $a,b>0$ small. Its other items are
worth at least $a+b$. We can release the first item if we keep a
supplement worth $b$ or more beside the second. Rounding all the
other profits down to zero would hide this option. The linear
program may split an item between two proposed supplements. We
give indispensable items priority and resolve other conflicts in
favor of the supplement that would lose the larger fraction of its
target.
We track both the items released and the capacities needed by the
new bundles (Section~\ref{sec:arb}).

For identical capacities we scale the witness and target to $3$ and $2$.
Two items worth just under one each fall short. Pairs that do
fit and reach two can each fill a knapsack. We represent these
pairs by edges between items. Rounding a fractional matching may
cost us some pairs, leaving knapsacks empty. Equal capacities let
us refill them by pooling items released elsewhere. For example,
three items each worth at least $.9$ and using at most a third of
the capacity form an extra bundle
(Section~\ref{sec:b1}).

\paragraph{What survives after some agents are served?}
Each agent's benchmark refers to the original items. To see what
we can preserve, suppose every target equals half the corresponding
share. Fix a waiting agent with positive target and scale it to one. Each part
of her original MMS partition starts at value at least two. Count
its margin above one, capped at one and floored at zero. The
matching ensures that every bundle allocated to someone else while
she waits is worth less than one to her. Its removal costs less
than one unit of total margin, even if it meets every part. With $r$ agents left,
at least $n-(n-r)=r$ units remain. The key step in Section~\ref{sec:mms}
is to recover $r$ disjoint bundles worth at least one each without
knowing the partition. In practice the shares are unknown, so we
start with high targets. The construction tolerates the small loss
of margin at a target just above half the share. Thus after a
failed trial we can safely lower that target by one small step.

%% file: preliminaries.tex
\sect{prelim}{From a profit threshold to a packing}
We call knapsacks \emph{bins}. The two BMKP algorithms share a
starting point. We try to give every bin a fraction of a proposed
profit threshold. The first question is how to choose that threshold
when even deciding whether a packing attains it can be hard.

Once the threshold is fixed, we must choose bundles that do not
compete for the same items. We first express this requirement by
counting requests in prefixes. Deleting a request per bundle when
possible leaves room for the rounding errors in those counts.
For bundles that cannot afford a deletion, we show how to select
disjoint supplements while preserving supply for the other bundles.

\sub{s1}{Searching for the profit threshold}
Let $u$ be the profit guaranteed by a witness in scaled units and
$v$ the profit we require in each bin. Take $(u,v)=(2,1)$ for
arbitrary capacities (Section~\ref{sec:arb}) and $(3,2)$ for
identical capacities (Section~\ref{sec:b1}). For a trial value
$T>0$, run the corresponding algorithm with profits $p'_j=up_j/T$.
If $T\le\OPT$, an optimal packing is a witness for the scaled
instance, so the trial must succeed. In the original units the
two outcomes give different information,
\[
\begin{aligned}
   \text{failure} &\quad\Longrightarrow\quad \OPT<T,\\
   \text{success with packing }X
        &\quad\Longrightarrow\quad \min_i p(X_i)\ge (v/u)T .
\end{aligned}
\]
This is the dual approximation approach of Hochbaum and
Shmoys~\cite[Section~2]{hochbaum}, here for maximization. Success
gives us a packing to keep even if $T>\OPT$. We spell out why
binary search introduces no further loss in the ratio.

\begin{lemma}[Threshold search]\label{lem:search}
Suppose a routine always returns a packing of minimum profit at least $v$
whenever there exists a witness of minimum profit at least $u$, for
fixed rationals $0<v<u$. On other inputs it may fail or return a verified packing
of value at least $v$. A polynomial number of calls gives ratio $v/u$.
\end{lemma}
\begin{proof}
Clear profit denominators by their product, which has polynomial
bit length. Now $\OPT$ is integral. Start with $L=0$ and the empty
packing, and set $H=1+\sum_j p_j$ in these integer units.
Test the integer midpoint with the scaling above. On success
raise $L$ to the midpoint and store the packing. On failure
lower $H$ to the midpoint. We maintain $H>\OPT$ and a packing
worth at least $(v/u)L$ in every bin. After $O(\log(1+\sum_j p_j))$
tests, $L=H-1\ge\OPT$. This argument needs no monotonicity of
the answers above $\OPT$. Undoing the scaling preserves the ratio.
\end{proof}

We discard zero-profit items and items too large for every bin. If
fewer than $n$ items remain, the optimum is zero. We may therefore
assume $n\le m$. Throughout the paper a \emph{guess} means an
enumeration of polynomially many possibilities. We call the computation
for a given set of guesses a \emph{branch}. We skip infeasible
choices and check the sizes, disjointness and profits of the final
packing before accepting it.

\sub{s2}{Requests and profit classes}
Among items of equal profit a smaller one can play the role of a
larger one. Thus if a bin used an item of size $x$, we can simply ask
for one item of that profit and size at most $x$. We call this request
a \emph{slot}, and $x$ its \emph{limit}. Order the available items of
that profit by increasing size. The items eligible for the slot form
a \emph{prefix}, the initial segment ending at $x$. We call $x$ a
\emph{cutoff} when we count all requests whose limits are at most $x$.
Sometimes an item can be used in more than one order. The following
form of Hall's theorem~\cite{hall} covers that situation as well.

\begin{lemma}[Prefix matching]\label{lem:prefix}
Let $D(x)$ count slots ending at or before $x$, and $U(x)$ count
available items through $x$. All slots in this order can be filled
exactly when $D(x)\le U(x)$ at every cutoff. For multiple orders on
shared items, the corresponding test is Hall's inequality on every
union of one prefix per order.
\end{lemma}
\begin{proof}
Apply Hall's theorem to the slots and their eligible items.
For any family of slots its neighborhood is the union of the
longest prefix requested in each order, using the empty prefix
for an unused order. Adding all slots ending in these prefixes
does not enlarge the neighborhood. Thus it suffices to test these
families, counting each item in the union once. With one order
this gives $D(x)\le U(x)$. Capacitated flow gives the fractional
version of the same test.
\end{proof}

In the BMKP subroutines we now write $p_j$ for the scaled profit
$p'_j$ of Section~\ref{sec:s1}. We need only constantly many profit
classes and requests per bundle. An item with $p_j\ge .9$
will be called \emph{primary}. Among the other items, those worth at least $\rho$
are \emph{medium} and the rest are \emph{tiny}. In both BMKP algorithms we set
\[
 h=10^{-6},\qquad \xi=10^{-6},\qquad \rho=10^{-13},
 \qquad K=\ceil{20/\rho}.
\]
We round medium profits down to multiples of $10^{-5}/K$. Each
rounded profit defines one class. There are only constantly many
classes, and a bundle of profit at most six contains fewer than $K$
medium items. Their total rounding loss is at most $10^{-5}$.
The particular powers of ten are convenient for two estimates below.
One tiny item can overshoot a request by at most $\rho\le\xi h$.
On a bundle of profit at most six, the loss from grouping tiny items
and rounding medium items together is at most
$2h+12\xi+10^{-5}<.001$. The profit classes used for MMS in
\sref{sec:mms} will be defined separately.

For tiny items we round the aggregate profit. There can be arbitrarily
many of them, and rounding each profit separately could destroy the
entire value of a bundle. Instead we request a small amount of profit
at a time, giving preference to items that provide more profit per unit
of size. The \emph{density} of an item is $p_j/s_j$, with density
$+\infty$ for an item of size zero.

\begin{lemma}[Grouping tiny items]\label{lem:tiny}
Consider any part of a bundle with profit at most $P$. Its tiny items
can be replaced by requests with density lower bounds, without increasing
size and with profit loss at most $2h+2P\xi$. The original items
supply at least $h$ profit per request in every prefix of decreasing
density. To fill the requests with whole items it suffices to have
$(1-\xi)h$ per request in each such prefix.
\end{lemma}
\begin{proof}
The issue is the last item used to fill a request. Its full profit
might take us over the requested amount, so we leave room both in
profit and in size. Order the tiny items in the part by decreasing
density. Imagine cutting this sequence into slices of profit $h$,
with a possible partial slice at the end. For each full slice except
the last full one, let $d$ be the smallest density in it. Ask for
density at least $d$, allow size $h/d$, and count profit $(1-2\xi)h$.

Charge the size allowance to the \emph{next} full slice. Its
density is everywhere at most $d$, so its size is at least $h/d$,
where $h/\infty=0$. No slice receives two charges. This explains why
we make no request for the last full slice. Together with the
partial slice it costs less than $2h$ in profit, also when there is
no full slice. Discounting the other slices costs at most $2P\xi$.
Each slice
that produced a request supplies $h$ at the required density. If we
later round the allowed size up to $v$, we may lower the density
threshold to $h/v$, interpreted as infinite at zero.

To fill the requests, start with the highest density threshold and
take whole eligible items until their profit reaches $(1-2\xi)h$.
The overshoot is at most $\rho\le\xi h$. Thus we use at most
$(1-\xi)h$ profit and at most the allowed size. All items used so
far belong to the current prefix, so its supply bound guarantees that
the next request can be filled. This argument applies to requests
from all the bundles together.
\end{proof}

For parts of total original profit $P\le6$, the resulting lists
have at most $P/\rho<K$ entries in total. Each nontiny slot accounts
for at least $\rho$ profit, and each tiny request accounts for a
disjoint full slice of profit $h\ge\rho$.

\sub{deletion}{Deleting one request per bundle}
We call the description of a bundle by its size limits and counted
profits a \emph{list}. Suppose that in each of several lists we may
delete any one of a specified set of slots. Deleting a slot with a
large size limit may leave all the more restrictive requests unchanged.
The following lemma distributes the deletions over the orders.

\begin{lemma}[One deletion per bundle]\label{lem:delete}
Suppose each list contains at most $K$ eligible slots in total.
Assign each eligible slot to one order. In each order, group the
eligible slots by increasing rank into consecutive groups of $K$.
One can delete one slot from every full group and at most one slot
from any list. In each prefix containing $U$ eligible slots, the
number $D$ of these slots remaining after deletion satisfies
\begin{equation}\label{eq:delete}
 D\le U-\floor{U/K}\le(1-1/K)U+1 .
\end{equation}
\end{lemma}
\begin{proof}
Match full groups to contributing lists across all orders.
Hall's condition~\cite{hall} holds because any $q$ groups contain
$qK$ distinct slots and hence touch at least $q$ lists. Delete one
slot of the matched list in each group. A prefix of $U$ slots
contains the first $\floor{U/K}$ full groups.
\end{proof}

We call the $U$ positions before deletion \emph{reservations}.
Here $U$ counts requested positions, which we will compare with the
available supply separately. A prefix of $K$ reservations already
saves one slot, but a prefix of $K-1$ may save none.
We use the two linear inequalities $D\le U$ and $D\le(1-1/K)U+1$
in our linear programs (LPs). The floor in~\eqref{eq:delete} is used
only for integral lists.

\sub{s4}{Rounding a fractional choice of lists}
A fractional choice distributes one unit of mass over the candidate
lists of each bin. The possible distributions form a product of
simplices, with integral points choosing one list per bin. Rounding
the bins independently could overload the same prefix many times.
We therefore round all bins together. In several applications we need to preserve
additional integral constraints, such as the number of bins of a given
type. The following lemma allows us to work with a more general
polytope. A coordinate \emph{varies} on a face if two points of the
face differ in this coordinate. The proof uses the same idea of
dropping a constraint with little remaining weight as in degree-bounded
rounding~\cite[Section~5]{berczi}. We need a bound that also applies
to the projection of a matching polytope in Section~\ref{sec:b1}.
The matrix and input point below are given explicitly as rationals.

\begin{lemma}[Additive rounding]\label{lem:round}
Let $P$ be a polytope with vertices in $\{0,1\}^q$ on which rational
linear optimization is polynomial. Suppose every face of dimension
$d$ has at most $C_0d$ varying coordinates. Let $A$ be a nonnegative matrix whose column sums are at most $K'$.
Given $x\in P$, we can find an integral $\widehat x\in P$ in polynomial
time with $|(A\widehat x)_i-(Ax)_i|\le C_0K'$ for every row $i$.
\end{lemma}
\begin{proof}
Start with the equalities $Az=Ax$ in addition to $z\in P$. At each
iteration take a vertex of the current intersection and permanently
freeze all integral coordinates. Fixing a coordinate at zero or one
defines a face because $P\subseteq[0,1]^q$.

If $f>0$ coordinates remain fractional, the smallest face
of $P$ containing the point has dimension at least $f/C_0$. Since
the point is a vertex after imposing the extra equalities, at least
$f/C_0$ of those rows must remain to eliminate all directions on the
face. Their total coefficient on the fractional coordinates is at most
$fK'$. By averaging, some row has total at most $C_0K'$ there.
Drop that row. Up to this point its value is exactly the prescribed
one. Its subsequent change is at most $C_0K'$, since frozen coordinates
never change again and all others stay in $[0,1]$. Each nonterminal
iteration removes a row. Once no rows remain, every vertex of the
remaining face is integral. Vertex selection uses
successive linear optimizations, via optimization and separation
equivalence when the polytope is given implicitly~\cite{gls}.
\end{proof}

In applying this lemma, we restrict the choices to the support of the
initial point before imposing the additional equalities.
Indeed, fixing a zero coordinate defines a face of $P$ and cannot
increase the dimension bound in Lemma~\ref{lem:round}. In a product
of simplices a bin with $k\ge2$ available lists on a face contributes
$k$ varying coordinates and dimension $k-1$. Thus $C_0=2$ suffices.

\topic{Prefix counts}
Why not give every prefix a row of $A$? A single entry near the
beginning of an order would appear in almost every row, destroying
the bound on the column sums. We use rows for disjoint blocks and
recover prefix counts by adding block counts.

Fix a rational point $x$ in a polytope $P$ satisfying the hypotheses
of Lemma~\ref{lem:round}. Break ties arbitrarily and represent each order by a sequence of
coordinate indices. An entry from list $j$ contributes one occurrence
of $j$. Assume each index occurs at most $K'$ times in total, including
repetitions within an order. For a prefix $(j_1,\ldots,j_t)$ write
$F=\sum_{a=1}^t x_{j_a}$ and $\widehat F=\sum_{a=1}^t\widehat x_{j_a}$
for its counts before and after rounding. Fix $C_0,K'$ and $0<\eps<1$.

\begin{corollary}[Simultaneous prefix rounding]\label{cor:prefix}
For every sufficiently large fixed $R$ depending only on $C_0,K',\eps$,
we can find in polynomial time one integral $\widehat x\in P$ preserving
all zero coordinates of $x$ and satisfying, for every prefix in every order,
\begin{equation}\label{eq:prefix}
       |\widehat F-F|\le\eps\max(R,F).
\end{equation}
\end{corollary}
\begin{proof}
First fix every zero coordinate of $x$ as above.
Call $x_j$ the mass of each occurrence of index $j$ and set
$\zeta=\eps/10$. Split each sequence into consecutive blocks.
After cumulative mass $M$, close the next block as soon as its
mass reaches $\zeta\max(R,M)$ or the sequence ends.
For each block take one row of $A$ whose $j$th coefficient counts
the occurrences of $j$ in that block. Each occurrence belongs to
exactly one block, so each column sum is at most $K'$.
One application of Lemma~\ref{lem:round} bounds the error of
every block by $C_0K'$.

Fix a nonempty prefix and bracket its end by the boundaries of
the block containing its last entry. Each preceding block has
mass at least $\zeta R$, so at most $1+F/(\zeta R)$ blocks end at or
before the right boundary. The bracketing block has mass
at most $\zeta\max(R,F)+1$, since each entry has mass at most one.
Both the original and the rounded prefix sums lie between their
respective boundary sums. Hence
\[
  |\widehat F-F|
  \le C_0K'\bigl(1+F/(\zeta R)\bigr)+\zeta\max(R,F)+1
  \le \left(\zeta+\frac{C_0K'(1+1/\zeta)+1}{R}\right)\max(R,F).
\]
Choosing $R$ so the last coefficient is at most $\eps$ proves
the claim. The empty prefix has zero error.
\end{proof}

To control suffixes as well, include the reverse order and count
its occurrences in $K'$. We can also control other nonnegative rows
in the same application of Lemma~\ref{lem:round}. Count their
column sums toward $K'$ before choosing $R$, and allow additive
error $C_0K'$ on each of these rows.

\topic{Short prefixes}
On a prefix with many reservations the saving in \eqref{eq:delete}
can absorb a small relative error. A prefix with one reservation can
afford no error at all. Fix a sufficiently large constant $R$.
Call a prefix \emph{short} if $U<R$ and \emph{long} otherwise.
We extend prefixes in order of inclusion, increasing the size
limit or decreasing the density threshold.
Include the empty prefix as a possible last short prefix and allow
the whole order to be short. Guess the last short limit in the witness and the complete lists
contributing to that prefix. Fix those lists and forbid other lists
from adding entries there. Require $U\ge R$ from the next limit on.
These restrictions make all the short prefixes exact.
The error bound in \eqref{eq:prefix} alone would not do so. For tiny requests make the same
guess using the request count. Ties at the first long limit belong
to the long part. Each order requires only constantly many guesses
of lists, and the number of orders is constant.

\sub{s3}{Selecting disjoint supplements}
Some lists admit two ways of attaining the target. The second choice
uses a set of specified items together with a \emph{supplement} of
nonprimary items. We refer to such a choice as an \emph{offer}.
Two offers may use the same item, and one supplement may contain
arbitrarily many items. We describe how to represent offers in an LP
and how to select a disjoint subcollection.

\ssub{offer}{Representation of an offer}
An offer specifies its required items, a profit target $\ell\ge0$
for the supplement, and a size bound for the supplement. The required
items must be kept intact. All additional items must be distinct from
them. Since $\ell$ may be arbitrarily small, we measure the profits
of the additional items relative to $\ell$. This change of scale
matters even for tiny items. An item worth less than $\rho$ may
cover the entire shortfall of a particular bin.

For $\ell=0$ take no additional items. Otherwise enumerate an ordered
subset of distinct available items of profit above $.01\ell$, stopping
as soon as its profit reaches $\ell$. A guess may end earlier if it lists all the items above this
threshold in the proposed supplement. At most $100$ items are needed,
since each contributes more than a hundredth of the target.
Let $J$ be the chosen subset. To cover $u=\max\{0,\ell-p(J)\}$
within the remaining size budget $b$, use items of profit at most
$.01\ell$. If $u=0$ take no further items. Otherwise, for LP mass
$z$ on this choice, the remaining variables satisfy
\[
 0\le f_j\le z,\qquad \sum_j p_j f_j=zu,\qquad
 \sum_j s_j f_j\le zb.
\]
We discard guesses exceeding the size bound.
Required and explicit items each use mass $z$. A witness keeps the
larger-profit items first and fractionally trims the others to the
exact shortfall.

For $z>0$,
decompose $f/z$ into a convex combination of vertices of the unit box
with the two additional constraints. This takes polynomial time by
successively splitting off a vertex of the current smallest face and
moving the remainder to a proper subface~\cite{gls}. Each vertex has
at most two fractional entries. Otherwise a nonzero perturbation of
those entries would preserve both profit and size, and a small step
in either direction would stay inside the box. Drop the fractional
entries. Their combined profit is at most $.02\ell$.
The explicit offers retain at least $.98\ell$, respect size and only
decrease item usage.
For $\ell>0$ the supplement profit, counting each item at most
$\ell$, is at most $2\ell$. If $J$ reaches the target, only its last
item can cause an overshoot. Otherwise the fractional tail contributes
exactly the shortfall before we drop fractional entries.
The required primary items and the capacity of the bin for which
the offer was made stay unchanged.
We use the fractional description when solving the LP and this
decomposition only after obtaining a solution. It never requires
enumerating all sets of small additional items.

\ssub{sample}{Resolving conflicts}
Two offers may both need an item worth $.01$. If their respective
supplement targets are $.01$ and $1$, the first offer can lose its
entire supplement by surrendering the item, whereas the second loses
only one percent of its target. We give priority to the offer that
stands to lose the larger fraction, with absolute priority over
fractional losses for any item that must be kept intact.

We need enough offers to survive in several prefixes at once. We first
describe the random choices, then give a bound that we can use to
make them deterministically.

\topic{Marking offers}
Each offer $i$ has mass $z_i\ge0$ and supplement profit at least
$.98\ell_i$ after the decomposition above. For $\ell_i=0$ the
supplement is empty. The total mass using any item is at most one.
Group the offers into trial blocks of mass at most one. If an offer
straddles a boundary, index its pieces separately, retaining its
items and target and splitting its mass. Pieces in different blocks
compete for their common items.

Fix $0<\alpha,\beta<1$. Exclude any prescribed pieces and call
the rest \emph{eligible}. Independently in each block, mark at most
one eligible offer, marking $i$ with probability $\alpha z_i$ and
leaving the block unmarked with the remaining probability.

\topic{Trimming marked offers}
In offer $i$, give each required item weight one and each supplement
item $j$ weight $\min\{1,p_j/\ell_i\}$. Let $W$ bound the total
weight per offer. Give each contested item to the marked offer
with greatest weight for it, breaking ties consistently. Discard marked
offers losing more than $\beta$ weight. The remaining marked offers
are the \emph{survivors}.

A \emph{test} assigns values $v_i\in[0,1]$ after splitting, so two
pieces can have different values. For example, $v_i$ may indicate
whether choosing $i$ saves a slot in a given prefix. Write
$Z=\sum_{i\ \mathrm{eligible}}v_i z_i$ for the eligible test mass.

\begin{lemma}[Weighted selection]\label{lem:sample}
The survivors are disjoint. Survivor $i$ keeps its required items and
at least $(.98-\beta)\ell_i$ in supplement profit. For each test,
a quadratic polynomial $Y$ in the mark indicators lower bounds the
total test value of the survivors and satisfies
\begin{equation}\label{eq:mom}
 \E Y\ge\alpha(1-W\alpha/\beta)Z,\qquad
 \Var Y=O_{W,\beta}(\alpha Z).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Charge losses to competing offers.}
A survivor retains every weight-one item since $\beta<1$. Its lost
supplement items therefore have total profit at most $\beta\ell_i$.
Let $q_{ik}$ be the weight in $i$ on items where
$k$ beats $i$, zero for offers of the same block. For fixed $i$,
the competing mass on each item is at most one, so
$\sum_k z_k q_{ik}\le W$. For fixed $k$, every weight charged to
$k$ on a given item is at most its weight in $k$. Summing first
over opponents and then over items gives $\sum_i z_i q_{ik}\le W$.

\emph{Count the survivors.}
With marking indicators $X_i$ we can charge each lost item to an offer that beat $i$ for it.
If offer $i$ is discarded, the sum of these charges exceeds $\beta$.
Thus a lower bound on the sum of the test values over survivors is
\[
 Y=\sum_i v_iX_i-\beta^{-1}\sum_{i,k}v_iq_{ik}X_iX_k .
\]
Only offers from different blocks can contribute to the second sum.
Their marks are independent, so the expected penalty is at most
$\alpha^2 WZ/\beta$ by the first bound. This proves the claim on
$\E Y$.

\emph{Bound fluctuations.}
Collect
the two directions of each conflict into one coefficient
$c_{ik}=(v_iq_{ik}+v_kq_{ki})/\beta$ for the unordered pair $\{i,k\}$.
These coefficients are bounded. With $p'_i=\E X_i$ one has
$B_i=\sum_k p'_k c_{ik}=O(\alpha)$ by the two charging bounds, and
$\sum_i p'_i B_i=2\sum_{i<k}p'_ip'_k c_{ik}=O(\alpha^2 Z)$ by the
bound on the expected penalty. Products with disjoint
index sets have nonpositive covariance even when their blocks overlap,
by mutual exclusion. Diagonal variance terms cost at most a constant
times the quadratic sum's expectation. Terms sharing an index contribute
at most a constant times
\[
  \sum_i p'_i B_i^2
  \le \bigl(\max_i B_i\bigr)\sum_i p'_i B_i
  =O(\alpha^3 Z).
\]
The linear sum has variance at most $\sum_i v_i^2p'_i\le\alpha Z$.
Applying $\Var(S-T)\le 2\Var S+2\Var T$ to the linear and quadratic
sums completes the proof.
\end{proof}

\ssub{tests}{Simultaneous prefix bounds and derandomization}
Checking a single prefix by a variance bound is straightforward.
Summing over every prefix of an order could introduce a dependence
on the number of items. We instead check only prefixes at which
the reference mass has changed appreciably.

Index a finite chain of prefixes by $i$ in order of inclusion.
The reference masses $v_i\ge0$ are nondecreasing, as are the
observed counts $H_i$ in every outcome. For example, a count may
record the surviving offers in a prefix. Its estimator $Y_i$ need
not be monotone. Fix $a\ge0$, $b>0$ and $\eta>0$, and assume
$\Var Y_i\le b v_i$ for each $i$.

\begin{claim}[Testing nested prefixes]\label{clm:tests}
Suppose $Y_i\le H_i$ and $\E Y_i\ge a v_i$ for all $i$. For $R\ge1$,
with probability at least $1-O_{a,b,\eta}(1/R)$ we have
\[
               H_i\ge a v_i-\eta\max(R,v_i)
\]
for all $i$. The analogous upper bounds $H_i\le a v_i+\eta\max(R,v_i)$ hold
if $Y_i\ge H_i$ and $\E Y_i\le a v_i$ for all $i$.
\end{claim}
\begin{proof}
Choose $0<\delta<1$ with $a\delta\le\eta/2$. Partition $[0,R)$
into intervals of length at most $\delta R$, using
$\lceil 1/\delta\rceil$ intervals. Above and including $R$ use
intervals $[u,(1+\delta)u)$ starting at $u=R(1+\delta)^k$ for
integers $k\ge0$. Test the first and last index in every
nonempty interval. Write $s=R$ below $R$ and $s=u$ otherwise.
Require each tested estimate to differ from its mean by at most
$\eta s/2$.

For a lower bound let $j$ be the first index in the interval
containing $v_i$. Then
\[
 H_i\ge H_j\ge Y_j\ge a v_j-\eta s/2
      \ge a v_i-(a\delta+\eta/2)s .
\]
Here $v_i-v_j\le\delta s$ and $s\le\max(R,v_i)$.
For an upper bound use the last index and reverse the inequalities.
By Chebyshev's inequality each test costs at most
$4b v_j/(\eta^2 s^2)=O_{b,\eta}(1/s)$ in failure probability.
The intervals below $R$ contribute $O_{a,b,\eta}(1/R)$ altogether.
The rest contribute a constant times
$\sum_{k\ge0}1/[R(1+\delta)^k]=O_\delta(1/R)$.
\end{proof}

To apply Claim~\ref{clm:tests} to a lower test from
Lemma~\ref{lem:sample}, check that the
eligible mass $Z$ is $O(v_i)$ and that the expectation in
\eqref{eq:mom} gives the required lower bound. For an upper test
on a linear count with independent, bounded, nonnegative block
contributions, the variance is at most the largest possible
contribution of one block times the mean.

\topic{Making the choices deterministic}
For rational input data, probabilities and tolerances, use each
squared deviation from its mean divided by the squared
tolerance as a nonnegative failure bound, and the normalized count
for each Markov test. Whenever their expectations sum to less than
one, fix the outcome of one block at a time. Some outcome of positive
probability keeps the conditional expectation from increasing, since
the current expectation is the weighted average over those outcomes.
At the end the sum is still below one, whereas a failed test would
contribute at least one. These estimators have degree at most four. Products of
indicators from a common block reduce to one indicator or vanish.
All conditional expectations are therefore rational and computable
in polynomial time. This implements the sampling steps deterministically.

\topic{The items needed by the other lists}
Let $w_j$ be the mass of offers using item $j$ before exclusions,
and let $T$ be the set of items kept by survivors. Consider all size
prefixes $S$ within medium classes and all density prefixes $I$ of
tiny items. We compare the integral consumption on these prefixes
with the fractional supply reserved for offers.

\begin{lemma}[Supply left for other lists]\label{lem:other}
In Lemma~\ref{lem:sample}, suppose $W\le 6$ and all $\ell_i\le1$.
For sufficiently small fixed $\alpha>0$, with probability greater
than $7/8$ we have simultaneously for all such $S,I$
\begin{equation}\label{eq:other}
   |T\cap S|\le\sum_{j\in S}w_j,\qquad
   p(T\cap I)\le\sum_{j\in I}p_jw_j+\xi h/4 .
\end{equation}
Moreover, these bounds have polynomially many failure estimators
of degree at most two whose expectations sum to less than $1/8$.
\end{lemma}
\begin{proof}
Fix an order. In a prefix let $v$ denote the fractional consumption
before exclusions, namely $\sum w_j$ for medium items or
$\sum p_jw_j$ for tiny items, summed over the prefix. Let $X$ be
the corresponding consumption by \emph{all} marks before trimming,
counting repetitions. This dominates the actual consumption.
Each nonprimary item has profit below $.9$, so its weight in
an offer is at least its profit. This holds for required items
and, since $\ell_i\le 1$, for additional items as well.
One offer therefore contributes at most six units of nonprimary
profit and at most $6/\rho$ medium items. At most one offer is
marked per block. Thus the block contributions are independent
and lie in $[0,B]$, where $B=6/\rho$.
Consequently
\[
    \E X\le\alpha v,\qquad
    \Var X\le B\E X\le B\alpha v .
\]
The variance bound follows by bounding each block's second moment
by $B$ times its mean.

Put $t=1/2$ for counts and $t=\xi h/4$ for profit. At the last
prefix of mass $v\le t$, use the estimator $X/t$, of expectation
at most $\alpha$. If $X\le t$, all earlier counts are zero by
integrality, or all earlier profit consumptions are at most $t$.

For each nonempty range $u<v\le 2u$ with $u=2^it$ and $i\ge0$,
test the last prefix in the range. For $\alpha\le1/4$ its mean is
at most $u/2$. The estimator $4(X-\E X)^2/u^2$ is at least one
if $X>u$, and its expectation is at most $8B\alpha/u$. Passing
this test bounds consumption throughout the range by $u<v$.
The total expectation per order is at most
$\alpha+16B\alpha/t$. There are constantly many orders and both
values of $t$ are fixed, so their total is less than $1/8$ for
sufficiently small $\alpha$. A violation forces the sum of the
estimators to be at least one. These linear and quadratic tests
can therefore be added to the same deterministic selection.
\end{proof}

We use \eqref{eq:other} when selecting switches in
Section~\ref{sec:arb} and releases and packets in
Section~\ref{sec:b1}. In each case we first choose $\alpha$
small enough for these tests. The remaining restrictions on
$\alpha$ are upper bounds by positive constants.

%% file: arbitrary.tex
\sect{arb}{An algorithm for arbitrary capacities}
By Lemma~\ref{lem:search}, Theorem~\ref{thm:arbitrary} reduces to
a threshold problem. Given that some packing gives every bin profit
at least two, find one that gives every bin profit at least one.
We use the unknown packing, or \emph{witness}, only to certify that
one of our guesses works.

The main obstacle is the competition for small items. A bin may have
twice the target profit and still need both of its most valuable items
if we round away the profit of the others. We therefore ask, for each
bin, how it can release an item without falling below the target.

After assigning single items worth at least one, call an item
\emph{primary} if its profit is at least $.9$ and \emph{high} if it is
at least $.95$. Table~\ref{tab:arbitrary} separates the three cases.
An ordinary list can give up a slot directly. A bin with one high item
and no other primary can donate part of its remaining contents.
A bin with two primaries can keep just one if it also receives a
suitable supplement. We encode all three choices in one LP. Rounding
must leave enough small items for the requests \emph{and} enough large
bins for the resulting bundles.

\begin{table}[htbp]
\centering\small
\caption{Possible uses of a witness bin after preprocessing. A primary
item has profit at least $.9$, and a high item has profit at least $.95$.}
\label{tab:arbitrary}
\smallskip
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.30\linewidth}p{.29\linewidth}p{.34\linewidth}@{}}
\toprule
Primary items & Initial choice & Modification\\
\midrule
None, one below $.95$, or at least three & Ordinary list &
Delete at most one slot.\\
Exactly one, high & High item and a main part &
Combine donor parts to replace a high item.\\
Exactly two & Both primary items &
Keep one primary item and a supplement.\\
\bottomrule
\end{tabular}
\end{table}

\sub{ordinary}{Preprocessing and ordinary lists}
Apply the preprocessing of Chen et al.~\cite[full version, Section~5.2]{chen}
with target one. Process each item worth at least one in any order,
giving it to the smallest remaining bin it fits or discarding it if
none exists. If the chosen bin is $i$ and the witness places the item
in a different bin $j$, move the witness bundle of $i$ to $j$ before
removing $i$. This works because $C_i\le C_j$. Otherwise the witness
on the other bins is unchanged. A discarded item fits no remaining
bin. Thus the unserved bins retain a witness and all remaining items
are worth less than one.

\topic{A bin with no primary item}
Take an inclusion-minimal subbundle of profit at least two. Its profit
is less than three, since removing any item brings it below two.
Replace medium items by slots in their rounded profit classes and
group tiny items by Lemma~\ref{lem:tiny}. The list has at most $K$
entries, since medium items are worth at least $\rho$ each and
full slices are worth $h$ each. Every medium item is worth less
than $.9$, whereas the total loss from profit rounding and grouping
is below $.002$. Hence deleting any one medium slot leaves counted
profit greater than one.

To see how the LP uses this freedom, suppose for the moment that all
bins are of this kind. Enumerate all lists of at most $K$ entries,
including the choice of which slot, if any, to delete. Limits come
from input sizes and density thresholds from input densities. We
retain only lists that fit in the bin and have counted profit at least
one after deletion. Choose a list fractionally for each bin. That is,
give list $l$ at bin $i$ a variable $x_{il}\ge0$ with
$\sum_l x_{il}=1$. In each size prefix let $U$ count the slots
before deletion and $D$ those remaining, weighting each entry by
its list variable. Impose
\[
 D\le U,\qquad D\le(1-1/K)U+1,\qquad
 U\le\text{number of available items in the prefix}.
\]
In every density prefix require $h$ units of available profit per
request. A witness supplies integral lists, and Lemma~\ref{lem:delete}
chooses the deletions to meet these constraints. The algorithm must
be able to use \emph{any} feasible fractional solution.

Fix the short prefixes as in \loc{s4} and apply
Lemma~\ref{lem:round} to the product of the list simplices with the
prefix estimates in~\eqref{eq:prefix}.
Choose $\eps<\min(1/(4K),\xi/4)$. On a long size prefix the
rounding error is at most $\eps U$ since $D\le U$ and $U\ge R$.
Thus the rounded demand is at most $(1-1/K)U+1+\eps U\le U$
for sufficiently large $R$. On a long density prefix of $D$
requests, $(1-\xi)h(1+\eps)D\le hD$. Short demands are exact.
Lemmas~\ref{lem:prefix} and~\ref{lem:tiny} now fill every bin.

\topic{Two more cases with a free deletion}
A bin with at least three primary items can keep just three and
then give up any one. For a bin with a single primary worth less
than $.95$, take that item first and stop adding items as soon as
their total profit reaches two. Count $.9$ for the primary.
Deleting it leaves true profit above $1.05$. Deleting a medium
item costs less than $.9$, and discounting the primary costs less
than $.05$ more. Again the losses from rounding and grouping are
below $.002$.

These two cases and the case with no primary items give our
\emph{ordinary lists}. They share one size order for all primary
slots and use a separate size order for each medium class.
Lemma~\ref{lem:delete} distributes deletions across all these
orders at once.

\sub{high}{A single high item}
Suppose the only primary in a witness bin is a high item of profit
$1-d$, where $0<d\le .05$. The other items may be worth just $1+d$.
If we delete the high item, the margin $d$ may be smaller than
our rounding error. If we keep it, however, we need at most $.05$
more profit. We exploit this asymmetry by collecting spare profit
from several bins to replace one high item.

\ssub{a1}{Main and donor parts}
Take the other items in any order, stopping when their profit first
reaches one. Split this prefix into two parts worth at least $.06$
each. An item worth at least $.06$ can form a part on its own,
since it is worth less than $.9$. If there is no such item, a prefix
stopped at $.06$ is worth less than $.12$.

Represent each part by medium slots and tiny requests as before.
Each still counts at least $.055$, so either part can complete
the high item. Write $V,W$ for the two parts, ordered by their
allowed sizes $s(V)\le s(W)$ after grouping. A list specifies a
size limit $a$ for a high item and a \emph{main part} that fits
with it in capacity $C$. If we use $W$ as the main part, we may
also set aside $V$ as a \emph{donor part}. The donor is packed only
at its destination. Twenty donors have counted profit at least
$20\cdot .055=1.1$, enough to replace the entire contents of one
bin and free its high item. We distinguish two ways to make them fit.

When $s(V)\le .01C$, keep the
actual high-item size as $a$ and allow a donor of size at most $.01C$.
This includes $C=0$. Among any twenty such lists, the bin with
largest capacity can receive all twenty parts.

When $s(V)>.01C$, omitting either part frees more than $.01C$ space.
We use some of this space to move the high item's size limit onto
a geometric sequence $a_k=(201/200)^k$, $k\in\mathbb Z$. Round
$\max(.005C,s_A)$ up to the next key, where $s_A$ is the high item's
size. The increase over $s_A$ is at most $.01C$, so either part fits
with this limit. We allow a donor of size at most $C$. Since
$.005C\le a_k\le C$, such a donor has size at most $200a_k$.
A bin with a sufficiently larger key can therefore accept twenty
of these donors. Keep the counts for the two constructions separate.

\topic{Existence of sufficiently many donors}
To certify the LP constraints, make one independent choice per such
witness bin. Choose $V$ alone, $W$ alone, or $W$ with donor $V$,
with probabilities $.4,.4,.2$. Each part is requested with probability
$.6$. Reserve the medium slots of \emph{both} parts in the witness.
In the LP we allow fractional medium reservations. In each size prefix
the demand must be at most the reservation, and at most $.8$ times
the reservation when the latter reaches a sufficiently large constant
$R$. For each donor construction let $D(x)$ count high requests
with limit at most $x$ and $P(x)$ those among them carrying a donor.
Require $P(x)\ge .1D(x)$ whenever $D(x)\ge R$.

The two constraints have slack in opposite directions. The expected
medium demand is only $.6$ of its reservation, while the expected
donor count is $.2D(x)$. The demand can never exceed the full
reservation. To check the stronger bounds on long prefixes, observe
that a prefix of $v$ positions has variance $O_K(v)$, since one
trial affects at most $K$ entries. Test the first and last prefixes in
successive ranges $[u,1.01u)$ from $R$ onwards. Chebyshev's inequality
and summation over these ranges give failure probability $O_K(1/R)$.
This argument is only for existence of a feasible branch.

We include the main and donor parts in the same density order as
the ordinary lists. Their medium demands are counted separately from
the ordinary ones. Short prefixes are fixed as in \loc{s4}, using
the reserved medium supply for the medium orders and $D$ for the
high orders. In the witness the medium reservations are integral,
so their short prefixes can also be guessed.

\ssub{a3}{Rounding the requests for high items}
High items are also eligible for ordinary primary slots. Thus an
excess high request can prevent a match even if the high requests
alone can all be filled. The next lemma pays for any such excess
with donors. Throughout, a list keeps its original capacity as a
label, even if eventually assigned to a larger bin.

Before solving the LP, fix short prefixes as in \loc{a1}.
For the geometric order write $D_k=D(a_k)$ and let $L=2000$.
Guess the first index $j$ with $D_j\ge R$ and the exact integer
number of requests at each key $j,\ldots,j+L$. We call these counts
\emph{quotas}. If no such $j$ exists, fix all geometric requests.

\begin{lemma}[Donor transfers]\label{lem:donors}
For any fractional solution satisfying these guesses and the donor
inequalities, we can round the lists and transfer donors so that
neither high order exceeds its fractional demand on any prefix.
Before the transfers, all other orders satisfy~\eqref{eq:prefix}.
\end{lemma}
\begin{proof}

\emph{Small donors.}
For donors of size at most $.01C$, round high requests and donor
indicators in order of $a$ using \eqref{eq:prefix}, with $\eps<.001$.
In this order, group the lists carrying donors into twenties.
Replace the bundle of the member of largest capacity label
in each full group by the twenty parts. The parts occupy at most
$.2$ of that capacity. In a long prefix the rounded donor count is
at least $.098D$ and the rounded demand at most $1.001D$.
At least $\floor{.098D/20}$ requests disappear, enough to cover
the excess for large $R$. Short requests were fixed and can only
decrease. A donor remains available even if its source bin no
longer uses the main part.

\emph{Geometric keys.}
A donor from
key $k-L$ or earlier has size at most $200a_{k-L}\le a_k/20$
since $(201/200)^{2000}>4000$. Consequently we can pay for an
excess at $k$ using donors through $k-L$. Thus
we need an error proportional to $D_{k-L}$, the scale on which we
can count donors small enough to use. A bound proportional to $D_k$
alone would fail when the count jumps sharply between the two keys.

Each guessed key defines a separate category of lists. All other
lists form one residual category. Subtract fixed lists from the
quotas and give the residual category the remaining demand.
All these counts are integral. To preserve them, view the choice of one list per
bin as a transportation problem. Each bin supplies one unit, each
category has its prescribed demand, and parallel edges represent
different lists. The transportation polytope is integral. With $q$
categories, the directions on a face are spanned by simple cycles
of length at most $2q$, since each cycle visits a category at
most once. On a $d$-dimensional face choose a basis of $d$ cycles.
A coordinate outside their union is constant along every direction
on that face. Thus Lemma~\ref{lem:round} applies with $C_0=2q$.

For the donor indicators use~\eqref{eq:prefix} in the geometric
order, including when $j\le k\le j+L$. In particular, for
$D_k\ge R$ the rounded number of donors through $k$ is at least
$.098D_k$. For the high requests themselves, we show that for
$k>j+L$ we can ensure
\begin{equation}
       |\widehat D_k-D_k|\le .001D_{k-L}. \label{eq:a3}
\end{equation}
To achieve the finer bound, add cutoffs around each large increase
of $D$. Set $\delta=1/5000$. For
each $t=0,1,\ldots$ for which $D$ reaches $R(1+\delta)^t$, let
$i$ be the first index reaching this level. Mark $i-1,i,\ldots,i+L$.
Also mark $j+L$ and the last index. For a given $k$, call the
nearest marked indices on either side of $k$ its brackets, using
$k$ itself on both sides if it is marked.

Up through the right bracket there are only
$O_L(1+\log_{1+\delta}(D_{k-L}/R))$ distinct marks. Indeed,
the levels reached through $k-L$ account for the logarithmic term.
Later crossings can mark only $L+O(1)$ new indices through $k$
and its next mark. When $k$ is unmarked there is no crossing
between $k-L$ and $k$, and the two bracketing counts differ by
at most $\delta D_{k-L}$.

As in \loc{s4}, put one row in Lemma~\ref{lem:round} for each
increment between marked indices. Each request belongs to one
increment. At a marked endpoint the error is bounded by a constant
times the number of marks up to it. For $D_{k-L}\ge R$ this cost,
plus the possible gap $\delta D_{k-L}$ between bracketing counts,
is at most $.001D_{k-L}$ when $R$ is sufficiently large.

Process keys upwards. Whenever surviving requests through $k$ exceed
$\floor{D_k}$, remove the excess at $k$. This is possible since the
surviving count through the preceding key is at most $\floor{D_k}$.
Thus the cumulative number removed is the running maximum of
$(\widehat D_i-\floor{D_i})_+$ for $i\le k$, at most
$.001D_{k-L}+1$ once $k>j+L$. No earlier deletion is necessary.
At least $.098D_{k-L}$ donors through $k-L$ are available before
deducting past uses. Each has size at most $200a_{k-L}\le a_k/20$,
since $(201/200)^{2000}>4000$. Twenty fit in a bin using key $a_k$,
and $.098D_{k-L}\ge20(.001D_{k-L}+1)$ for large $R$.
Thus the final high demand never exceeds the original count. All
increments and donor indicators were included in the same application
of Lemma~\ref{lem:round}, with a constant bound on the column sums.
\end{proof}

\sub{pairs}{Two primary items}
Two primary items by themselves suffice for profit one. However,
insisting on both leaves no freedom to absorb rounding errors.
We therefore attach an alternative to each pair. Ideally we free
the smaller item, since it fits more slots. The other alternative
will give us extra room in the assignment of capacities.

\ssub{pair}{Two types of offers}
In a witness bin of capacity $C$ with exactly two primary items,
name them $A,B$ in order of size $a=s_A\le b=s_B$. Write
$d_j=1-p_j$ for the \emph{deficit} of a primary item. The remaining
set $F$ has profit at least $d_A+d_B$. Keeping both primary items
already gives us profit at least one. We call this the \emph{normal}
choice. We will also describe an alternative that keeps just one
primary and some nonprimary items, its \emph{supplement}. We call
this proposed alternative an \emph{offer}, and taking it a \emph{switch}.
We require $a+b\le C$ even if we intend to switch.

\topic{Keeping the larger item (type I)}
If $d_A>.05$, then $p(F)\ge d_A+d_B>1.1d_B$, since $d_B\le.1$.
We could afford to lose a little of the supplement and still cover
the deficit of $B$. With a smaller $d_A$ a few indivisible items
may carry nearly all of $p(F)$. We therefore allow up to three
specified items $J\subseteq F$ to be kept intact. Put
$u=\max(0,d_B-p(J))$. Ask for an additional supplement of profit
$\ell=1.1u$ and size at most $C-b-s(J)$, disjoint from $J$. For
$u=0$ the additional supplement is empty. In the normal choice we
ask for two primary slots with limits $a,b$.

\topic{Keeping the smaller item (type II)}
If $d_A\le.05$, the smaller item is high. Try to form four disjoint
parts of $F$, stopping each as soon as its profit reaches $2d_A$.
If we succeed, the part of smallest size occupies at most $C/4$.
Together with $A$ it fits both in $.8C$, since $a\le C/2$, and in
$C-b$, since the whole original bundle fits. Put
\begin{equation}\label{eq:a2}
 r=\min(.8C,C-b),\qquad a\le r,\qquad r+b\le C .
\end{equation}
Ask for a supplement of profit $\ell=2d_A$ and size at most $r-a$.
Think of $r$ as a reserved amount of space. In the normal choice the
two limits $r,C-r$ accommodate $A,B$ respectively. After a switch
the \emph{entire} bundle fits in the space reserved for the first
slot. We can then dispense with the second slot and reduce the
required capacity from $C$ to $r$.

\topic{When the four parts do not exist}
Return to type I. Take as $J$ the last item in
each completed part. Each part without its last item, and also the
unfinished part, has profit below $2d_A$. Hence
\[
 d_A+d_B-p(J)\le p(F\setminus J)<8d_A .
\]
If $u>0$ this implies $u<7d_A$, so $p(F\setminus J)\ge d_A+u>1.1u$.
This gives an offer of type I. Thus every witness pair admits an offer of
one of the two types.
Represent the additional items of either type by the variables in
\loc{offer}. The required items are $\{B\}\cup J$ in type~I and $\{A\}$ in type~II.
Only nonprimary items outside the required set may be used for the
additional supplement. In the case $d_A>.05$ we take $J=\varnothing$.

\sub{a2}{The linear program}
As in the configuration LP of Chen et al.~\cite[full version, Section~5.4]{chen},
we compare cumulative demand with supply within each profit class.
Here an item may also be needed for a switch, so these tests alone
do not account for all possible uses.

A bin chooses an ordinary list, a list with one high item and a
main part, or a pair with an offer. Before selecting any switches,
we must certify that the proposed uses of each physical item are
compatible. Reserve items for the normal choices and also reserve
the nonprimary items in \emph{all} offers. The primary retained in
a switch is already charged to the normal pair.

\topic{Primary items}

At bin $i$ give each allowed list $l$ a variable $x_{il}\ge0$ with
$\sum_l x_{il}=1$. Only lists fitting the bin with the stated profit
tests are allowed. Every recorded count is the sum of its contributions
weighted by $x_{il}$. Type I and II lists record
the actual distinct $A,B$. An ordinary primary slot accepts any
primary within its size limit, whereas a single-high list requires
a high item within its limit. Assign the reservations and high
requests fractionally to eligible physical
items, with capacity one per item including all the actual $A,B$
incidences. For example, if $q$ denotes an ordinary or high primary
position of list $l$ at $i$, use variables $f_{ilqj}$ on its eligible
items. With $P_{il}=\{A,B\}$ on pair lists and empty otherwise, impose
\[
 \sum_j f_{ilqj}=x_{il},\qquad
 \sum_{i,l,q} f_{ilqj}+\sum_{i,l:\,j\in P_{il}}x_{il}\le1,
 \qquad f_{ilqj}\ge0 .
\]
All reservations are made before switching.

\topic{Medium and tiny items}
For a medium item $j$, let $u_j$ and $v_j$ be the fractions reserved
for ordinary lists and for lists with a single high item, respectively.
Let $w_j$ be its fractional use in all offers, including occurrences in
$J$. The variables are nonnegative and satisfy $u_j+v_j+w_j\le1$.
For every size prefix $S$ of a medium class we require
\[
 U(S)\le\sum_{j\in S}u_j,\qquad
 D_{\rm high}(S)\le\sum_{j\in S}v_j,
\]
where $U(S)$ counts the original ordinary slots and $D_{\rm high}(S)$
counts the main and donor slots. If $\sum_{j\in S}v_j\ge R$, we impose
$D_{\rm high}(S)\le .8\sum_{j\in S}v_j$. We guess the first such
prefix and fix the individual reservations in the preceding prefix
as in \loc{a1}. For each tiny item we impose unit
capacity on the sum of its fractional uses in all offers, including
$J$, explicit supplements and fractional vectors. Also require $h$
per density request in every prefix from the total tiny profit there
less the offer usage.

\topic{Constraints for rounding}
For every ordinary order impose the linear inequalities
$D\le U$ and $D\le(1-1/K)U+1$ from \loc{deletion}, and impose the donor
inequalities of \loc{a1}. Guess the short prefixes and quotas of
Sections~\ref{sec:s4} and~\ref{sec:a3}. A cutoff only has to be
tested where one of the counts changes. In particular, when a
constraint starts at a given count, guess the first key reaching
it and fix the earlier entries as described in \loc{s4}.

\ssub{hallgoal}{Joint demand for primary items}
An ordinary primary slot and a high request may both need the same
small high item. By Lemma~\ref{lem:prefix}, the relevant supply
$V(x,y)$ is the union of the primaries of size at most $x$ and the
high items of size at most $y$, counted once. We may take $x\le y$,
since increasing a smaller high cutoff to $x$ leaves the union
unchanged. Either prefix may be empty.

Table~\ref{tab:counts} defines the fractional counts before switching.
We count positions of pairs at the actual sizes of the two items.

\begin{table}[htbp]
\centering\small
\caption{Contributions to the joint demand for primary items at $x\le y$.}
\label{tab:counts}
\smallskip
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
List & Count & Positions included\\
\midrule
Ordinary & $U(x)$ & Primary slots of limit at most $x$ before deletion\\
Single high item & $H(y)$ & High requests of limit at most $y$\\
Type I & $I(x)$ & Both positions, each counted if its size is at most $x$\\
       & $W(x,y)$ & The larger item if it is high and $x<b\le y$\\
Type II & $A(y)$ & The smaller item if $a\le y$\\
        & $B(x)$ & The larger item if $b\le x$\\
\bottomrule
\end{tabular*}
\end{table}

The fractional assignment gives
\begin{equation}\label{eq:a10}
 \underbrace{U(x)+I(x)+B(x)}_{S(x)}+A(y)+H(y)+W(x,y)\le V(x,y).
\end{equation}
Indeed, each term reserves items in the union. The smaller item of
every type II pair is high, which explains the argument $y$ of $A$.

Why single out $S(x)$? For each of its three terms we can save
a constant fraction of the positions on long prefixes. Ordinary
lists admit deletions, a type I switch removes a normal pair, and
a type II switch removes a second slot. In contrast, a type II
switch still needs the smaller primary. Many bins may need a very
small first item and a much larger second item, making $A(y)$
arbitrarily large compared with $S(x)$. Even a small relative
error in $A(y)$ could exhaust the savings in $S(x)$.

Count every primary used by a switch as spent whenever it belongs
to the union. For type II let $Q(x,y)$ count the remaining first
slots through $x$ together with switched smaller items through $y$.
The key is to measure the error in this count on the scale of
$S(x)$. For a small constant $\gamma>0$ our goal is
\begin{equation}\label{eq:a5}
 Q(x,y)\le
 \begin{cases}
 \ceil{A(y)},&S(x)<R,\\
 A(y)+\gamma S(x),&S(x)\ge R .
 \end{cases}
\end{equation}
The ceiling introduces an error strictly below one. On short prefixes we will
keep every other count within its bound, so integrality will remove
even this error.

\topic{Fixing the small sizes}
We use the finite ordered set of all possible primary size cutoffs.
Include the empty prefix, input sizes, slot limits, possible values
of $r$, and nonnegative differences of a bin capacity and a possible
$r$. These differences allow the second limit of a normal pair to
change if we assign it a different capacity. Let $x_*$ be the last
key with $S(x_*)<R$, using a negative key for the empty prefix.
Guess this key, and fix all contributing ordinary lists and pairs in
their original bins. For a fixed pair specify its two physical items
and type, leaving its supplement variables free. A fixed pair that
does not switch will use ordinary primary slots at its original two
sizes. Forbid all other contributions to $S(x_*)$ and require
$S(x)\ge R$ at subsequent keys. Only a switch actually consumes the
specified retained item. An unswitched pair requests two slots.

Guess the integer totals of each pair type and of the unfixed type II
pairs with $r\le x_*$. Unfixed type I pairs have $a>x_*$ and unfixed
type II pairs have $b>x_*$. Guesses for short ordinary, high, medium
and tiny orders fix only lists outside the pair types. All these
guesses are available in the integral witness. We have a rational LP
of polynomial size, and from here on we take any feasible solution.

\sub{grouping}{Grouping the fractional pairs}
The LP can split one bin between an ordinary list and a pair. A
switch, however, commits an entire bundle to a single bin. We group
the fractional pairs so that each switch displaces exactly one unit
of normal demand. The grouping must also protect the first-slot
bound~\eqref{eq:a5}.

\ssub{a4}{Blocks of unit mass}
We keep the original capacity $C$ as a label on each fraction of
a list. In a specified order, split the pair lists into consecutive
\emph{blocks} of mass one, splitting an offer at a boundary if
necessary. Each block can propose at most one switch. We specify
in advance which unit of normal lists that switch will replace.
Different switches replace different blocks. Each fixed pair has
its own bin and replaces itself.

\topic{Type I}
Sort unfixed lists of this type by increasing $C$. An offer from
block $i$ replaces block $i+1$, and the last block makes no offer.
For example, if a block mixes capacities $6$ and $8$, a selected
bundle might need size $8$. It fits every capacity in the next
block. This shift costs just one opportunity to switch. Consecutive
blocks can both propose switches, since the bundles replace distinct
blocks. A switch uses the actual $B$ of its offer. The normal lists
that remain ask for two primary slots, so they have no prior claim
on that particular $B$.

\topic{Type II}
Here we need to control both the first size limit and the capacity.
For a block $j$ of unfixed lists, let $r_j$ be the smallest $r$ in
the block. We specify the order of the blocks in \loc{bands}. If
block $j$ stays normal and receives capacity $C$, its limits are
$r_j$ and $C-r_j$. Every label $C$ in that block satisfies
$C-r_j\ge C-r\ge b$, so this only makes the second request easier.
If a switch replaces block $j$, we give it a smaller capacity
label $\sigma_j$, called its \emph{start}. Write $C_j^{\min}$ for
the smallest capacity in the block. We need the switched bundle
to fit within $\sigma_j$ and we need
\begin{equation}\label{eq:a4}
   r_j\le\sigma_j\le C_j^{\min},\qquad r_j\le .8C_j^{\min}.
\end{equation}
Think of $\sigma_j$ as the capacity already committed to block $j$.
Raising the label from $\sigma_j$ to $C$ consumes one more bin of
capacity greater than $t$ precisely for $t\in[\sigma_j,C)$.
A switch frees this entire interval.

Figure~\ref{fig:interval} illustrates a block with $r_j=\sigma_j=4$ and two possible capacities,
$8$ and $10$. At the cutoff $t=9$, only the longer of the two
intervals uses a bin of capacity greater than nine.

\begin{figure}[htbp]\centering
\begin{minipage}{.92\linewidth}
\centering
\barname{Capacity 10}\segmentbox{softblue}{108}{First limit $4$}\segmentbox{softgreen}{162}{Second limit $6$}\\[3pt]
\barname{Capacity 8}\segmentbox{softblue}{108}{First limit $4$}\segmentbox{softgreen}{108}{Second limit $4$}\segmentbox{emptyarea}{54}{}\\[3pt]
\barname{After a switch}\segmentbox{softblue}{108}{Whole bundle}\segmentbox{emptyarea}{162}{}%
\end{minipage}
\caption{Capacity requirements before and after a type II switch. The two possible endpoints are 8 and 10, and the start is 4.}\label{fig:interval}
\end{figure}

Moving the normal pair from capacity ten to eight makes its second
slot harder to fill. A switch goes further in saving capacity and
removes the second request altogether. This is how a switch can
help both the assignment of bins and the assignment of items.

\ssub{bands}{Grouping pairs according to the available supply}
Sorting by $a$ is attractive for controlling $Q(x,y)$. A counted
first slot has limit $r_j\le x\le y$, so some member of its block
satisfies $a\le y$. A counted switch also uses an item with $a\le y$.
If each switch replaces its own block, we charge at most once per
block. Only the block straddling $y$ can contribute more than its
fractional mass through $y$. We seek groups in which one common
start lets every switch replace its own block.

All unfixed lists with $r\le x_*$ form such a group. Its mass is
integral by our guess. Sort by $a$ and use start $x_*$. A switch
fits because its size is at most $r$, and every capacity here is
at least $b>x_*$.

Beyond $x_*$, the error budget in \eqref{eq:a5} grows with $S(x)$.
Partition the long cutoffs into \emph{bands} by the rule
\[
             N\le S(r)<2N,\qquad N=R,2R,4R,\ldots .
\]
For any band containing a cutoff, even if no pair has its $r$ in
this band, let $z$ be the first key with $S(z)\ge2N$,
or $+\infty$ if no such key exists. Thus every $r$ in the band
is below $z$. The bands are determined by the LP solution.

If $C\ge z$ we can use a common start. To leave space between
this start and the capacity, use start $.85z$ for $r\le.85z$.
For $r>.85z$ use start $z$, observing that then $C\ge r/.8>17z/16$.
Sort each of these two groups by $a$ and keep its full blocks, each
replacing itself. Put the fractional remainders into a common pool
across all bands.

The lists with $C<z$ go directly into that pool. There are at most
$2N$ units of such lists from this band since $b\le C<z$ and $B$
is part of $S$. Including the two remainders gives at most $2N+2$.
This bound is why we grouped by $S(r)$.

Sort the common pool by $r$. Its mass is integral by subtraction.
Use $\sigma_j=r_j$ and let a switch replace the next block, as
for type I. The switched bundle fits because its own $r$ is at
most the next block's minimum $r$. Hence \eqref{eq:a4} holds
throughout. We will also use the separation
$\sigma_j\le(16/17)C_j^{\min}$, valid except at the common start
$x_*$. In the pool it follows from $r_j\le .8C_j^{\min}$, and
in the other groups it follows from the choice of start.

\ssub{firstslots}{The first item of each pair}
We can now state which counts of switches will suffice for
\eqref{eq:a5}. Fixed type II pairs cost at most their own contribution
to $A(y)$ because $x\le y$. In the rest of this subsection we consider only the
unfixed pairs.

\emph{Short cutoffs.}
For $S(x)<R$ only the initial group with $r\le x_*$ contributes
normal first slots through $x$. The entire charge of this group
is at most the ceiling of its mass through $a\le y$, by the sorted
order. For $r>x_*$ require the number of switches with $a\le y$ to
be at most their original mass there. This last count is integral,
so it can be moved inside the first ceiling. Adding the fixed
pairs gives the first line of \eqref{eq:a5}.

\emph{Long cutoffs.}
For $x$ in band $N$, count the entire initial group and all
nonpooled blocks of earlier bands, since $a\le r\le x\le y$.
Account for earlier pooled lists only in the common pool. In the current
band, the two groups sorted by $a$ cost at most their mass through
$y$ plus two. For the common pool, count normal blocks starting
through $x$ together with selected offers with $r\le x$. They cost
at most the pool mass through $r\le x$ plus two. One unit covers
a block straddling $x$. Each switch from an earlier full block
cancels a normal block within this prefix, except possibly the
last one, which can move beyond the prefix. This costs at most
one more unit.

There are two remaining sets of switches to check. One comes from
the common pool of the current band with $x<r<z$ and $a\le y$.
The other comes from all later bands with $r\ge z$ and $a\le y$.
For each set it suffices that the number chosen be at most its
mass plus $\gamma N/4$. All these charges use disjoint portions of
$A(y)$. The constant losses are at most $\gamma N/2$ for large $R$,
proving the second line of \eqref{eq:a5} subject to these tests.

\ssub{capacity}{Reserving capacities for type II blocks}
We next separate the assignment of bins to type II blocks from
the choice of switches. Remove the fixed bins and their
positions. Let $T(t)$ be the total mass of unfixed type II labels
strictly greater than $t$. Reserve bins whose number above $t$ is
exactly $\floor{T(t)}$ at every cutoff. Take differences at
consecutive capacities. The jump of the rounded count cannot exceed
the integer number of bins at a capacity, and the total mass is
integral. The remaining labels fit fractionally in the other bins by
sorted assignment, since at every cutoff we rounded the reserved
count down.

For each unfixed type II block $j$, treat its unit mass of labels
as a probability distribution on capacities $C_j$. This describes
the fractional assignment before any random choices. Put
\[
 D_0(t)=\sum_j\Pr(\sigma_j\le t<C_j),\qquad
 K(t)=\floor{T(t)}-\#\{j:\sigma_j>t\}=\floor{D_0(t)} .
\]
Here $D_0(t)$ is the expected number of intervals covering $t$,
their \emph{depth}. The equality for $K(t)$ follows because
$\sigma_j\le C_j$ and the number of starts above $t$ is integral.
Thus $K(t)$ is the depth allowed by the reserved bins once we
account for the starts. Using only the minimum endpoints $C_j^{\min}$
would satisfy every depth bound, since the resulting depth is
integral and at most $D_0(t)$. But a lower endpoint reduces the
second limit $C_j-r_j$ and can make that slot harder to fill.
We want to preserve the original distribution whenever possible.

A switch removes its interval. Let $D(t)$ be the expected depth
from the blocks that remain after the switches are fixed, and let
$D'(t)$ be their actual depth when we independently draw their
endpoints. We will shorten intervals only if $D'(t)>K(t)$ somewhere.
For this plan to work, we need enough switches at cuts where many
intervals overlap. At cuts with few intervals, we will bound how many
second requests can be affected by shortening them.

\sub{a5}{Selecting the switches}
Each block now specifies a trial and the block that its switch
would replace. For a fixed pair the trial replaces its own bin.
Apply Lemma~\ref{lem:sample} to these trials. By the LP and the
decomposition of \loc{offer}, all explicit offers together use at
most one unit of mass per item.

For the weight bound in Lemma~\ref{lem:sample}, $W=6$ suffices.
The retained primary and at most three members
of $J$ have weight one each. The other items have total weight at
most two, since we stopped at the target and the last item has
weight at most one. Take $\beta=.05$ and choose a small rational
$\alpha>0$ with $120\alpha<.001$. A surviving switch keeps at least
$.93\ell$ additional profit. This covers either deficit since
$.93\cdot1.1>1$ and $.93\cdot2>1$. To bound the cost of the
switches from above we count all marks. To bound their savings
from below we use the estimate $Y$ in~\eqref{eq:mom}, whose mean
is at least $.999\alpha Z$ for eligible test mass $Z$.

Choose $\alpha$ small enough to satisfy~\eqref{eq:other} as well.
We can now fix
$\gamma>0$ so that $10\gamma<\min(1/K,.40\alpha)$. This leaves
room for the errors in the joint matching test. We describe the
tests on the marks now and add a depth test in \loc{a6}.
We enforce all tests on the marks in one application of conditional
expectations. The endpoint choices follow in a second application.

\topic{Short prefixes}
We first protect the prefixes in which we cannot afford even one
extra item. For unfixed type I offers with a high $B$, exclude the
first $M$ units of mass in increasing $b$ order. For unfixed type II
offers with $r>x_*$, exclude the first $M$ units in increasing $a$
order. Split an offer at the boundary if necessary and exclude the
whole order if its mass is smaller. The constant $M$ is large
compared with $1/\alpha$ and small compared with $R$.

In either order there are no marks below mass $M$. For larger
prefixes, use geometric ranges of ratio $1.01$ to bound the number
of marks by $1.1\alpha$ times the original prefix mass. The sum of
the failure bounds is $O(1/(\alpha M))$. This proves the short-prefix
requirement of \loc{firstslots}. We will use the bound for high
$B$'s when checking the joint supply of primary items.

\topic{The two sets of switches at a long cutoff}
Fix the band $N$ of \loc{firstslots}. For later bands the set
$r\ge z,\ a\le y$ forms a prefix in $a$. We allow at most the
mass of this prefix plus $\gamma N/4$ marks. Through mass $N$
test both ends of ranges of width $\gamma N/100$. There are
$O_\gamma(1)$ such tests and an additive tolerance of order
$\gamma N$ suffices. Beyond $N$ test the last prefix of each
dyadic range $[v,2v]$ against $v$. Its mean is at most $2\alpha v$
and its variance is $O(\alpha v)$, so the failure bound is
$O_\alpha(1/v)$. The sum over both regimes is
$O_{\gamma,\alpha}(1/N)$, regardless of the total prefix mass.

For the common pool of the current band the set $x<r<z,\ a\le y$
is a rectangle in $(r,a)$ on mass at most $2N+2$. For each coordinate
use a grid of prefixes spaced by $\gamma N/100$ in mass, retaining
both sides of large jumps. Enlarging a rectangle to the grid adds
at most $\gamma N/20$ mass. The number of grid rectangles depends
only on $\gamma$. The variance bound for marks gives total failure
bound $O_{\gamma,\alpha}(1/N)$. Summing over the bands establishes
\eqref{eq:a5}.

\topic{The positions removed by a switch}
The benefit of a switch is measured in the block it replaces.
Assign test values after splitting offers into blocks. Each full
source block has mass one and replaces a distinct block. Thus before
exclusions its weighted contribution equals the test value of that
destination block. For type I this is the mass of positions through
$x$ in that block. The weight is at most two, so divide it by two for
Lemma~\ref{lem:sample} and multiply the resulting bound by two.
The one missed block and the exclusions lose $O(M+1)$ mass.
The weights are nondecreasing in $x$, as are the actual savings.
Applying the prefix tests of \loc{tests} to surviving switches
ensures a saving of at least
\[
         .95\alpha I(x)-\gamma\max(R,I(x)).
\]
A type I switch still spends its retained item $B$. For non-high
$B$'s through $x$, bound the selected count by $1.05\alpha$ times
their original mass plus $\gamma\max(R,I(x))$. Impose the same
bound separately for fixed high $B$'s. The short-prefix exclusion
test already controls unfixed high $B$'s through any cutoff, including
$y$ when we test the union in \eqref{eq:a10}.

For type II give the trial the mass of second positions through
$x$ in the block it replaces. The same lower test gives a saving
of at least
\[
           .95\alpha B(x)-\gamma\max(R,B(x)).
\]
All these tests use the original masses. The losses of $O(M+1)$
are absorbed by increasing $R$. We next show how to assign capacities without losing these savings.

\sub{a6}{Assigning capacities to the blocks}
Recall the type II intervals $[\sigma_j,C_j)$ of \loc{capacity}.
After the switches we would like to draw each remaining endpoint
independently, preserving the fractional distribution of second
limits. Too many intervals may then overlap. We first show how to
repair such an overload and how much the repair costs in second
slots. This analysis determines the tests for both sampling stages.

\ssub{clip}{Shortening intervals to satisfy the capacity constraints}
A switched block keeps just its start. For each remaining unfixed
type II block, first reserve $[\sigma_j,C_j^{\min})$. These
minimum intervals fit by \loc{capacity}. In any order, extend
each toward its sampled endpoint, stopping at the first cut $t$ with no room
to extend farther. Set its endpoint to $t$, so it does not cover
$t$. We call this operation \emph{clipping}.

Why can we stop at a physical capacity? Away from such capacities,
the tail count $T(t)$ is constant. Each start at $t$ raises $K(t)$
by one and raises the occupied depth by at most one. An endpoint
can only lower the occupied depth. Hence the available depth can
decrease only at a physical capacity. At a cut where an interval stops
short of its sampled endpoint we have $D'(t)>K(t)$. Indeed the
intervals already occupying the available space are subsets of
their sampled versions, and the interval that stopped would have
covered $t$ as well.

\topic{Where clipping can matter}
Fix a long primary cutoff $x$. Clipping the endpoint $C_j$ to
$t$ adds a second slot through $x$ only if the new limit is at
most $x$ and the old one exceeds $x$. Consequently
\[
    t-r_j\le x<C_j-r_j,\qquad r_j\le .8t,\qquad t\le5x .
\]
The second inequality follows from \eqref{eq:a4} since we always
keep the minimum endpoint, and it implies the third. Thus we only
need to study depth up to $5x$, even if some of the bins are much
larger.

\topic{Deep cuts and shallow cuts}
For the band $N\le S(x)<2N$, let $u$ be its largest relevant key
and $L_N=\ceil{N^{3/4}}$. We will use switches to prevent overload
at deep cuts and count the intervals affected at shallow cuts.
Take $0<\eta<\alpha/10$ and impose the following two bounds on
$0\le t\le5u$.
\begin{align}
 D_0(t)-D(t)&\ge .8\alpha D_0(t)
                      &&\text{if }D_0(t)\ge L_N, \label{eq:a7}\\
 D'(t)&\le D(t)+\eta\max(L_N,D(t))
                      &&\text{for all }t. \label{eq:a8}
\end{align}
At a cut with $D_0(t)\ge L_N$ these bounds give
\[
 D'(t)\le(1-.8\alpha+\eta)D_0(t)\le\floor{D_0(t)}=K(t)
\]
for large $R$. Hence every stopping cut in this range has
$D_0(t)<L_N$ and sampled depth at most $(1+\eta)L_N$.

Bounding the depth at each stopping cut does not yet bound the
total number of affected slots. We show that a constant number
of cuts together meet all the affected sampled intervals.

Among intervals stopped at $t\le x$ that add a slot through $x$,
take the last such stopping cut. Every one of their sampled
intervals covers it, since all their starts precede or equal
that cut and all their sampled endpoints exceed $x$.
In $(x,5x]$ use consecutive windows of ratio at most $1.04$.
For each window take the first affected stopping cut in it.
Every affected interval in that window with nonexceptional start
covers this cut, since $\sigma_j\le(16/17)t$ and $(16/17)1.04<1$. For
the common start $x_*$ use the first affected cut at or above that
start in the window. Thus the number of new requests is at most
\[
 \big(1+2\ceil{\log_{1.04}5}\big)(1+\eta)L_N=O(N^{3/4})
 \le\gamma S(x)
\]
for large $R$. At $x=0$ only the cut at zero is relevant. At a
short $x$ no new unfixed second limit occurs, since at the minimum
capacity each block still has $C_j^{\min}-r_j\ge b>x_*$ for a
list attaining that minimum.

\ssub{depth}{Controlling interval depth at all cuts}
The lower bound \eqref{eq:a7} concerns the switches. Weight each
trial by the fractional depth at $t$ in the block it replaces and
apply Lemma~\ref{lem:sample}. Once these switches are fixed, the
upper bound \eqref{eq:a8} concerns independent endpoint choices.
The reference depth $D_*$ is $D_0$ in the first step and $D$ in the
second. We keep the bands of the original LP in both steps.

The monotone prefix argument of \loc{tests} cannot be applied
directly. Depth may increase at each start and decrease at each
endpoint. We recover monotone counts in two ways. Up to $u$, we
use the bound on the total mass of endings. Farther out, up to
$5u$, we use the separation between starts and endpoints. Both
bounds must be local to the band, since an error proportional to
the total number of bins could overwhelm $S(x)$.

\topic{Cuts up to $u$}
The mass of endpoints with $C_j\le u$ is at most $B(u)<2N$
because $b\le C_j$ for each original label. Split the line at
every possible start and endpoint into cells with constant
covering sets. Choose a fixed $\delta>0$ sufficiently small
compared with $\eta$ and $\alpha$, and write $L=L_N$.

On $[0,u]$ make consecutive maximal runs of cells in which the total
mass of endings after the first cell through the last is at most
$\delta L$. Start the next run at the next cell, including a large
jump there in its initial value. There are at most
$1+2N/(\delta L)$ runs, since each completed run together with the
next boundary accounts for more than $\delta L$ ending mass.
Within a run starting at $v$, set
\[
 F(t)=D_*(v)+\#\{j:v<\sigma_j\le t\}.
\]
Use only the blocks contributing to the reference process.
The function $F$ counts starts and ignores subsequent endings.
It is nondecreasing and satisfies $F(t)-\delta L\le D_*(t)\le F(t)$.
Split the run into subruns by $F$, with additive steps $\delta L$
up to $L$ and geometric ratio $1+\delta$ above $L$. For an upper
test count intervals meeting the
subrun. For a lower test count intervals covering its entirety.
Their reference masses are bounded above by $F$ at the last cell
and below by $F$ at the first cell less $\delta L$, respectively.
These inequalities follow by counting starts and endings within the
run, and remain valid for fractional endpoint laws.

Throughout a subrun, either bound differs from $D_*(t)$ by at most
$2\delta\max(L,F_{\rm last})$. For a lower test allow for the
exclusions and the first pooled block. Together they cost at most
$2M+1$ in reference mass. By~\eqref{eq:mom}, the quadratic estimate
then has mean at least
$.999\alpha(F_{\rm first}-\delta L-2M-1)$.
Allow deviations of $\delta\max(L,F_{\rm last})$ from the respective
means. For small enough $\delta$ and large enough $L$, these tests
imply~\eqref{eq:a7} and~\eqref{eq:a8} throughout the subrun.

By~\eqref{eq:mom} or independent variance, the failure bound per subrun is
$O_\delta(1/\max(L,F_{\rm last}))$. The additive ranges give
$O_\delta(1)$ subruns below $L$, and the bounds above $L$ form
a geometric sum. Thus each run costs $O_\delta(1/L)$.

\topic{Cuts between $u$ and $5u$}
On $(u,5u]$ use a constant number of windows $(v,w]$ with
$w/v\le1.04$, splitting also at $x_*$ if present. When $u=0$
this range is empty. Within each window we have at most three
monotone counts. Intervals starting by $v$ can only cease to cover
points as we move right. Intervals starting within the window,
except at the common start $x_*$, must extend beyond $w$ since
$C_j^{\min}\ge(17/16)\sigma_j$ and $17/16>1.04$. Their coverage
can only increase. Treat intervals starting at $x_*$ separately,
counting them just once. Their coverage is zero before that start
and nonincreasing from that point on.

For each count test the first and last cells of its additive and
geometric mass ranges as above. This costs $O_\delta(1/L)$ per
window after reducing $\delta$ to allow for the three terms.
Combining the windows with the $O_\delta(1+N/L_N)$ runs up to
$u$ gives a failure bound per band of
\[
 O_\delta\big(1/L_N+N/L_N^2\big)=O_\delta(N^{-1/2}).
\]
The dyadic sum is small for large $R$.

This explains the choice of $L_N$. It is small compared with $N$,
yet large enough for $N/L_N^2$ to be summable over the bands.

\topic{Net cost of second slots}
For the sampled endpoints, before clipping, also bound the count
of second limits $C_j-r_j\le x$ at every long key $x$ by its
conditional expectation plus $\gamma S(x)$. Use the monotone
prefix tests of \loc{tests}. The expectation is at most the
mass of the remaining original second positions through $x$.
In fact $C-r_j\ge C-r\ge b$ on each mass element of the block.
Combining the saving from \loc{a5}, this sampling error and the
cost of clipping, the second slots through a long cutoff cost at most
\begin{equation}\label{eq:a9}
                (1-.95\alpha)B(x)+3\gamma S(x).
\end{equation}

\sub{assign}{Completing the packing}
Fix a feasible solution of \loc{a2} and form the blocks of
\loc{grouping}. Use the parameter order in \loc{proofA}.

\begin{claim}[Joint selection of switches and capacities]\label{clm:switches}
In deterministic polynomial time we can select disjoint switches
and assign the unfixed type II blocks to their reserved bins.
The same choices meet the tests in \loc{a5}, bound~\eqref{eq:other},
\eqref{eq:a5} for $x\le y$ and~\eqref{eq:a9} for $S(x)\ge R$.
\end{claim}
\begin{proof}
First apply conditional expectations to the marks,
imposing the tests of Sections~\ref{sec:tests} and~\ref{sec:a5}
together with~\eqref{eq:a7}. Resolve conflicts as in Lemma~\ref{lem:sample}.
This fixes the savings, the consumption in~\eqref{eq:other} and the
first-slot bound~\eqref{eq:a5}. For these fixed switches, apply
conditional expectations to the endpoint choices for~\eqref{eq:a8}
and the second-slot counts. With the parameters of \loc{proofA},
the depth tests of \loc{depth} and the other tests in each stage
have total failure bound below one. The second stage changes no
switch. Clipping gives~\eqref{eq:a9}. Assign the unfixed type II
blocks by sorted capacity, leaving fixed pairs in their own bins.
Indeed, at each cutoff the number of labels above it is the number
of starts above it plus the final depth. By the definition of $K(t)$,
this sum is at most the number of reserved bins above the cutoff.
\end{proof}

Outside the reserved type II bins, replacing a type I block by a
switched bundle preserves the fractional capacity assignment of
\loc{capacity}. Each switched bundle fits every label it replaces.
In increasing order of size, put these bundles in the smallest
available bins they fit. If the fractional assignment used larger
bins for such a bundle, the displaced mass of the chosen bin can
move to the vacated space there.

The normal lists left in these bins can now be rounded together.
We keep fixed lists in place. Each remaining positive-weight list
can be assigned to any bin of sufficient capacity, always retaining
its original capacity label. Split its fractional assignment among the
eligible bins as obtained above and use the quota construction of
\loc{a3}. The switches do not change the high-list quotas in
Lemma~\ref{lem:donors}, since they replace only pair lists.
Record separate orders for ordinary and
type I primary slots, each kind of medium demand, tiny requests,
high requests and donor indicators. Take
$0<\eps<\min\{\gamma,1/(4K),\xi/4,.001\}$. Decide which high
requests will be replaced by donor parts. It remains to show that
we can fill all surviving requests simultaneously.

\ssub{a7}{Verification of the joint matching conditions}
The crucial check is Hall's inequality on the two overlapping
orders of primary items.
\begin{lemma}\label{lem:jointA}
After the rounding and transfers described above, all remaining
primary slots can be filled by distinct unused items.
\end{lemma}
\begin{proof}
Fix $x\le y$ and consider the union in~\eqref{eq:a10}. Count switched
primaries in the union as already used. By Lemma~\ref{lem:prefix} it
suffices to show that this count plus the demand of the remaining slots
is at most $V(x,y)$.

\emph{Long cutoffs.}
Suppose $S(x)\ge R$. For ordinary slots the rounding error is at
most $\eps S(x)$, and the additive one in the deletion bound is at
most $\gamma S(x)$ for $R\ge1/\gamma$. Thus the ordinary primary
demand is at most $(1-1/K)U(x)+2\gamma S(x)$.
By Lemma~\ref{lem:donors}, high requests contribute at most $H(y)$.
Type II costs at most $A(y)+(1-.95\alpha)B(x)+4\gamma S(x)$
by \eqref{eq:a5} and \eqref{eq:a9}.

For type I, surviving normal requests through $x$ cost at most
$(1-.95\alpha)I(x)+2\gamma S(x)$ after rounding the lists. For the switched
items charge non-high $B$ through $x$, fixed high $B$ through $x$,
and unfixed high $B$ through $y$. For fixed high $B$ in $(x,y]$ charge
their full original mass. The tests in \loc{a5} bound this total by
\[
 W(x,y)+1.1\alpha I(x)/2+2\gamma S(x).
\]
Indeed, each type I $B$ through $x$ has its own $A$ through $x$,
so at most $I(x)/2$ mass of retained candidates lies there. Their
three populations are disjoint. For unfixed high $B$'s the prefix
test through $y$ also charges $1.1\alpha$ times their mass in
$(x,y]$, which fits within their share of $W(x,y)$. The fixed
high $B$'s in this interval use the remaining share. Subtracting
all charges from the left side of~\eqref{eq:a10} leaves savings of
at least
\[
 U(x)/K+.40\alpha I(x)+.95\alpha B(x)-10\gamma S(x)\ge0
\]
when $10\gamma<\min(1/K,.40\alpha)$.

\emph{Short cutoffs.}
For $S(x)<R$ the relevant ordinary lists and contributing type I
pairs and type II second positions are fixed. A fixed switch cannot
increase its charge through $x$, and any fixed high $B$ in $(x,y]$
is covered by $W(x,y)$. Unfixed type I pairs have $a>x_*$, so can
charge only a switched high $B$ through $y$, covered by their part
of $W(x,y)$ by the initial exclusion test. Unfixed type II second
positions cost zero here. The only possible excess over \eqref{eq:a10} is
$\ceil{A(y)}-A(y)<1$. The actual joint charge and the supply are
integers, so Hall's inequality holds in this case as well.
\end{proof}

\topic{Medium and tiny items}
By~\eqref{eq:other}, in each medium class the switches consume at most the
original fractional reservation in every size prefix. The retained
ordinary medium demands fit their reservations by \loc{ordinary} and \eqref{eq:prefix},
using exact short lists and $\eps<1/(4K)$ on long prefixes.
The main and donor parts of \loc{a1} fit by their $.8$ bound on long
prefixes and their exact demands on short ones. Thus all medium slots can be
filled simultaneously across the lists within each class.

For any density prefix with original demand $D$, at least
$hD-\xi h/4$ profit is still available. For $0<D<R$ the request
count is unchanged and integral, so $D\ge1$ and the loss $\xi h/4$
fits within the slack $\xi hD$. For $D\ge R$ the rounded count
is at most $(1+\eps)D$. Since $\eps<\xi/4$, the available profit
still covers $(1-\xi)h$ per rounded request.
An empty original prefix stays empty. Fill the tiny requests using
Lemma~\ref{lem:tiny}, then execute the transfers of donor parts. Actual sizes
are at most the charged limits. Every switch has profit at least
one. So do the normal primary pairs, the ordinary lists and all
bundles completed by donor transfers. Every physical bin has exactly one
bundle and all chosen items are disjoint.

\sub{proofA}{Algorithm and proof of Theorem~\ref{thm:arbitrary}}
For each threshold, the algorithm proceeds as follows.
\begin{enumerate}
\item Assign singletons. Enumerate the counts, short prefixes and
fixed lists of Sections~\ref{sec:ordinary}--\ref{sec:a2}. Solve the LP
in each branch and decompose the offers.
\item Form the blocks and reserve capacities for type II. Select
switches by conditional expectations, including the depth tests
in~\eqref{eq:a7}. Determine the endpoints, shorten the intervals and
assign the resulting bundles and lists to bins.
\item Round the remaining lists subject to the quotas. Match the
primary and medium items, assign the tiny items, and transfer donor
parts. Accept a branch upon verification of the packing.
\end{enumerate}
\begin{proof}[Proof of Theorem~\ref{thm:arbitrary}]
If a witness of value two exists, preprocessing leaves a witness
on the remaining bins by \loc{ordinary}. The witness certifies one
feasible LP branch in \loc{a2}, including the donor requirements.
For any feasible solution of that branch, Claim~\ref{clm:switches}
gives the switches and the assignment of the type II blocks.
There is exactly one bundle per bin. The number of reserved type II
bins equals the integral number of unfixed type II blocks, each
type I switch replaces one unit of normal demand, and donor transfers
change only bin contents. Lemma~\ref{lem:jointA} and the remaining
checks in \loc{a7} supply distinct items at the required profits.
Restoring the initial singletons gives minimum profit at least one.

Choose the representation constants and $K$ first. Choose $\alpha$
for the nonprimary tests and \eqref{eq:mom}, then $M$ for the two exclusions.
Take $\gamma$ small compared to $\alpha$ and $1/K$, then $\eps$
small enough for the list and tiny-item estimates. Take $\eta$ and
the spacing parameter $\delta$ as in \loc{depth}. Finally choose $R$ sufficiently
large for all estimates. The number of exact quota categories is
bounded independently of $R$. Failure bounds can, for example, be
made less than $1/8$ for each of the nonprimary tests collectively,
the initial exclusion tests collectively, and the remaining tests
of each stage collectively.

All ordinary and donor lists have constant length. Limits use input
sizes, the stated geometric keys and density thresholds from the
input. The number and bit lengths of geometric keys are polynomial
in the input length, including when positive sizes are very small.
Before decomposition, each pair offer names only constantly many
items explicitly and has polynomially many fractional coordinates. Short guesses specify
only constantly many entire lists or physical pairs and constantly
many cutoffs and quotas. All LPs and subsequent rounding steps take
polynomial time with rational data. In particular, $L_N$ can be
computed as the least integer whose fourth power is at least $N^3$.
There is no enumeration over profit units. The algorithm verifies
the actual packing before returning it. Lemma~\ref{lem:search} with
$(u,v)=(2,1)$ now gives the ratio.
\end{proof}

%% file: identical.tex
\sect{b1}{An algorithm for identical capacities}
We prove Theorem~\ref{thm:identical} by solving the threshold problem
of \loc{s1}. A witness earns at least three in every bin. We must earn
at least two, without knowing the witness. Thus we can no longer set
aside an item worth one as a complete bin, as in \loc{ordinary}.

Normalize the common capacity to one. If it is zero, discard all
positive-size items before setting the capacity to one. This leaves
the feasible bundles unchanged. Keep the profit classes and the
constants $h,\xi,\rho,K$ of \loc{s2}. In particular, a \emph{primary}
item has profit at least $.9$. We choose new error tolerances and
selection rates for this section.

The key difficulty is a bin with three primary items worth about one
each. All three together easily reach two, but a pair can fall just
short. Keeping all three may leave no room to round their sizes.
Identical capacities give us a way out. If we can free one item of
size at most $1/3$ in each of three such bins, those items alone fill
an extra bin to profit at least $2.7$.

We first classify the witness bins and explain how to gain either
extra bins or extra items. We then encode these choices in one LP.
The main issue in rounding the LP is that the same item might serve
several purposes. We will use a matching to commit it to just one.

\sub{ordinaryB}{Singletons, pairs and ordinary lists}
In a witness bundle $X$, write $p_1\ge p_2$ for the two largest
profits, padding with zeros, and put $\theta=10^{-3}$. We first look
for a complete bin whose profit can be certified without rounding.
If $p_1\ge2$, reserve the corresponding singleton. Otherwise reserve
the two top items as a pair if both are worth at least one, or if
$p_1\ge 1+\theta$ and $p_2\ge1-\theta$. Test pairs using their actual
profits and sizes, requiring total size at most one. All remaining
bundles have $p_1<2$ and $p_2<1$.

\topic{When one item can be discarded}
Suppose $p_2\le1-\theta$ or $p(X)\ge3+\theta$. If the total profit
reaches four, trim $X$ to the shortest prefix of profit at least four
in decreasing profit order. The trimmed profit is below six since
$p_1<2$. If the most profitable item is primary, protect it as the
\emph{anchor}. Deleting any other item leaves at least
$3-(1-\theta)=2+\theta$ in the first case and more than
$(3+\theta)-1=2+\theta$ in the second. With no anchor, even the
largest profit is below $.9$, so we may delete any item.

For a primary or medium item, cap its profit at two and round down to
a multiple of $10^{-5}/K$. The cap is immaterial in these bundles.
Count the rounded profit of the anchor, and use slots with rounded
profits and actual sizes for the other nontiny items. Group the tiny
items by Lemma~\ref{lem:tiny}. The total loss is at most
$2h+12\xi+10^{-5}<\theta$. We can therefore apply
Lemma~\ref{lem:delete} to the nonanchor slots across all rounded
profit classes. As before, we call the resulting lists ordinary.
The original slot items, including those whose requests we deleted,
are all available as supply. A candidate list must fit the bin and
have counted profit at least two after deletion.

\topic{The remaining bundles}
Now $p_2>1-\theta$, so the pair rule would have applied if
$p_1\ge1+\theta$. Hence
\[
  1-\theta<p_2\le p_1<1+\theta,\qquad
  3\le p(X)<3+\theta .
\]
The first two items are primary, and four primaries would be worth
at least $3.6$. Thus there are exactly two or three. Denote the
nonprimary remainder by $F$ and put $f=s(F)$ and $t=p(F)$.
With two primaries, subtracting $p_1+p_2$ gives
$1-2\theta\le t\le1+3\theta$. With three, the third primary is
worth at least $.9$, so $t<.1+3\theta<.104$.
Set $\tau=.01$. When $f\ge\tau$, discarding some of $F$ can free
enough space to round sizes. When $f<\tau$, we will use items of
$F$ across bins.

\sub{twoB}{Bins with two primary items}
In this case the two primaries fall short of two by at most
$2\theta=.002$. The remainder has enough profit to cover this
shortfall twice, even after rounding. Indeed, take items of $F$
until their profit first reaches $.02$. The last item is worth less
than $.9$, so this part is worth less than $.92$. The other part
is worth more than $1-2\theta-.92>.02$. Group the tiny items
separately within each part by Lemma~\ref{lem:tiny} and round the
other profits down as in \loc{ordinaryB}. Either part completes the
pair, since the rounding loss is below $\theta$.

\topic{Space for rounding}
If $f\ge\tau$, keeping the part of smaller size frees at least
$\tau/2=.005$ space. Round all size limits up to multiples of $10^{-4}/K$,
including the primary sizes and the limits for tiny requests. The
increase is below $.001$. We call this the \emph{fine grid}. All
these lists have bounded length and use only a constant number
of sizes and rounded profits. We can guess the exact multiplicity
of every list. Each nontiny position now needs one item of the
specified rounded profit within the stated size bound. Tiny requests
keep the density thresholds corresponding to their rounded limits.

\topic{Sharing the remainder}
If $f<\tau$, even the smaller part may leave too little room to
round a size. Let $r$ be the number of these bins. Order them by
increasing $f$ and pair consecutive bins $i,j$. Each of the two
parts of $F_i$ fits beside either primary pair because the original
remainders had sizes $f_i\le f_j$. Use one part in each bin, saving
\emph{all} of $F_j$. An unpaired bin uses its own first part.

Three saved sets $F_j$ fit into a single bin, since their combined
size is at most $3\tau$. Even accounting for six separate applications
of Lemma~\ref{lem:tiny}, their counted profit is at least
\[
 3(1-2\theta)-6(2h+12\xi)-10^{-5}>2 .
\]
There are $\floor{r/2}$ saved sets, hence $\floor{r/6}$ extra
lists. Of the $r+\floor{r/6}$ lists constructed, we need only $r$
as demands. Keep the nontiny items of \emph{all} these lists as
supply, in a separate size order for each rounded profit. None
of these lists needs an anchor.

This surplus plays the role of the deletions in \loc{ordinary}.
To see it, choose $r$ lists uniformly without replacement. For
$r\ge42$ each position is retained with probability at most $.9$.
The demand never exceeds supply in any prefix, and in all sufficiently
long prefixes we can keep a fixed positive fraction of the supply
unused. We justify this simultaneous statement below when considering
the other random choices in the witness. For $r<42$ there are fewer
than $50K$ positions to fix exactly.

\sub{b2}{Bins with three primary items}
The three primaries alone earn at least $2.7$. If $f\ge\tau$,
drop $F$ and round the three sizes up on the fine grid.
Otherwise call a primary \emph{small} if its size is at most $1/3$
and \emph{large} if it is larger. If all three are small, any
three small primaries fit, so it suffices to prescribe three such
positions per bin. We guess the counts in both cases.

Three large primaries cannot fit. The remaining triples thus have
one or two small members and $f<\tau$. For each primary $j$, let
$d_j=1-p_j$ be its deficit from one, possibly negative. If we omit
$j$, the other two members together with $F$ earn at least
$3-p_j=2+d_j$. The pair alone therefore earns at least $2+d_j-t$.
This calculation gives three ways to handle a triple.

\topic{Reserving a pair}
If a large member has $d_j\ge t$, we can omit $F$ as well. The
other two members have profit at least two and size sum less than
$2/3$. This gives a second rule for reserving a pair. Allow any
two primary items of true profit sum at least two whose sizes,
rounded up to multiples of $1/20$, sum to at most one. We call
this the \emph{coarse grid}. The pair just obtained passes this
test even after rounding.

\topic{Releasing a small item}
If instead a small member $j$ has $d_j\ge t/4$, write $u,v$ for
the other two. The profit they lack satisfies
\[
 q=\max(0,2-p_u-p_v)\le 3t/4 .
\]
We can therefore keep $u,v$, complete their profit with items of
$F$, and free $j$ for another bin. We call this a \emph{release}.
The corresponding offer requires all three primaries, even though
they will go to different bins. They must fit together, and the
offer designates the small item $j$ to release. Its nonprimary
supplement has target $\ell=5q/4$ and size bound
$\min(\tau,1-s_u-s_v)$. For $q=0$ use no supplement.
The original $F$ meets both bounds since $5q/4\le15t/16$.
The extra profit lets us lose part of the supplement to conflicts
and still cover the shortfall $q$.

Every successful release completes one bin with $u,v$ and the
supplement. Every three released items give an additional bin.
We will exploit this gain even though only a small proportion of the
offers can be guaranteed to succeed. For the others we still have
the possibility of using plain triples.

\topic{Packets for other triples}
In every remaining triple, $d_j<t$ for large members and
$d_j<t/4$ for small members. From here on, we use $q$ for the
\emph{level} of such a triple, namely its largest deficit
$q=\max_j d_j$. Then $0<q<t$, since $p_2<1$. Each member is worth at least $1-q$.
The remaining set $F$ fits in size $\tau$ and is worth enough to
cover any one member's deficit. Different triples may have very
different levels. We need a way to exchange these remainders while
respecting their profits.

Call a set of nonprimary items of size at most $\tau$ a \emph{packet}
of level $q$ if it supplies profit at least $q/2$. We ask for a packet
by making an offer of initial target $\ell=q$, with no required
items. The set $F$ certifies this offer. A request for level $q$
accepts any packet of level at least $q$. In particular, two items
of profit at least $1-q$ together with four such packets reach two,
and the packets occupy at most $.04$ space. The possible levels are
positive deficits of input items.

We want to use packets rarely, since we might be able to obtain only
a small fraction of the offers. To protect the very highest levels,
fix a large constant $H$. Set aside the first $H$ triples in
decreasing level, or all of them if there are fewer. Guess their
primary items and pack them as plain triples. Their remainders may
still supply packets. Call the other triples of this last case
\emph{active}. In the witness, each active triple can ask for
packets at its own level with at least $H$ potential donors at that
level or higher.

\sub{b3}{Rearranging the active triples}
To use a small fraction of the available packets, we will
change only a few active triples. Each change replaces a large
member by packets and frees an item. Our aim is to turn these
savings into slack in the supply orders. The two cases differ in
the number of large members we can choose to replace.

\ssub{one}{One small member}
Write $A$ for the small item and $B,C$ for the large ones, with
sizes $a,b,c$. We choose a list at $A$. The normal list asks for
two large primary items with size limits $b,c$ satisfying
$a+b+c\le1$. The alternative keeps just one of the two large items
and asks for four packets of level $q$. Both retained primary items
must be worth at least $1-q$ and their sizes rounded up on the
coarse grid must sum to at most $.9$. In the witness either choice
works, since omitting a large item leaves size less than $2/3$.
The new profit is at least $2-2q+4(q/2)=2$.

The two lists impose different requirements on a large item. In the normal
list its size matters and its profit need only reach $.9$. In the
alternative its profit matters and its coarse size class suffices.
Give the normal slots a common supply of large primaries ordered
by increasing size. For each coarse size class give the alternative
slots a separate supply ordered by decreasing profit. We call
each such supply and its requests a \emph{pool}. An item may supply
only one pool.

To obtain a surplus in both kinds of pools, let $\alpha$
be a small positive constant for selecting offers as in
Lemma~\ref{lem:sample}, and take $\lambda=\alpha/10^4$. In the witness
independently use the normal list with probability $1-2\lambda$,
or keep just $B$ or just $C$ with probability $\lambda$ each. Put
each used item in its requested pool. Whenever a large item is
dropped, put it into the size pool or its coarse class's profit
pool with equal probability.

For a particular large item the probability of being requested
in the size pool is $1-2\lambda$. Its probability of supplying that
pool is larger by $\lambda/2$. In the profit pool the corresponding
probabilities are $\lambda$ and $3\lambda/2$. In the witness use
the actual sizes as size limits and the retained item's actual
profit as the profit threshold. Thus for a prefix with $N$ eligible
original positions, in \emph{either} order, supply $U$ and demand
$D$ satisfy
\[
                 D\le U,\qquad \E(U-D)=\lambda N/2.
\]
The expected fraction of triples requesting packets is $2\lambda$. We will use this small rate to cover even their highest
requested levels.

\ssub{two}{Two small members}
Now write $a\le b\le1/3<c$ for the sizes of $A,B,C$. There is
only one large item. If we remove it, the two remaining items
are both small. Instead of keeping each original pair of small
items together, we can regroup them.

Suppose there are $r$ such triples. We assign $r$ items to each
of the roles $A,B,C$, with $A,B$ small and $C$ large. Only the
witness uses the ordering $a\le b$. Each $B$ chooses one of two
options. A \emph{normal} $B$ asks for an $A$ and a $C$ with size
limits $a',c'$ satisfying $a'+b+c'\le1$. A \emph{switched} $B$
asks only for four packets of some level $q$ and must itself be
worth at least $1-q$. We guess an even number $e$ of switched
$B$'s.

Pair the switched $B$'s arbitrarily, each bringing its own four
packets. Even for different levels, each member with its packets
is worth at least one, and each pair fits since $2/3+8\tau<1$.
We have formed $e/2$ bins. After serving the $r-e$ normal $B$'s,
there will be $e$ unused $A$'s. Pair these as well and give each
pair one $C$. If we can make the sizes work, the number of bins
will be
\[
                   (r-e)+e/2+e/2=r .
\]

\ssub{cross}{Matching the remaining small items}
Consider two switched triples in a larger
packing. Their primary sizes are $(.20,.28,.49)$ and $(.25,.29,.44)$.
Suppose that the packets for each switched $B$ are available. Figure~\ref{fig:triple}
shows how to form two new bundles.

\begin{figure}[htbp]\centering
\begin{minipage}{.92\linewidth}
\centering
\barname{First triple}\segmentbox{softblue}{54}{$A_1$}\segmentbox{softgreen}{75.6}{$B_1$}\segmentbox{softgold}{132.3}{$C_1$}\segmentbox{emptyarea}{8.1}{}\\[3pt]
\barname{Second triple}\segmentbox{softblue}{67.5}{$A_2$}\segmentbox{softgreen}{78.3}{$B_2$}\segmentbox{softgold}{118.8}{$C_2$}\segmentbox{emptyarea}{5.4}{}\\[7pt]
\barname{Paired $B$'s}\segmentbox{softgreen}{75.1}{$B_1$}\hspace{1pt}\segmentbox{softgreen}{77.8}{$B_2$}\segmentbox{softrose}{21.6}{$P$}\segmentbox{emptyarea}{94.5}{}\\[3pt]
\barname{Paired $A$'s}\segmentbox{softblue}{67}{$A_2$}\hspace{1pt}\segmentbox{softblue}{53.5}{$A_1$}\segmentbox{softgold}{132.3}{$C_1$}\segmentbox{emptyarea}{16.2}{}%
\end{minipage}
\caption{Rearranging two triples with two small members each. The eight packets together occupy the segment $P$. Gray indicates unused space.}\label{fig:triple}
\end{figure}

The two $B$'s with their packets occupy at most $.65$. The two $A$'s
fit with $C_1$ and occupy $.94$, leaving $C_2$ unused. In the
algorithm we no longer know which $A$ and $C$ originally belonged
to the same triple. We therefore need a condition ensuring that
enough suitable large items remain.

The ordinary prefix inequalities guarantee that all normal requests
can be served, but say little about the $A$'s left over. Two
leftovers of size close to $1/3$ require a $C$ only slightly larger
than $1/3$. We must relate the \emph{large} end of the $A$ order
to the \emph{small} end of the $C$ order.

Write $U,D$ for the numbers of $A$ supplies and normal $A$ requests,
and $V,E$ for the corresponding $C$ counts. Subscripts restrict
supplies by recorded size and requests by slot limit. An item can
be recorded at a size larger than its physical size. We use the
recorded size in every test.

For each order separately we impose the direct prefix inequalities
\[
 D_{\le s}\le U_{\le s},\qquad E_{\le x}\le V_{\le x}.
\]
A new request for a $C$ of limit $t$ uses one unit of slack
$V_{\le x}-E_{\le x}$ at \emph{every} cutoff $x\ge t$.
To complete a pair of $A$'s whose larger size is $a$, it suffices
to request a $C$ of limit $1-2a$. Thus larger $A$'s impose tighter
limits. We bound these requests at all cutoffs by requiring, for
$0\le y\le1/3$ and $1-2y\le x\le1$,
\begin{equation}
 U_{\ge y}-D_{\ge y}\ \le\ 2(V_{\le x}-E_{\le x}). \label{eq:cross}
\end{equation}
The left side measures how many $A$'s of size at least $y$ must
remain unused even if every slot of limit at least $y$ takes one.
The factor two on the right comes from pairing these leftovers.

\begin{lemma}[Completion of the triples]\label{lem:cross}
The direct prefix inequalities and \eqref{eq:cross} suffice to
complete the $r$ bins when $e$ is even.
\end{lemma}
\begin{proof}
Scan $A$ sizes and slot limits in decreasing order. At a tie,
queue all slots first. Assign each arriving item to a waiting slot
if possible. To see that this fills all slots, start with a
feasible assignment, which exists by the direct prefix conditions.
When the scan chooses an item for a waiting slot, that slot's
previous item is no larger and can replace the chosen item in its
old slot, if any. If no slot is waiting, all later limits are
strictly smaller than the current size.

After scanning through size $z$, the number of unmatched supplies
seen so far is
\[
 k(z)=\max\big\{0,\ \max_{y\ge z}(U_{\ge y}-D_{\ge y})\big\}.
\]
Indeed, we leave an item unmatched only when the queue is empty.
At such a step the cumulative excess of supplies over slots reaches
a new positive record. Once an item has been left unmatched, no
later slot can take it.

Pair the $e$ leftovers in decreasing order. For a pair whose larger
recorded size is $a$, request a $C$ of size at most $1-2a$.
At cutoff $x$ put $z=(1-x)/2$. Exactly $\ceil{k(z)/2}$ new
requests have limit at most $x$, since the larger items of the
pairs occur at odd positions. If $z>1/3$, this number is zero.
Otherwise every $y\in[z,1/3]$ satisfies $1-2y\le x$, so
\eqref{eq:cross} bounds $k(z)$ by $2(V_{\le x}-E_{\le x})$.
The prefix slack is integral, hence it covers $\ceil{k(z)/2}$
requests. Lemma~\ref{lem:prefix} now fills the new and normal
$C$ slots together.
\end{proof}

\ssub{margin}{Slack in the coupled inequalities}
Choose the packet option at each original $B$ independently with
probability $\lambda$, using the original level $q$. The switched
count is even with probability $(1+(1-2\lambda)^r)/2\ge1/2$.
Keep the $A,C$ supplies fixed and use actual size limits for the
normal slots. Every original $A$ of size at least $y$ has a partner
$C$ satisfying
\[
                   c\le1-a-b\le1-2y\le x .
\]
This gives $U_{\ge y}\le V_{\le x}$. Restricting the same injection
to the switched triples gives
$U_{\ge y}-D_{\ge y}\le V_{\le x}-E_{\le x}$. In particular, the
witness satisfies \eqref{eq:cross} even without the factor two.
We can use the remaining factor to pay for rounding.

We next state the stronger inequalities that we impose before
rounding. Let $R$ be a sufficiently large constant. In addition
to the direct prefix tests, require $D_{\ge y}\le U_{\ge y}$
for all $y$. On prefixes with $U_{\le s}\ge R$, require
$D_{\le s}\le(1-\lambda/2)U_{\le s}$. This holds in the witness
if at least a $\lambda/2$ fraction of the triples in each such
$A$ prefix switch. For $V_{\le x}\ge R$ and $1-2y\le x$, impose
\begin{align}
 E_{\le x}&\le (1-.8\lambda)V_{\le x}, \notag\\
 U_{\ge y}&\le V_{\le x},\qquad
 U_{\ge y}-D_{\ge y}\le1.2\lambda V_{\le x}. \label{eq:margin}
\end{align}
By the injection above, it suffices that between $.8\lambda$ and
$1.2\lambda$ of the triples in the $C$ prefix switch. These
bounds leave slack of at least
$(2\cdot.8-1.2)\lambda V_{\le x}=.4\lambda V_{\le x}$
in \eqref{eq:cross}.

When $U_{\le s}<R$, fix the entire short prefix of $U,D$ by
enumeration. When $V_{\le x}<R$, fix that prefix of $V,E$ and
both suffixes for all $y\ge(1-x)/2$. In the witness each relevant
suffix has fewer than $R$ entries, by the same injection.
The prefixes are nested, as are the suffixes. Fixing the largest
of each therefore fixes all the short tests using just $O(R)$
entries, leaving no rounding error in these tests.

\sub{b4}{The linear program}
The preceding constructions describe the alternatives within each
bin. What links the bins is competition for the same items.
A primary might anchor an ordinary list, belong to a reserved pair,
or be the small member of a triple. A release offer might also need
it. The LP must coordinate these roles while retaining enough supply
in every relevant prefix. Table~\ref{tab:roles} summarizes the
choices.

\begin{table}[htbp]
\centering\small
\caption{How the LP represents a bin for identical capacities.}
\label{tab:roles}
\smallskip
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.31\linewidth}p{.30\linewidth}p{.32\linewidth}@{}}
\toprule
Construction & Choice & Constraints\\
\midrule
Singleton or reserved pair & One vertex or one edge & Matching and quotas\\
Ordinary list & Anchor, if any, and slots & Profit classes and size prefixes\\
Fine grid & Prescribed positions & Exact multiplicities\\
Two primary items, $f<\tau$ & A list from the enlarged collection & Separate size prefixes\\
Release & Core and supplement & Idle mass and plain triples\\
Active triple, one small item & List at $A$ & Size, profit and packet prefixes\\
Active triple, two small items & List at $B$ & Bound~\eqref{eq:cross} and packet prefixes\\
\bottomrule
\end{tabular}
\end{table}

\ssub{roles}{Recording the demands of a choice}
From now on we represent each primary or medium item by a
\emph{vertex}. A choice made at one vertex is called an \emph{option}.
For example, an ordinary list with an anchor is an option at that
anchor. Choosing the option commits the anchor and requests items
for its slots. An option may instead supply an item to a pool, in
which case it records the pool and its position in the order. An
unused vertex can take an idle option. A reserved pair is different,
since it commits two vertices together. We represent it by an edge.

A bin with no distinguished vertex gets a position at which we
choose one list. For a list on the fine grid we already know its
multiplicity, so we simply require the corresponding number of
vertices of each prescribed rounded profit and size bound. Keep
separate pools for the different constructions, except that all
tiny requests use the same density order. For a triple consisting of
three small primary items, it suffices to prescribe three positions
requiring primary membership and size at most $1/3$. In every case the allowed
choices obey their stated size and profit tests.

Each vertex supplying a pool records one unit at its position in the
pool order. A list contributes a demand of one at the limit of each
of its slots and four requests at its level if it uses packets.
A vertex cannot supply two pools or simultaneously choose a list and
supply a pool.

We guess how many witness bins use each construction, with total
$n$. For example, a triple with two small members counts once in
this total, even though its items may end up in three different
bins. We also guess the number of reserved pairs, the prescribed
role counts in \loc{b3}, and the split of required positions between
primary and medium items. Only constantly many counts are needed.
The set-aside triples of \loc{b2} are guessed and removed, with
their bin count retained.

An option or list of fractional weight $x$ contributes $x$ times
each recorded demand and supply, so all prefix counts are linear.
Use input sizes for direct limits, input profits for profit
thresholds, positive deficits for levels, and input densities or the
specified grid thresholds for tiny requests. The list length is
bounded by a constant, so polynomially many candidates suffice.
For the coupled inequalities we need only consider regions on
which the counts are constant. The changes in these counts and
the line $x=1-2y$ partition the domain into polynomially many
regions. We test their boundaries as well, to handle ties.

\ssub{prefixB}{Prefix constraints}
In a pool with one order we impose $D\le U$ on each prefix and
$D\le(1-\mu)U$ whenever $U\ge R$, where
\[
         \mu=\min\{1/(4K),\lambda/10,\alpha/100,.01\}.
\]
For ordinary lists this follows from \eqref{eq:delete} if $R\ge4K$.
For the two linked orders of \loc{two} use the inequalities of
Sections~\ref{sec:cross} and~\ref{sec:margin}.

As in \loc{s4}, guess where supply first reaches $R$, fixing the
earlier supply and demand entries exactly. If supply never reaches
$R$, fix all entries. This means specifying the actual contributing
vertices or unanchored positions with their entire options, then
forbidding other contributions there. The number fixed is constant
since every counted entry contributes a positive integer in the
witness. We keep the fixed vertices themselves. For the other items,
a later substitute may carry the same recorded rank as the original
item if it meets that rank's requirements.

For tiny requests use the available profit after reserving the
fractional use of every tiny item in offers. Require $h$ profit per
request in each density prefix, fixing the short prefixes by request
count. Requests determined by grid lists are constants.

Packets require a different comparison because only a small fraction
of the offers will survive. Let $M(z)$ be the fractional number of
packet offers at levels at least $z$, and $J(z)$ the number of
requests there. Require
\begin{equation}\label{eq:packet}
 J(z)\le\alpha M(z)/8,\qquad M(z)\ge H\quad\text{whenever }J(z)>0 .
\end{equation}
Either forbid all requests or guess the first allowed key in
decreasing level order. Require zero demand earlier and $M(z)\ge H$
at and beyond this key. The $H$ triples set aside in \loc{b2} explain
the second requirement. If there are fewer than $H$ donors there
are no active triples.

\topic{Simultaneous feasibility of the prefix constraints}
The choices in the witness are random only to show that some
branch of the LP is feasible. We need one outcome that works
simultaneously in all orders, including those with many ties.

Fix an order before the random choices. For a prefix with $N$
original positions, each independent bundle trial affects at most
$K$ positions. If it affects $k$ positions, its count has variance
at most $k^2\le Kk$. Summing gives a bound of $KN$. The same
argument applies up to a constant to trials producing four packet
requests. In \loc{twoB}, the retained lists are sampled without
replacement, so the indicators for distinct lists have nonpositive
covariance and the variance bound still applies.

For fixed $0<\beta<1$, the probability of a discrepancy exceeding
$\beta N$ in \emph{any} prefix with $N\ge R$ is
$O_{\beta,K}(1/R)$. To see this, break ties arbitrarily and test
geometrically spaced lengths with ratio $1+\beta/20$, including
the endpoints. Chebyshev's inequality with tolerance $\beta N/2$
costs $O_{\beta,K}(1/N)$ at each test. The sum of these reciprocal
lengths is $O_\beta(1/R)$. Between tests the counts are monotone,
and the expected increment is at most four times the difference
in lengths. This gives the full tolerance $\beta N$ for large $R$.

Use this estimate on the constantly many orders of \loc{twoB}
and \loc{b3}, with $\beta$ small compared with $\lambda$. A long
prefix of supplies has at least $R$ original positions. In \loc{one}, concentration of both counts
gives $U-D\ge(\lambda/2-2\beta)N\ge\mu U$ since $U\le N$.
In \loc{margin}, concentration of the switch counts gives the
required fractions in both orders. In \loc{twoB} the expected
retained fraction is at most $.9$ when $r\ge42$, and for $r<42$
all positions are fixed if $R>50K$.

For the packet order use the estimate starting at $H$. The expected
number of requests in a prefix of $M(z)$ potential donors is at
most $8\lambda M(z)$, well below $\alpha M(z)/8$ because
$\lambda=\alpha/10^4$. For large enough $R,H$ all failure bounds
together are below $1/4$. Even parity in \loc{two} holds with
probability at least $1/2$, so all requirements can hold at once.

\ssub{release}{The number of triples required after releases}
A successful release uses its original triple to form one bin and
to free one small item. We now quantify how many triples can be
left out of the ordinary supply calculation in anticipation of
these gains.

Let $r$ now count the triples eligible for release. If $r$ is below
a sufficiently large constant, guess all their primary items and
use the triples as they stand. There are then no release offers,
and we put $r=0$ for the rest of the construction.

Otherwise require total release offer mass $r$. We will select $k$
disjoint releases with $k\ge.96\alpha r$. They give $k$ bins from
the completed pairs and $\floor{k/3}$ more from the released items.
It suffices to reserve $N=\floor{(1-1.2\alpha)r}$ plain triples.
Indeed, using $\floor{k/3}\ge k/3-1$ gives
\begin{equation}\label{eq:gain}
         N+k+\floor{k/3}\ge r+.08\alpha r-2 .
\end{equation}
The excess will be useful if we lose a few reserved pairs while
rounding the matching.

\topic{Reserving items for offers}
A release offer has the three required primary items specified
in \loc{b2}, called its \emph{core}. A packet offer has no core.
Guess the total number of packet offers over all levels, at most
$n$. Neither kind of offer has to return its supplement to a
particular witness bin. Use the formulation in \loc{offer} for both
kinds of nonprimary supplements. For each item $j$ let $w_j$ denote
its total fractional use in the offers, including cores. Require
$w_j\le1$. A medium vertex must have idle mass at least $w_j$.
For a tiny item subtract $p_jw_j$ from the density supply as above.

On a primary vertex require idle mass at least $1.1\alpha w_j$.
This is smaller than $w_j$ because we will control how many primary
items are actually consumed in every relevant set. The rest of the
vertex can serve other purposes, including supply to a special pool
of primaries in increasing size order. This pool supplies the $N$
plain triples, each an unanchored list of three slots with limits
summing to at most one. Require $D\le(1-\mu)U$ in this pool and
no demand until $U\ge R$. Guess this first possible demand cutoff
as for packets and require $U\ge R$ from that cutoff onwards. No
earlier supply is fixed in this pool. Its suppliers are drawn from
the flexible quota defined below.

To certify feasibility, put mass one on each release offer in
the witness and assign $1-1.1\alpha$ of each core vertex to the
special pool. Exclude from the list choices any triple touching
one of the first $2R$ vertices of this pool. At least $r-2R$
triples remain. For each of the $N$ positions choose uniformly
among them, using their original sizes as limits. Thus any prefix
with positive demand has at least $R$ supply, even with ties at
the cutoff. Each original vertex accounts for at most $N/(r-2R)$
demand and contributes $1-1.1\alpha$ supply. For sufficiently
large $r$,
\[
          N/(r-2R)\le(1-\mu)(1-1.1\alpha),
\]
since $\mu\le\alpha/100$. This proves the required prefix slack.

The witness uses disjoint sets of nonprimary items for the offers.
The decomposition in \loc{offer} only decreases their usage. After
it we use $w_j$ for the resulting mass, with all core counts and
packet levels unchanged.

\ssub{graph}{One matching for the choices at vertices}
Chen et al.~\cite[Lemma~21]{chen} use a matching to form pairs
from the items left after other choices are fixed. Here we must
select the pairs and the items for the other roles together.
Suppose we want exactly $b$ vertices to play a particular role.
Introduce $b$ interchangeable auxiliary vertices of this kind, joining
each to every eligible real vertex. Parallel edges represent the
different options of the same kind. Matching a real vertex to one
copy chooses one option and uses one unit of its quota, no matter
how many requests the option records. A reserved pair instead joins
two real vertices. Thus a matching can enforce both the role counts
and the disjointness of the pairs.

Use separate kinds for singletons, anchored ordinary bins, and each
kind of grid position. For triples with one small member, prescribe
the number of anchors $A$. With two small members prescribe the
counts of $A,C$, normal $B$ and switched $B$. Split kinds by item
population when necessary. In each population add one flexible kind
for free pool supplies and idle options. Its count is the number of
remaining vertices after subtracting the prescribed individual roles
and, for primaries, two vertices per reserved pair. The number of
kinds is constant. Remove fixed vertices and their quota copies,
keeping their contributions constant. Each unfixed unanchored
position chooses one list independently, with weights in a simplex.

For example, if $x_{iv}$ sums the weights of edges assigning option
$v$ to real vertex $i$, and $y_{ij}$ is a reserved pair weight,
then the matching implies
\[
 \sum_v x_{iv}+\sum_j y_{ij}=1,\qquad
 \sum_{i,v:\,\mathrm{kind}(v)=b} x_{iv}=n_b
\]
for a prescribed count $n_b$. These equations illustrate why we treat the two populations
separately. Real-to-real edges occur only among primaries.
There, the degree equations alone permit, for example, a triangle
of half-weight pairs. No matching can realize all three vertex
degrees on that triangle.

On medium vertices the graph is bipartite, so the nonnegative
unit-degree equations describe the perfect matching polytope.
On primary vertices, when no release offers are present, require
membership in the convex hull of perfect matchings as well. With
release offers, start with just the nonnegative unit-degree equations.
The extra bins in \eqref{eq:gain} will cover the cost of converting
this solution into a genuine matching after taking releases.

Together with the idle bounds, offer variables, prefix inequalities
and fixed entries, this is the initial LP. All auxiliary copies of
a kind have the same neighbors and labels, so a fractional choice
with the right totals can be divided uniformly over the copies.
The witness constructions therefore certify feasibility in one
branch. The LP is solvable in polynomial time by the perfect matching
theorem~\cite{edmonds} and optimization--separation equivalence~\cite{gls}. All other constraints
have explicit polynomial descriptions.

\sub{b5}{Selecting offers and reassigning items}
We can now select disjoint releases and packets using
Lemma~\ref{lem:sample}. Disjointness among the offers is only half
of what we need. A primary item in a selected core might also have
been used fractionally as the anchor of an ordinary list. We need
to find another item to take its place. We first identify which
substitutions are safe. They determine the sets of items we must
protect during selection.

\ssub{orders}{Admissible substitutions}
Partition the primary items by all the fixed size and profit grids
and fixed thresholds of \loc{b1}, distinguishing equality at a
threshold when needed. Call each resulting class a \emph{cell}.
There are constantly many cells. Within each cell we have two
orders, increasing size and decreasing profit. A role originally
played by a vertex can move to an earlier vertex in an appropriate
order, keeping its recorded label.

For example, a normal $B$ in \loc{two} needs only its size limit
and primary membership. A smaller item in the same cell works.
A switched $B$ needs size at most $1/3$ and profit at least $1-q$.
Here an item of higher profit in the same cell works. More generally
we use smaller sizes for normal anchors, size supplies, ordinary
rounded-profit positions and either endpoint of the first reserved
pair rule in \loc{ordinaryB}. That rule's profit thresholds are
fixed by the cells. For the second pair rule in \loc{b2} we use
higher profits, keeping the coarse size class. We likewise use
higher profits for packet options and the large items supplied to
profit orders in \loc{one}. For positions using only grid data a
smaller size suffices. Medium items use increasing size within
each rounded profit class, including for grid positions.

Thus every nonidle role can be reassigned within a prefix ending
at its original vertex. If we remove some vertices, the possible
substitutes for a collection of roles form a union of these prefixes.
For a set $S$ write $w(S)=\sum_{j\in S}w_j$. We reserved idle mass
$1.1\alpha w_j$ on each primary item. Consequently it is enough
to consume at most $1.1\alpha w(S)$ primaries from every union
$S$ of prefixes of the cell orders. This is the one new selection
test we need.

\ssub{offersB}{Selecting the cores and packets}
Each release keeps two primaries worth at least $.9$ each, so
$q\le .2$ and $\ell=5q/4\le .25$. A packet has $\ell=q<1$ since
its level is a deficit of a positive-profit item. Thus
Lemma~\ref{lem:other} applies once we check the weight bound.
There are at most three required items. The supplement has weight
at most two by \loc{offer}, so use $W=5$ and $\beta=.1$ in
Lemma~\ref{lem:sample}. Each offer can have its own trial block,
since a nonempty explicit offer has mass at most one by item
capacities. Each survivor retains at least $.88\ell$ in supplement
profit. For the indicator weights of a
sublist $I$ and nonexcluded mass $Z$ in that sublist,
\eqref{eq:mom} gives
\[
 \E Y_I\ge\alpha(1-50\alpha)Z,\qquad \Var Y_I=O(\alpha Z).
\]
The tests in \loc{tests} ensure the medium and tiny item
bounds~\eqref{eq:other}.
Take $\alpha$ sufficiently small for those tests and $50\alpha<.001$.
In particular $.88(5q/4)\ge q$ for a release and $.88q\ge q/2$
for a packet. A release with $q=0$ only needs its intact core.

\topic{Protecting the possible substitutes}
Let $d$ be the number of primary cell orders. Our goal is a
simultaneous upper bound on the number of selected core items in
every union of prefixes. We first protect the smallest unions
exactly. In each order exclude releases touching its longest
prefix of mass at most $L$, for a large constant $L$. This
excludes at most $dL$ mass of offers. A union of mass below $L$
can no longer lose any primary item.

For larger unions, use scales $u=2^iL$, $i\ge0$. Consider
$S$ with $u\le w(S)\le2u$, keeping only the largest prefix per
order. Round each prefix mass up to the next multiple of $.01u/d$
and extend that prefix as far as the rounded mass allows. The
resulting union $S'$ contains $S$ and has mass at most
$w(S)+.01u$. There are only constantly many such unions per scale.

For each such $S'$ count the incidences of marked cores with $S'$,
including multiplicities before conflict resolution. The mean is
at most $\alpha w(S')$. Each independent trial contributes at most
three, so the variance is at most $3\alpha(2.01u)$. Require the
count to be at most its mean plus $.05\alpha u$. The total
Chebyshev bound over all test unions and scales is
$O_d(1/(\alpha L))$. Since $u\le w(S)$, the number actually
consumed in $S$ is then at most
\[
  \alpha\bigl(w(S)+.01u\bigr)+.05\alpha u\le1.1\alpha w(S).
\]

\topic{Obtaining enough releases and packets}
With $\alpha$ fixed, choose $L$ so the preceding sum is below $1/8$.
The full release list has eligible mass at least $r-dL$. For $r$
sufficiently large compared with $dL$, the lower bound on
$\E Y_I$ therefore exceeds $.98\alpha r$. The failure bound for
falling below $.96\alpha r$ is $O(1/(\alpha r))$.

No packets were excluded. For each scale $u=1.25^iH$, $i\ge0$,
test the shortest packet prefix of mass at least $u$, if one exists.
Require $Y_I$ there to be at least $.7\alpha$ times its mass.
Every prefix with $M(z)\in[u,1.25u]$ contains this test prefix.
By monotonicity of the actual survivor count, it has at least
$.7\alpha M(z)/1.25\ge\alpha M(z)/2$ packets. The failure bounds
sum to $O(1/(\alpha H))$.

Choose the release cutoff and $H$ so the last two bounds sum to
less than $1/4$. Together with the bounds for primary substitutes
and for medium and tiny items, the total is below one. Fix all
marks deterministically as in \loc{s3}. A packet of level $q$
now has profit at least $q/2$, and each successful release yields
a valid pair with its supplement. Group the released small items
in threes.

\ssub{restore}{Restoring the fractional assignment}
Remove the vertices consumed by the selected offers. The LP balances
supply and demand by role labels, so we must preserve those labels.

\begin{claim}[Restoring roles]\label{clm:restore}
Under the prefix bounds of \loc{offersB}, we can restore unit degree
at every remaining vertex while preserving the mass of each nonidle
role and its label. Only idle quotas decrease.
\end{claim}
\begin{proof}
Set aside the fixed vertices first. They have
no idle reservation for an offer, so their $w_j$ is zero and none
has been consumed.

Consider any collection of fractional nonidle roles, separating
a reserved edge into its two endpoint roles. Let $S$ be the union
of their eligible prefixes with fixed vertices omitted. Each role
originally used its own vertex. In the primary population the total
mass of these roles is thus at most
\[
                  |S|-1.1\alpha w(S).
\]
By the selection test, at least this much capacity survives in $S$.
For medium vertices replace this expression by $|S|-w(S)$ and sum
over the disjoint profit classes. Omitting fixed vertices leaves
$w(S)$ unchanged. The fractional form of Lemma~\ref{lem:prefix},
implemented by a capacitated flow, restores all nonidle roles.
Fill unused capacity with idle options, reducing the flexible quota
by the number of removed vertices in its population. The original
idle mass covers this reduction because all nonidle mass still fits.

It remains to put the endpoints of a reserved pair back together.
If the old edge had weight $z>0$, write $l_i$ and $r_j$ for the
masses reassigned to $i$ on its first side and $j$ on its second.
Both distributions have total mass $z$. Assign weight $l_i r_j/z$
to the pair $(i,j)$. Summing over either index recovers the desired
endpoint masses. Each replacement preserves the pair rule. If both
endpoints move to the same vertex, record a loop, charging its weight
twice to the vertex degree. This is only an intermediate fractional
solution. With no release offers we need no such operation, since no
primary has been consumed and the original primary matching solution
remains valid. For medium items the bipartite assignment already
suffices.
\end{proof}

\sub{b6}{Rounding the assignment by matching}
When there are releases, reassignment gives each remaining vertex
degree one, but a fractional degree solution may contain odd cycles.
Simply discarding one vertex from every odd cycle could lose an
unbounded number of pairs. We will join cycles using the same
substitutions that made reassignment possible.

\ssub{odd}{Pairing the exposed vertices of different cycles}
Include all reserved edges allowed by the two pair rules, even those
outside the current support. Give each such edge a type determined
by its rule and the cells of its ordered endpoints. Choose an ordering
of the endpoint roles for each type. There are constantly many types,
say $g$. Within a type we can replace the first endpoint by a better
one in its order while keeping the second fixed. A loop arising from
reassignment inherits the ordered type of the original edge.
In the next lemma, the original auxiliary vertices are those for
the quotas \emph{after} the reduction for removed real vertices,
before we add any vertices to absorb unmatched endpoints.

\begin{lemma}\label{lem:odd}
The reassigned fractional option vector is a convex combination of
option vectors of integral matchings that cover all original auxiliary
vertices and lose at most $g$ reserved pairs each.
\end{lemma}
\begin{proof}
Decompose the fractional degree solution into extreme points of
the nonnegative unit-degree polytope. By Behrend's characterization
\cite[Theorem~22, arXiv version]{behrend}, each support component is
a tree or has a unique cycle of odd length. To apply his convention,
replace each loop variable $x_e$ by $2x_e$, since we count a loop
twice in the degree. A leaf forces an isolated unit edge. Every
other component is therefore an odd cycle with all edge weights
$1/2$ in our original variables, including a loop of length one.

Each odd cycle contains a reserved edge, since all other edges
join a real vertex to an auxiliary vertex. Pick one such edge
$(a_i,b_i)$ per cycle. Group the cycles by the type of the chosen
edge. Within one type, index them from best to worst first
endpoint. With probability $1/2$, expose $a_1,b_2,a_3,b_4,\ldots$
and otherwise expose $b_1,a_2,b_3,a_4,\ldots$. In each cycle,
match the path remaining after removing its exposed vertex.
The two choices on that cycle give complementary matchings on
the edges other than the designated one. Hence every option edge
keeps its marginal probability $1/2$.

Whenever an exposed $a_i$ is followed by an exposed $b_{i+1}$,
match them together. This edge is allowed because $a_i$ can
replace $a_{i+1}$ in $(a_{i+1},b_{i+1})$. Its endpoints are
distinct since they lie on different cycles. For a loop both
possible exposed endpoints coincide, and the same rule still
matches only across cycles. Only the first and last cycles of
a type can have exposed vertices left, at most two per type.

We now need the ordinary matching polytope again. To account for
the at most $2g$ exposed vertices, add $2g$ interchangeable auxiliary
vertices forming a clique and join each to all remaining real primary
vertices. Match the exposed vertices to distinct new vertices and
pair the remaining new vertices among themselves. The number of
exposed vertices is even, since the original graph had even order
and each consumed real vertex removed one flexible quota copy.

The resulting distribution on perfect matchings of this enlarged
loopless graph preserves in expectation every original single-vertex
option. Its new edges produce no bundles. In any perfect matching
of this graph the original quota vertices still have to use real
vertices. At most $2g$ real vertices can go to the new kind, so
the number of reserved pairs decreases by at most $g$.
\end{proof}

Choose the
large-release cutoff of \loc{release} so that $.08\alpha r-2\ge g$.
Equation~\eqref{eq:gain} covers the entire loss. Without releases
the original primary matching polytope already suffices and there
is no pair loss.

The distribution is used only to prove that the vector of option
weights belongs to the projection of the perfect matching polytope.
There is no need to enumerate the extreme points of the degree
polytope or the outcomes of the choices on the cycles. We can optimize
a linear objective on the projected coordinates by giving each edge
the coefficient of its label and each unrecorded edge weight zero.

\ssub{directions}{Dimension of a face of the projected polytope}
A perfect matching could change along a very long alternating
cycle. We do not need to control the identities of its reserved pairs.
Those pairs already fit and contribute no requests. We only need to
control the options on real vertices that supply or request items.
This is the reason to keep the auxiliary copies interchangeable.

For each real vertex we keep the single-vertex labels of positive
weight after reassignment, with the recorded ranks of their original
roles. We copy each such label to every auxiliary vertex of its kind.
We also restrict each unanchored position to the current support.
This ensures that zero contributions to protected prefixes remain zero.
The restriction does not apply to reserved edges.

Let $P$ be the projection of the final matching polytopes onto
coordinates indexed by a real vertex and its original option label.
Sum over interchangeable copies, and omit reserved edges and edges
involving the new auxiliary kind. Include the independent simplices
for unanchored positions as factors of $P$. The point just obtained
belongs to $P$, whose vertices are binary. Write $b$ for the total
number of auxiliary kinds, including any new kind.

\begin{lemma}[Projected matching polytope]\label{lem:face}
On a face of $P$ of dimension $d$, at most $(4b+4)d$ coordinates vary.
\end{lemma}
\begin{proof}
Compare two integral points of the face and choose matching
realizations. We will exchange groups of edges between them.
The groups can contain long alternating paths, but each will
affect only a bounded number of visible coordinates.

\emph{Separate the changes on real vertices.}
The symmetric difference of the two sets of reserved pairs
consists of alternating paths and cycles. A path changes at most
two single-vertex indicators, one at each end. A cycle has no
projected effect. A real vertex matched to an auxiliary copy in
both matchings but changing its label or kind forms a component
of its own. Keep track even of uses of the new auxiliary kind,
which the projection ignores. Finally, count each edge between
two auxiliary vertices as a separate component.

\emph{Balance the auxiliary quotas.}
For each component, record what would happen if we switched it
from the first matching to the second. Record a freed copy of an
auxiliary kind with a plus sign and a required copy with a minus
sign. A path has one such incidence at each endpoint. A change of
label has one incidence for each label, and an auxiliary edge
has two incidences of its kind with the same sign. Thus every
component has zero or two incidences. At each kind the signs
balance, because the two matchings use the same quotas.

Pair the positive and negative incidences of each kind. The
components with two incidences now form cycles. Traverse such a
cycle, recording at each join the kind and the direction in
which we cross the join (positive to negative or the reverse).
If the same kind and direction recur, swap the two pairings at
these joins. This splits the cycle into two balanced cycles.
Repeating gives balanced groups of at most $2b$ components,
since each kind can occur at most once in each direction.
Components with zero incidences can be switched separately.

\emph{Pass to the face.}
Switch a balanced group in both matchings, relabeling auxiliary
copies within each kind. Balance preserves the number of copies
needed of every kind. In particular, the remaining copies of the
new kind come in even numbers and can be paired arbitrarily
because they form a clique. The two
projected points have unchanged sum, so their midpoint lies in
the given face and both points must belong to it. A group affects
at most $4b$ coordinates. Switching the choice at one simplex
factor gives the same midpoint argument and affects at most two
coordinates. The full difference of the two integral points is
the sum of these individual changes. Since the vertices are
integral, such changes span the direction space of the face.
A basis of $d$ of them covers all varying coordinates, giving
the claimed bound.
\end{proof}

\sub{b7}{Completing the packing}
We can now apply Lemma~\ref{lem:round} with $C_0=4b+4$.
Optimization on $P$ amounts to weighted perfect matching and
independent list choices. Each option contributes constantly many
entries across the recorded orders, including the reverse orders
for suffixes. Thus \eqref{eq:prefix} applies. An integral projection
can be realized by an integral matching, since fixing a projected
coordinate to zero or one restricts the underlying polytope to a
face.

We check that rounding preserves enough supply in every order.
Hats denote rounded counts. For a long prefix in a single pool,
$D\le(1-\mu)U$ and $U\ge R$, so
\[
 \widehat D\le D+\eps U\le(1-\mu+\eps)U
       \le(1-\eps)U\le\widehat U
\]
when $2\eps<\mu$. Short entries were fixed. In the special pool
for plain triples a short prefix has zero demand, which remains
zero by the support restriction. The direct prefix tests in
\loc{two} have the same protection from \loc{margin}.

The only inequality involving both ends of the size orders is
\eqref{eq:cross}. When $V_{\le x}\ge R$, we have
$D_{\ge y}\le U_{\ge y}\le V_{\le x}$ before rounding. Therefore
the change in the difference between the two sides is at most
$6\eps V_{\le x}$. Its margin in \eqref{eq:margin} is
$.4\lambda V_{\le x}$, so $\eps<\lambda/100$ suffices. For small
$V_{\le x}$ all four counts were fixed. Lemma~\ref{lem:cross}
now constructs the required pairs of leftover items.

For a density prefix of $D$ tiny requests the remaining profit is
at least $hD-\xi h/4$. With $\eps<\xi/4$ this supplies
$(1-\xi)h$ per rounded request, using exact counts when $D<R$.
An empty prefix stays empty. Finally take $H\ge R$ and
$\eps<\alpha/100$. No packet request precedes the first allowed
level. At any later prefix, \eqref{eq:packet} and \eqref{eq:prefix}
give
\[
 \widehat J(z)\le J(z)+\eps\max(R,J(z))
             \le (\alpha/8+\eps)M(z)\le\alpha M(z)/2 .
\]
These packets are available by \loc{offersB}. We fill each pool by
Lemma~\ref{lem:prefix} and the tiny requests by Lemma~\ref{lem:tiny}.
All recorded limits remain valid after substitution. Each physical
item has been used at most once.

\sub{proofB}{Algorithm and proof of Theorem~\ref{thm:identical}}
For each threshold, the algorithm performs the following steps.
\begin{enumerate}
\item Enumerate the numbers of bins of each type, the grid lists,
the triples set aside, the role counts and the short prefixes.
Solve the LP of \loc{b4} for each choice.
\item Select disjoint releases and packets by conditional expectations.
Group the released items in triples and use a flow to reassign the
remaining roles. If releases are present, add the auxiliary vertices
of \loc{odd}.
\item Round the projected assignment and recover a matching. Fill the
ordered requests, including the coupled requests for the remaining
small items. Return any $n$ completed bundles after verification.
\end{enumerate}
\begin{proof}[Proof of Theorem~\ref{thm:identical}]
Suppose the scaled instance has a witness of value three. Its
bundles give a feasible choice of counts and short entries in
\loc{b4}. The selected offers supply the required supplements.
Claim~\ref{clm:restore} restores the remaining roles, and the
rounding in \loc{b6} preserves the list requirements.
It remains to count the bins.

Each ordinary list, singleton, surviving reserved pair and grid
list gives one bin. The construction sharing small remainders
in \loc{twoB} keeps exactly the original number of bins. The
set-aside triples and the active triples with one small member
give one bin each. For two small members, the count
$(r-e)+e/2+e/2=r$ is exact. If there are release offers, the excess
in \eqref{eq:gain} covers every lost reserved pair by Lemma~\ref{lem:odd}.
Otherwise the reserved pair count is exact. Thus there are at least
$n$ disjoint bundles of size at most one and profit at least two.
Keep any $n$ of them.

The grids and $K$ fix the number of orders, cells and kinds of
auxiliary vertices. Choose $\alpha$ small enough for \loc{offersB}
and $L$ large enough for its exclusion test. Set $\lambda=\alpha/10^4$
and $\mu$ as in \loc{prefixB}, then choose $\eps$ to meet the
bounds above. Take $R$ and then $H$ sufficiently large for
concentration and rounding. Finally take the constant release cutoff
large enough for \loc{release}, \loc{offersB} and \loc{odd}. These
choices are independent of the instance.

All guesses involve constantly many counts, bounded-length lists,
or constantly many entries from short prefixes. The lists, offer
variables, matching graphs and prefix tests therefore have polynomial
descriptions in the input length. All arithmetic uses rational data
of polynomial bit length. In particular, selection uses a bounded-degree
polynomial, and iterative rounding keeps the original right-hand sides
of all surviving equalities. There is no iteration over individual
profit units.

After checking the packing, apply Lemma~\ref{lem:search} with
$(u,v)=(3,2)$.
\end{proof}

%% file: mms.tex
\section{Maximin shares under knapsack constraints}\label{sec:mms}

Agent $i$ measures her share using $n$ knapsacks of capacity $C_i$.
This lets us work with one budget and one valuation at a time,
even when the actual budgets differ. In the \emph{lone-divider}
approach~\cite{envy,hummel}, one active agent, the divider, proposes
as many disjoint bundles as there are active agents. She must value
each bundle at least as highly as her target. A matching assigns some
of these bundles in such a way that every agent still active values
each removed bundle at less than her own target.

Why does this guarantee help the next divider? Even one removed bundle
can intersect \emph{every} part of her original MMS partition. We will
measure the value left across all parts and use this aggregate
quantity to construct a new packing. The construction works without
knowing either the partition or the divider's share.

\subsection{A sufficient condition for the divider}\label{mms:divider}

Fix a prospective divider and normalize her target to one. If her
target is half her share, each part of an MMS partition is initially
worth at least two. A part can therefore lose a unit of value and
still meet the target. We count how much of this margin remains,
capping the contribution of each part at one. For item values $p_j$,
define
\[
                     g(x)=\min\{1,\max\{0,x-1\}\}.
\]
We call $g(p(S))$ the \emph{score} of a bundle $S$. Since $g$ is
nondecreasing and $1$-Lipschitz, the score lost by a part is at most
the value removed from it. The parts are disjoint, so removing a
bundle worth less than one decreases the total score by less than one.
Thus the loss in total score is at most the number of agents already
served. The next lemma converts the remaining score into actual bundles.

\begin{lemma}[Residual packing]\label{mms:pack}
Given item sizes and values, a common capacity of one and a positive
integer $r$, suppose that there exist disjoint feasible bundles $P_a$
satisfying
\begin{equation}\label{mms:promise}
                        \sum_a g(p(P_a))\ge r-1/100 .
\end{equation}
There is a deterministic polynomial-time algorithm that finds $r$
disjoint feasible bundles of value at least one each. The bundles $P_a$
need not be given to the algorithm.
\end{lemma}

Even if the promise fails, the algorithm either produces a packing
that we can verify or reports failure. The allowance of $1/100$
in~\eqref{mms:promise} lets us decrease a target by a small geometric
step after a failure without ever undershooting half the share.
We first use the lemma to prove Theorem~\ref{thm:mms}, then prove
the lemma in Sections~\ref{mms:scales}--\ref{mms:end}.

\begin{proof}[Proof of Theorem~\ref{thm:mms}]
\emph{Initialization.}
For each agent $i$, let $A_i=\{j:s_j\le C_i\}$. Every part of her
MMS partition lies in $A_i$. Thus $\mu_i>0$ exactly when $A_i$
contains at least $n$ items of positive value to her. One such item
per part suffices, and every positive part needs one. Give an empty
bundle to each agent with zero share. For each other agent $i$, set
her initial target to $t_i=p_i(A_i)$.

\emph{One round at fixed targets.}
Suppose $r>0$ agents are still active. Following
Hummel~\cite[Sections~5--6]{hummel}, choose a divider $i$ of
minimum active budget. Apply Lemma~\ref{mms:pack} to the unallocated
items in $A_i$ with values $p_j=p_{ij}/t_i$. For this call only,
divide their sizes by $C_i$ if $C_i>0$. If $C_i=0$, all these items
have size zero, so capacity one also works. Items outside $A_i$
remain available to other agents.

A successful call gives $r$ bundles each worth at least $t_i$ to
the divider. Each fits every active agent $k$ since $C_i\le C_k$.
Construct a bipartite graph with the active agents on one side and the
$r$ bundles on the other. Agent $k$ is adjacent to a bundle $S$ if
$p_k(S)\ge t_k$. In particular, the divider is adjacent to all $r$
bundles.

The $r$ agents together have $r$ neighbors. By Aigner-Horev and
Segal-Halevi~\cite[Corollary~1.4(b) and Theorem~1.6(a), arXiv version]{envy},
we can find a nonempty envy-free matching in polynomial time.
It must serve the divider, since she is adjacent to every matched
bundle. Allocate the matched bundles and return all other items to
the pool. Each agent still active values every removed bundle at
strictly less than her target, by envy-freeness. Repeat until all
agents are served or a call fails.

\emph{Updating a target.}
We use Hummel's strategy of lowering one estimate and restarting
the allocation~\cite[Section~4]{hummel}. The slack in
\eqref{mms:promise} determines how large a step we can take.
If a call for agent $i$ fails, replace $t_i$ by $t_i/\gamma$, where
$\gamma=1+1/(200n)$, keep all other targets unchanged and restart the
allocation from the beginning. Restarting ensures that every earlier
allocation in the current attempt used the current targets.

To justify the update, suppose $t_i\le\gamma\mu_i/2$. In the units
of the call, every original MMS part of $i$ has value at least
$\mu_i/t_i\ge 2/\gamma$. Thus the $n$ parts have total score at least
\[
                     n(2/\gamma-1)\ge n-1/100
\]
in the normalized instance. The $n-r$ bundles previously allocated in
this attempt, including the empty ones, decrease this score by at most
$n-r$. The remaining parts satisfy~\eqref{mms:promise}, so the call must
succeed. Hence failure implies $t_i>\gamma\mu_i/2$, so even after
the update the target exceeds $\mu_i/2$. Each initial target is at
least the corresponding share. Consequently every agent in a completed
attempt receives at least half her share.

\emph{Running time.}
For each agent $i$ with positive share, the $n$th largest value
among items in $A_i$ is a positive lower bound on $\mu_i$.
The logarithm of the ratio of her initial target to
this bound is polynomial in the input length. Since
$\log\gamma=\Omega(1/n)$, the number of updates and the bit lengths of
the targets are polynomial. Each attempt takes at most $n$ calls to
Lemma~\ref{mms:pack}. This proves the theorem.
\end{proof}

The smallest budget ensures that every proposed bundle fits all
active agents. The same argument works for agent-specific sizes
$s_{ij}$ when the feasible families are nested.

\begin{corollary}[Agent-specific sizes]\label{mms:nested}
Let $\mathcal F_i=\{S:\sum_{j\in S}s_{ij}\le C_i\}$ and define $\mu_i$
using $n$ disjoint bundles in $\mathcal F_i$. If the families
$\mathcal F_i$ are nested by inclusion, a deterministic polynomial-time
algorithm finds a $1/2$-MMS allocation.
\end{corollary}
\begin{proof}
Use agent $i$'s sizes in defining $A_i$ and in her calls to
Lemma~\ref{mms:pack}.
Start each round with any active divider. If a proposed bundle does
not fit another active agent, discard the proposals and make her the
divider~\cite[Section~5]{hummel}. Her feasible family is strictly
smaller, so at most $r$ calls suffice. Once all bundles fit every
active agent, the matching and score bounds apply unchanged.
Only a failed packing call triggers a target update.
\end{proof}

\subsection{How many bundles must we recover at each value scale?}\label{mms:scales}

We now prove Lemma~\ref{mms:pack}. All values in the rest of this
section refer to a single divider with target one and capacity one.
Call a collection satisfying~\eqref{mms:promise} a \emph{witness}.
We use the witness to prove that some branch of our algorithm succeeds.
The algorithm itself sees only the items and the required count $r$.

We discard oversized items and items of zero value.
As long as there is an item of value at least one, we take it as a
singleton bundle and decrease $r$ by one, stopping if $r$ reaches zero.
Each such item belongs to at most one witness bundle and decreases the
total score by at most one. Thus we may assume that $0<p_j<1$ for each
remaining item and $1\le r\le m$, where $m$ bounds the number of items.
A larger residual target violates~\eqref{mms:promise}.

For a bundle of positive score, call the value above one its
\emph{excess}. The larger this excess, the more value we can lose in
rounding. The smaller it is, the fewer bundles we need to keep to
account for their total score. We exploit this tradeoff in three
regimes. We keep the count of the high bundles, allow a small loss in
the number of medium bundles, and take only a sparse sample of the
weak ones. Recovering a count always means constructing that many
bundles of value at least one, possibly with entirely different items.

\topic{High and medium bundles}
Consider only witness bundles of positive score. Call a bundle
\emph{high} if its value is at least $1.95$. Let $H$ be their number
and $V$ the total score of the other bundles. Hence $H+V\ge r-.01$,
since the score of a high bundle is at most one.

We leave a gap between the medium and weak scales. This will let us
round weak bundles much more finely than medium ones. Set
$\eta_1=2^{-64}$ and $\eta_{i+1}=\eta_i^8$ for $1\le i\le100$.
By averaging, for some $\eta=\eta_i$, $1\le i\le100$, the bundles
of excess in $[\eta^8,\eta)$ have total score at most $.01V$.
We ignore these bundles. Among the remaining bundles of value less
than $1.95$, let $m_0$ count those of excess at least $\eta$, and let
$T$ be the total excess of those with excess in $(0,\eta^8)$. Then
\begin{equation}\label{mms:gap}
                           .99V\le .95m_0+T .
\end{equation}

Before fixing the counts, we move one troublesome kind of high bundle
to the medium class. An item of value at least $1/2$ is an
\emph{anchor}. It is small if its size is at most $1/2$ and large
otherwise. Trim each high bundle
to an inclusion-minimal subset of value at least $1.95$, hence of value
less than $2.95$. In the rounding step, rounding up the size of a small
anchor may force us to discard a second item. We therefore treat a
high bundle separately if its only anchor is small and it contains
another item of value greater than $.4$ and size less than $.01$.
From each of the $b$ such bundles remove one
such other item. It is worth less than $1/2$ because it is not an
anchor. The remaining bundle has value greater than $1.45$,
and any three removed items fit together and have total value greater
than $1.2$. Keep the other $h=H-b$ high bundles. The $m_0$ bundles
above, the $b$ remainders and the $\floor{b/3}$ triples form
$M=m_0+b+\floor{b/3}$ \emph{medium} bundles. Trim each medium bundle
to a minimal subset of value at least $1+\eta$, thus below $2+\eta$.

Our goal is to recover $h$ high bundles and $L$ medium bundles,
where
\[
                  L=\begin{cases}
                     M & \text{if }M<100,\\
                     \ceil{.98M} & \text{otherwise}.
                  \end{cases}
\]
The bound $L\ge b+.97m_0$ ensures that after replacing all $b$
transferred bundles, we can still account for the entire score of
the original medium bundles, at most $.95m_0$.
For $b\ge3$, the bound on $L$ follows from
$.98\floor{b/3}\ge .02b$. For $b\le2$ the inequality follows from
$.01m_0\ge .02b$ or, if $m_0<2b$, from $L=M$.

\topic{Weak bundles}
Let $u=r-h-L$ be the shortfall. If $u>0$, we show that a
single weak scale provides many more than $u$ candidate bundles.
Substituting $H=h+b$ into the bound on $H+V$ gives
$V\ge u-.01+L-b\ge u-.01+.97m_0$. By~\eqref{mms:gap},
\[
           T\ge .99(u-.01)+(.99\cdot .97-.95)m_0\ge .98u .
\]
Partition the excesses in $(0,\eta^8)$ according to the intervals
$[\delta,16\delta)$ with $\delta=16^{-k}$ for positive integers $k$.
For some such interval, the number $N$ of bundles satisfies
\begin{equation}\label{mms:scale}
             N\delta^{3/4}\ge u,\qquad \delta\le\eta^8 .
\end{equation}
Indeed, if every interval contained fewer than $u\delta^{-3/4}$
bundles, its contribution to $T$ would be less than
$16u\delta^{1/4}$. Summing the geometric series would give
$T<16u\sum_{\delta\le\eta^8}\delta^{1/4}\le32u\eta^2$, a contradiction.
Call the $N$ bundles in the chosen interval \emph{weak}. Since $N\le m$,
we need only consider $\delta\ge m^{-4/3}$. If $u\le0$ we use no
weak bundles and set $\delta=\eta^8$.

\subsection{A common linear program for the three classes}\label{mms:lp}

For high and medium bundles, a list of constantly many requests will
suffice. A weak bundle, by contrast, may lose its entire excess to a
fixed relative error in value. We initially specify all its items.
The two descriptions compete for the same supply. Our LP reserves
a fraction $b_j$ of each item $j$ for the lists and allows the weak
bundles to use at most the remaining fraction. We will round the
weak bundles first. The main invariant is that the supply they leave
in \emph{every prefix} suffices for the lists. Table~\ref{tab:mms}
summarizes the counts.

\begin{table}[htbp]
\centering\small
\caption{Classes of bundles for the divider. We round the weak bundles
first, the medium bundles second and the high bundles last.}
\label{tab:mms}
\smallskip
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccl@{}}
\toprule
Class & Value at least & Available & Required & Representation\\
\midrule
High & $1.95$ & $h$ & $h$ & Pairs and bounded lists\\
Medium & $1+\eta$ & $M$ & $L$ & Bounded lists\\
Weak (if $u>0$) & $1+\delta$ & $N$ & $u$ & Subsets of actual items\\
\bottomrule
\end{tabular*}
\end{table}

\topic{Assignments in a fixed order}
A \emph{chain} is an ordered list of items. A request specifies a deadline
and can be assigned to any position up to and including this deadline.
We will use both chains of unit items and chains in which the supply
of an item is divisible. By Lemma~\ref{lem:prefix}, it suffices to
check the cumulative demand against the supply in every prefix. The
same condition suffices for divisible supplies by processing the
deadlines in increasing order.

When two families of requests share a chain, we would like to fill
one family without using up positions needed by the other.
For unit items let $A(k)$ count initially available positions through
$k$, allowing holes from earlier assignments. Write $D(k)$ for demand
due through $k$ and assume $D(k)\le A(k)$. Process deadlines in increasing
order, taking the \emph{latest} available position at or before each
deadline. Write $U(k)$ for actual consumption through $k$ in this step.
After the assignment, fix $k$ and let $\ell+1$ be the first unused
available position strictly after $k$. If there is no such position,
let $\ell$ be the last position of the chain. Then
\begin{equation}\label{mms:latest}
            U(k)=D(\ell)-\bigl(A(\ell)-A(k)\bigr).
\end{equation}
Indeed all initially available positions in $(k,\ell]$ were used. No
request with deadline beyond $\ell$ could use the first $\ell$ positions,
since position $\ell+1$ would have been available.

This identity has two useful consequences. If all positions were
available, $A(k)=k$, and $D\le F$ for a cumulative fractional supply
$F$ with increments at most one, then $U(k)\le F(\ell)-(\ell-k)\le F(k)$.
If some items are unavailable and $D+G\le A$ for a further nondecreasing
demand $G$, we still have
\[
           A(k)-U(k)=A(\ell)-D(\ell)\ge G(\ell)\ge G(k).
\]
Thus assigning the requests counted by $D$ preserves the feasibility
of all requests counted by $G$.

\topic{Item types}
We distinguish the \emph{credit} of a request, a lower bound on the
value it delivers, from its \emph{size charge}, the capacity set aside
to fill it. The following choices give the high and medium bundles
descriptions of bounded length.
Put $a=\eta/100$, $\lambda=a/8$, and $\sigma=\sqrt\delta$.
All are rational. Items with $p_j\ge\lambda$ are called ordinary items.
Partition their values into geometric intervals of ratio $1+a$, starting
at $\lambda$, split also at $1/2$. Value intervals include their lower
endpoint and exclude their upper endpoint. Separate small and large anchors, and
split small anchors further by $\ceil{1000s_j}$. Each resulting type
forms a chain of unit items ordered by increasing size. Credit the lower
value endpoint, at least $p_j/(1+a)$. Use the same item index to break
ties in every chain throughout the proof.
The number of ordinary types is a constant for fixed $\eta$.

\topic{The light-item chain}
Items with $p_j<\lambda$ are light. For $\delta^4\le p_j<\lambda$ use
geometric intervals of ratio $1+\sigma$ starting at $\delta^4$ and
credit the lower endpoint $w_j$. For $p_j<\delta^4$ use $w_j=p_j$.
Place all light items on one chain in increasing order of $s_j/w_j$.
The supply of item $j$ on this chain is $w_j$ units of value.

A \emph{token} is a request for $a$ units of credited value on this chain. Its size charge
is $a$ times the ratio $s_j/w_j$ at its deadline. To represent a witness
bundle, list its light items in chain order and divide their credited
mass into consecutive chunks of size $a$, splitting items if necessary.
Ignore the final incomplete chunk. For each full chunk after the first,
create a token whose deadline is the last item of the preceding chunk.
The preceding chunk supplies the token. The size charge is at most
the size of the chunk it represents, since every ratio in that chunk
is at least the ratio at the deadline. Thus the construction
loses less than $2a$ in credited value and never increases total size.
In particular all light tokens have distinct deadlines within a witness
packing, since $w_j<a$. We use the same construction with a different
chunk size for weak bundles.

\topic{Profiles}
A \emph{profile} is a multiset of ordinary unit requests and light tokens, each with its
deadline, credit and size charge. A unit request uses the credit of its
type and the size at its deadline, except for the small pivot below.
The credit of a token is $a$. A medium profile has total charge at most
one and total credit in $[1+.9\eta,3]$. In a high bundle, two anchors
already meet the target. If there is only one anchor we call it the
\emph{pivot} and retain it. This gives four cases.
\begin{enumerate}
\item A \emph{pair} consists of two anchors with total charge at most
one. The two anchors are either both small or one small and one large.
In the latter case we call the pair a \emph{crossing pair}.
\item A profile \emph{without a pivot} has no anchor and total charge
at most one.
\item A profile with a \emph{large pivot} has exactly one anchor, which
is large, and total charge at most one.
\item A profile with a \emph{small pivot} has exactly one anchor, which
is small. Its deadline is the end of its type and its size charge is
$\ceil{1000s_j}/1000$ for any item $j$ of that type. We allow total
charge at most $1.001$, provided that every other request of charge
less than $.01$ has credit at most $.4$.
\end{enumerate}
In the last three cases the total credit must lie in $[1.93,3]$.
We call all requests other than the pivot in these three cases
\emph{flexible}. Each flexible request has credit at most $1/2$.

To see that the witness admits these descriptions, use each ordinary
item as its own deadline except for a small pivot, and apply the chunk
construction to light items. In a high bundle with at least
two anchors keep any two. The size charge of a small pivot increases by
less than $.001$, and the condition on requests of credit above $.4$
holds by the transfer to the medium class in
Section~\ref{mms:scales}. Since $\sigma\le a$, for a bundle of value
at most three the loss from rounding values and grouping light items
is at most $3a+2a$. Hence the required profiles exist. Each request
has credit at least $\lambda$, so every profile contains at most
$B=\ceil{3/\lambda}+2$ requests. They can all be enumerated in
polynomial time.

\topic{Guessing the numbers of profiles}
Guess $h,M,\eta$ and, when $u>0$, also $\delta,N$ as
in~\eqref{mms:scale}. Here and below a guess means that we enumerate
all possibilities and verify the final packing. Guess the numbers of
pairs of two small anchors, crossing pairs, profiles without a pivot,
profiles with a large pivot and, for each small anchor type, profiles
with a small pivot of that type. These counts sum to $h$. No counts
by large pivot type are necessary.

\topic{Short prefixes}
The rounding error in~\eqref{eq:prefix} could exceed the entire
demand of a short prefix. We protect such prefixes by guessing all the
profiles that contribute to them, separately for each of the two
rounding steps.
Take an integer constant $R$ sufficiently large for~\eqref{eq:prefix}
with $C_0=2$, $K'=B$ and $\eps=1/(4B)$, and require $R\ge 4B$.
On each chain form two lists, one of all medium requests and one of all
flexible requests of high profiles. In each list mark the profile copies
containing the first $R$ requests in deadline order, or all requests
if there are fewer. Count each token once. Guess the union of these
marked copies with their complete profiles. There are at most $2R$
times the number of chains such copies. For $M<100$ also mark and
guess all medium copies.

In either list forbid an unmarked copy from requesting a position at
which the cumulative number of marked requests, including that position,
is less than $R$. These restrictions admit the witness even at ties.
Since each marked copy has multiplicity one, every prefix of fractional
request count below $R$ receives only marked requests. We will use this
fact for rounding.

\topic{The linear program}
Use nonnegative multiplicities for all allowed profiles, with $M$ medium
profiles, the guessed high profile counts and multiplicity one for each
designated marked copy. Let $b_j\in[0,1]$ be the fraction of item $j$
reserved for the profiles. For each prefix $I$ require that the combined
demand due in $I$, including pivots and both endpoints of pairs, is at
most
\[
     \sum_{j\in I} b_j \quad\text{on a unit chain},\qquad
     \sum_{j\in I} b_j w_j \quad\text{on the light chain}.
\]
Here each token demands $a$ units of value.

If $u>0$, introduce a variable $x_S\ge0$ for each set $S$ with $s(S)\le1$
and $1+\delta/2\le p(S)\le3$. We call such sets \emph{weak columns}.
We impose the additional constraints
\begin{equation}\label{mms:columns}
        b_j+c_j\le1,\qquad c_j=\sum_{S\ni j}x_S,\qquad
        X=\sum_S x_S\ge N/2 .
\end{equation}
For $u\le0$ use $c_j=0$ and omit the last constraint.
For the correct guesses the witness induces a feasible solution.
Indeed, take $b_j=1$ on the high and medium bundles and zero elsewhere.
The preceding chunks supply all tokens, and the $N$ weak bundles, if
needed, even have value at least $1+\delta$. We next use the slack in
both the value and the number of weak columns to find a solution with
polynomial support.

\subsection{Finding the fractional solution}\label{mms:pricing}

For $u\le0$ the linear program is explicit. Otherwise it can have
exponentially many weak columns. To decide whether a column is cheap
enough to include, we have to control its size, value and price.
Requiring exact optimization would introduce a second knapsack
constraint. Instead we exploit two margins left by the witness.
We can lower the required excess from $\delta$ to $\delta/2$ and
the total weak multiplicity from $N$ to $N/2$. We call the columns
satisfying the original bounds \emph{promised} and those satisfying
the weaker bounds \emph{relaxed}.

\begin{lemma}\label{mms:price}
If the joint LP has a solution using total weak multiplicity $N$ on
columns of value in
$[1+\delta,3]$ and size at most one, one can find a polynomial-support
solution with weak multiplicity at least $N/2$, values in
$[1+\delta/2,3]$ and size at most one, in deterministic polynomial time.
The promised solution may be fractional.
\end{lemma}
\begin{proof}
We search for a certificate that the LP restricted to a short list
of relaxed columns is infeasible. Whenever a proposed certificate
fails a pricing test, we add a column to the list. We will show that
either the stronger promise fails or the final list suffices.

Collect the explicit nonnegative variables into $y$ and all explicit
conditions other than \eqref{mms:columns} into $Ay\ge b$. Write $Wy$ for the vector of
reserved fractions. We enumerate $0\le h,M,N\le m$, since the
witness bundles in these classes are nonempty and disjoint.
Thus $\|y\|_1=h+M+\sum_j b_j\le3m$. Set $R_0=4m+1$.
For any finite list of
relaxed columns, the remaining conditions are
\[
               Wy+\sum_S {\bf1}_S x_S\le{\bf1},\qquad
               \sum_S x_S\ge N/2,\qquad x\ge0.
\]
By Farkas' lemma, infeasibility is equivalent to the existence of
nonnegative $w,\ell,z$
satisfying
\begin{equation}\label{mms:cert}
 A^\top w\le W^\top\ell,\quad
 b^\top w+(N/2)z-{\bf1}^\top\ell\ge1,\quad
       \ell(S)\ge z\quad(\text{listed }S).
\end{equation}
Here $w$ weights the explicit inequalities, $\ell_j$ is the price
of item $j$, and $z$ is the required minimum price of a column.
We write $\ell(S)=\sum_{j\in S}\ell_j$. To allow a full-dimensional
search region whenever an exact certificate exists, we search with the
first right side increased by $\tau{\bf1}$ and the last decreased by
$\tau$, where $\tau=1/[10(R_0+2N+1)]$. Enforce nonnegativity and the
middle inequality exactly.

\topic{A pricing test}
First separate the explicit conditions. For $z>4\tau$ we seek
a relaxed column of price below $z-\tau$. The test must succeed
whenever a promised column has price below $z/2$. Put
$K=\ceil{4m/\delta}$. Use integer item scores $\floor{Kp_j}$ and
costs $\ceil{4m\ell_j/z}$. A zero-one dynamic program stores the
minimum true size for each pair of total score and cost, processing items
one at a time and retaining predecessors. Seek size at most one, score
between $K(1+\delta/2)$ and $5K/2$, and cost at most $3m$.
These ranges are polynomial by \eqref{mms:scale}. Ignore states exceeding either
upper bound and skip any item whose rounded cost exceeds $3m$.
The size coordinate is never rounded.

A set returned has true value between $1+\delta/2$ and $5/2+m/K<3$
and price at most $3z/4<z-\tau$. Use its relaxed inequality as a cut.

If a promised column had price below $z/2$, trim it to a minimal subset
of value at least $1+\delta$. Its value is less than $2+\delta$ since
$p_j<1$. Its rounded score divided by $K$ is at least $1+3\delta/4$,
since $m/K\le\delta/4$. Its rounded cost is at most $3m$ because
the unrounded cost is below $2m$ and rounding adds at most $m$.
Thus the test would find a cut.

\topic{Recovering a polynomial list of columns}
If the test finds no cut, all promised columns have price at least
$z/2$. When $z\le4\tau$, skip pricing and use the universal lower bound
$z/2-2\tau\le0$. In either case a promised solution of total weak mass
$N$ would give
\[
 \begin{aligned}
 b^\top w+(N/2)z-{\bf1}^\top\ell
 &\le y^\top W^\top\ell+\tau R_0+(N/2)z-{\bf1}^\top\ell\\
 &\le \tau R_0+(N/2)z-\sum_S x_S\ell(S)\\
 &\le \tau R_0+2N\tau<1 .
 \end{aligned}
\]
Here the second inequality uses the item supply constraints and
$\ell\ge0$, and the third uses the lower bound $z/2-2\tau$ on every
promised column price. Thus a center passing the explicit tests and yielding no cut rules out
the stronger promise. We may reject this branch even if its relaxed
primal would have been feasible.

Run the rational ellipsoid feasibility method~\cite{gls} with the
preceding cuts and record every column used.
The following volume argument justifies recovery even when the exact
certificate region has empty interior. Let $D$ be the dimension of
$(w,\ell,z)$. All possible exact rows in \eqref{mms:cert} have a uniform polynomial
bound on bit length, independent of the chosen columns. The bounds $U$
and $D_0$ below can be computed before pricing, since every column row
has only coefficients in $\{-1,0,1\}$.

If the primal on the recorded columns were infeasible, there would be
an exact certificate with the middle right side two, by scaling.
It can be taken of norm at most $2^{\mathrm{poly}(\mathcal L)}$, where
$\mathcal L$ is the input length of the explicit system. Indeed, the
nonnegative certificate polyhedron is pointed. Clear denominators in
each row, bound all resulting entries and right sides by $U\ge2$, and
apply Cramer's rule to $D$ independent tight rows. One may take the
norm bound $D\cdot D!\,U^D$.

Let $D_0\ge1$ bound the absolute row sums of the unscaled inequalities,
including the objective row. Increase every certificate coordinate by
$\kappa=\tau/[8(1+D_0)]$. The Euclidean ball of radius $\kappa/2$ about
the new point satisfies all explicit and recorded relaxed constraints.
Nonnegativity holds by the shift, each row changes by at most
$3D_0\kappa/2$, and the objective has one unit of slack.

Start with a ball of radius $R_{\rm out}=D\cdot D!\,U^D+2D+1$ about zero. Each
separating cut retains the ball just described if that certificate
exists for the final recorded list. Indeed, every cut made earlier
used either an explicit row or a column in that final list. The
ball need not satisfy any inequality for an unseen column.
The rational central-cut method
uses centers of polynomial bit length and after
$O(D^2\log(2R_{\rm out}/\kappa))$ cuts yields volume below that of
a ball of radius $\kappa/2$. This is a contradiction. Unless the branch was
rejected, the recorded finite primal is feasible. Solve it by rational
linear programming. All cuts come from explicit rational rows or item
incidences, irrespective of the bit lengths of the temporary prices.
\end{proof}

\subsection{Selecting and assigning weak bundles}\label{mms:weak}

We must turn the fractional weak columns into $u$ disjoint bundles
of value at least one. If $u\le0$ we skip this step. The difficulty
is that each column can afford a loss of only $\delta/2$, and the
other profiles still need their shares of the same items.
We first isolate a rounding tool that applies both here and in
Section~\ref{mms:round}. It lets us assign sufficiently light items
fractionally until the last step. The additive loss below is the
same as in Chen et al.~\cite[Lemma~22]{chen}. Their equations
(12)--(13) require each item to be fully assigned. Our supply
constraints allow unused items both before and after rounding,
so we give a direct proof for this version.

\begin{lemma}[Rounding light items]\label{mms:light}
Suppose that each item has value at most $\Delta$. Given a fractional
assignment satisfying the item supply constraints and all knapsack
capacities, we can find an integral assignment that respects these
constraints and decreases the value of each knapsack by at most
$2\Delta$ in deterministic polynomial time. Items may remain unused.
\end{lemma}
\begin{proof}
We keep all commitments integral and close a knapsack early only
when its remaining requirement is small. Each variable $x_{ij}$
denotes a fraction of a whole item, so
$\sum_i x_{ij}\le1$ for every item $j$. Take the initial fractional
value of each knapsack as its requirement.
At the start of each iteration remove knapsacks whose remaining requirement
is nonpositive, freeing their uncommitted fractions. If any knapsacks remain,
compute a vertex of the residual LP that enforces the remaining value
requirements, item supply constraints and capacities. Fix zeros permanently.
If there are unit entries, commit them, update capacities and requirements,
remove the assigned items and restart the iteration. These operations
preserve feasibility by restriction. We recompute a vertex after each
iteration since deleting a knapsack need not preserve vertexhood.

If no unit entry is present, all positive entries at the current vertex are strictly
fractional. Let $e$ count them, $t$ the tight item rows and $b$ the knapsacks.
Then $e\le t+2b$ by rank. Each tight item has at least two entries
summing to one. Writing $x_{ij}$ for the fraction of item $j$ assigned
to knapsack $i$, we have $\sum(1-x_{ij})\ge t$ over the positive entries.
Thus $\sum x_{ij}\le e-t\le2b$. Some knapsack has remaining fractional
mass at most two. Close it with just its committed items. Its remaining
requirement was at most $2\Delta$. Restart with the other knapsacks. Each
iteration removes an item or a knapsack, so the number of LP calls is polynomial.
\end{proof}
An item exceeding a residual capacity may appear fractionally. We keep
such edges in this LP. An entry equal to one automatically fits.

For the remainder of this step assume $u>0$.
By~\eqref{mms:scale} and~\eqref{mms:columns},
$X\ge u\delta^{-3/4}/2$. We will assign $u$ weak bundles so that the
remaining items in each prefix $I$ of the original chains have supply
at least $\sum_{j\in I}b_j$ or $\sum_{j\in I}w_jb_j$, respectively.
We refine the chains so that moving an item earlier in its chain
costs little value. Even this loss could exceed $\delta/2$ if many
items moved. We will arrange that only items requested more than once
can move, and bound their total value in each selected column.

\topic{Unit chains for the weak step}
Use a common geometric grid of ratio $1+\sigma$ from $\delta^4$ up to
one. Intersect its intervals with each ordinary type. Below $\lambda$,
use the same grid as for the light credits of Section~\ref{mms:lp}.
Each resulting class is a chain by increasing
size. For each item in one of these chains, a column containing it makes a
request with deadline equal to the item's position.
The available fractional supply through position $k$ is $F(k)=\sum_{j\le k}c_j$
within that chain. Since $c_j$ is the column load, aggregate LP demand
equals $F(k)$. Within a class all values differ by a factor at most
$1+\sigma$.

\topic{A mass chain for the smallest items}
For $p_j<\delta^4$, order by $s_j/p_j$ and use mass $p_j$.
Write $F(k)=\sum_{j\le k}p_jc_j$. Within each column use the chunk
construction of Section~\ref{mms:lp}, now with chunk size $d=\delta/32$.
The tokens lose less than $2d$ in value and fit within the original
size charge. Aggregate LP token mass through any prefix is at most
$F(k)$, since each token is backed by its preceding chunk.

Call the refined unit chains and the mass chain the \emph{weak chains}.
Write $D_S(k)$ for a column's demand in one weak chain through $k$,
measured in items or in mass as appropriate. The supply functions $F$
are always computed from the original LP, before any filtering.

\begin{lemma}\label{mms:sample}
One can deterministically select $u$ column copies in polynomial time
so that on every weak prefix their aggregate demand is at most $F/2$.
In each selected column, the total original value of items of value at
least $\delta^4$ that also appear in another selected column is at most
$\sigma/8$.
\end{lemma}
\begin{proof}
We first remove columns that alone would consume too much of some
prefix. From what remains we sample twice as many columns as we need.
We then discard those involved in a prefix overflow or a costly
duplication of items. The estimates below will also let us make all
choices deterministically.

\emph{Filtering the support.}
Put $A=\log_2(1/\delta)\ge512$. There are at most
$2^{20} A\delta^{-1/2}$ weak chains. Indeed the geometric subdivision
of $[\delta^4,1]$ takes at most $1+8A/\sigma$ intervals using
$\log(1+x)\ge x/2$ for the natural logarithm. Refining the ordinary
types can be done by superimposing boundaries and splitting at the
at most 501 small-anchor size classes. The ordinary value boundaries
number at most $2+2\log(1/\lambda)/a$, with $\eta^{-1}\le\delta^{-1/8}$.
Together these bounds give the stated estimate.

Remove from sampling any column for which some prefix has
$D_S(k)>F(k)/128$. In a chain let $z=1$ for unit items and $z=d$ for
mass. Before $F$ reaches $z$, columns making any request have total LP
multiplicity at most one, by testing the last such prefix. On prefixes
with $F\in[t,2t)$ a removed column must have demand greater than
$t/128$ by the last such prefix. Since aggregate demand there is
less than $2t$, the removed multiplicity in this range is at most 256.
Use dyadic ranges from $z$ up to $384\delta^{-4}$ for unit chains or
384 for mass. Above these bounds no removal is needed, since a column
has value at most three. There are at most $5A$ ranges per chain. Total
removed multiplicity is at most
\[
          2^{32} A^2\delta^{-1/2}\le X/2 .
\]
The last inequality follows from $2^{34} A^2\le2^{A/4}$ for $A\ge512$.
Write $X'\ge X/2$ for the remaining mass.

\emph{Bounding the number of discarded copies.}
Draw $q=2u$ independent copies with replacement, proportionally to
the remaining multiplicities.
Fix one draw and condition on its column. Mark it for removal if the
total demand of the $q$ draws exceeds $F/2$ at any of its request
deadlines, or its duplicated value exceeds $\sigma/8$. For one such
deadline $F>0$. Each other draw $\ell$ contributes $Y_\ell=D_{S_\ell}/F$
at that prefix, with $0\le Y_\ell\le1/128$ and $\E Y_\ell\le1/X'$.
The conditioned draw itself contributes at most $1/128$ in normalized
units. Overflow therefore implies $\sum_\ell Y_\ell>1/4$.
An upper bound on its indicator is
\begin{equation}\label{mms:mom}
                  8^8\sum_{\ell_1,\ldots,\ell_8\ {\rm distinct}}
                         \prod_{i=1}^8 Y_{\ell_i},
\end{equation}
where tuples are ordered and exclude the conditioned draw. Indeed, at
each of eight successive choices the sum over still unused indices
exceeds $1/8$ if there is overflow.

By independence the expectation in \eqref{mms:mom} is at most $(8q/X')^8$.
There are at most $3\delta^{-4}+3/d\le100\delta^{-4}$ deadlines in one
column. For duplication, an upper bound on the indicator is $8/\sigma$
times the sum, over all other draws, of the value of shared unit items.
Each such item occurs with probability at most $1/X'$ in another draw.
The expected sum of both upper bounds for one draw is at most
\[
 100\delta^{-4}(8q/X')^8+\frac{24q}{\sigma X'}
 \ \le\ 100\cdot64^8\delta^2+192\delta^{1/4}<1/2 ,
\]
since $q/X'\le8\delta^{3/4}$.

\emph{Making the selection deterministic.}
Sum the bounds on the indicators over all $2u$ draws. Every term
depends on at most nine draws, including the one determining the deadline.
With polynomial support, conditional expectations are computable exactly
by enumerating those choices. Fix each draw to a choice that does not
increase the conditional expectation. The final sum is less than $u$,
so more than $u$ unmarked copies remain.

Keep any $u$. At every surviving deadline the original sampled demand
was at most $F/2$. For any other prefix shorten it to its last surviving
request. Demand is unchanged and supply can only decrease. This proves
the prefix claim. Discarding draws also cannot create duplicates.
\end{proof}

\begin{claim}[Supply after assigning weak bundles]\label{clm:weak}
For $u>0$, the columns selected by Lemma~\ref{mms:sample} yield
$u$ disjoint feasible bundles worth at least one each. Every original
prefix $I$ retains supply at least $\sum_{j\in I}b_j$ on a unit
chain or $\sum_{j\in I}w_jb_j$ on the light chain.
\end{claim}
\begin{proof}
\emph{Assigning the selected columns.}
Process each weak unit chain by the latest-position rule
of~\eqref{mms:latest}. The first occurrence of each named
item receives that very item, since earlier deadlines could not have used
it. Only duplicate occurrences can be moved to earlier positions. They
lose at most a $\sigma$ fraction of their original value, so the loss per
column is at most $\sigma^2/8=\delta/8$. Consumption through every prefix
is at most $F$ by \eqref{mms:latest}.

On the mass chain we must round the fractional supply \emph{down}
to a reserve of whole items, so that even unused portions cannot
interfere with the other profiles. Upon scanning item
$j$, include it if the current gap between $F$ and reserved mass, after
adding $p_jc_j$ to $F$, reaches $p_j$. Starting at zero, the gap stays
in $[0,\delta^4)$, since including an item cannot increase the previous
gap. At a prefix with a selected token, $F\ge2d$, so reserved mass
exceeds $F-\delta^4\ge F/2$. Fill the tokens fractionally from the reserve.
Apply Lemma~\ref{mms:light} with $\Delta=\delta^4$ within the capacities
left after the unit assignments. Subtracting the losses from chunking,
moving duplicate items and rounding the mass assignment, in that order,
we obtain value at least
\[
             1+\delta/2-2d-\delta/8-2\delta^4>1
\]
in every selected bundle.

\emph{Checking the shared supply.}
Set aside all items reserved on the mass chain, including unused ones.
Each ordinary prefix is a
union of prefixes of weak unit chains. Each light prefix, on items
$p_j\ge\delta^4$, intersects a weak chain in a size prefix with constant
credit $w_j$, since within such a chain the order by $s_j/w_j$ agrees
with the order by $s_j$ including all ties. Below $\delta^4$ it is a mass-chain prefix with credit $p_j$.
Thus consumption on every original prefix is at most the corresponding
sum of $c_j$ or $w_jc_j$. By~\eqref{mms:columns}, the residual supply in
each prefix suffices for the high and medium profiles.
\end{proof}

\subsection{Rounding the medium and high profiles}\label{mms:round}

We now have the supply reserved for high and medium profiles in each
prefix, whether or not we needed weak bundles. We first select $L$
of the $M$ medium profiles and assign their anchors. We must then
preserve the full count $h$ of high profiles. Two issues arise.
Selecting a large pivot can take away the only possible partner of a
small anchor in a crossing pair. We protect these pairs by imposing
upper bounds on the number of large pivots chosen in each size prefix.
Rounding can also create excess demand for nonanchors. Here we use
the freedom to delete one flexible request per high profile.

\topic{Rounding subject to laminar constraints}
In both rounding steps we apply Lemma~\ref{lem:round} to variables in
$[0,1]$ with integral lower and upper bounds on sums over a
\emph{laminar} family of sets. This means any two sets are disjoint
or one contains the other. We use the tight-set counting argument
of B\'erczi et al.~\cite[Section~5]{berczi} to check the face bound.
To this end,
take a point in the relative interior of a face of
dimension $d$. Suppose $f$ coordinates vary on the face. They are all
strictly fractional. To see that the polytope is integral and that
$f\le2d$, consider first all $f'$ strictly fractional coordinates,
including any fixed ones. Delete integral coordinates from the tight
sets and adjust their right sides. Subtract from each tight set its
maximal proper tight subsets, ignoring duplicates. The nonempty
differences are disjoint and have integral sums, so each contains at
least two fractional coordinates. Thus the rank on those $f'$ coordinates
is at most $f'/2$. As the tight constraints define the face, $d\ge f'/2$.
In particular every vertex is integral and $f\le2d$. Linear optimization
is polynomial since the constraints are explicit.

Split positive multiplicities into variables bounded by one, with a
single variable for each marked copy. Use only profiles in the support.
Each copy contributes at most $B$ entries to the orders of the requests.
Consequently~\eqref{eq:prefix} applies with the choice of $R$ in
Section~\ref{mms:lp}. Let $D$ be the original LP request count in a prefix
of one list, and suppose we start rounding with count $\rho D$ for
$\rho\le1$. If $D\ge R$, the rounded count $U$ satisfies
\begin{equation}\label{mms:bound}
                 U\le \rho D+\frac{\max\{R,\rho D\}}{4B}
                   \le \left(\rho+\frac{1}{4B}\right)D .
\end{equation}
If $D<R$, we have $U\le D$ because the prefix contains only marked
requests and no marked copy can be selected twice. Here a token counts
as one request.

\topic{Medium profiles}
If $M<100$, retain all $L=M$ guessed copies. Otherwise multiply all
medium multiplicities, including those of marked copies, by
$\rho=L/M\le .99$ and round with the total number of copies fixed at
$L$. Since $B\ge25$, \eqref{mms:bound} gives $U\le D$ on every long
prefix as well. Assign the anchor requests by the latest available
positions in each chain. By~\eqref{mms:latest}, every prefix retains
sufficient supply for the fractional high anchor requests. We postpone
the assignment of all other medium requests.

\topic{Reserving pivots}
We can fix the marked large pivots and all small pivots before
choosing the remaining high profiles. Each remaining unit chain has
enough supply to realize all high anchor
requests fractionally. Fix the marked large pivots to actual items using
\eqref{mms:latest} in each type, so their profiles remain whole. The requests are
integral and the residual prefix
inequalities still hold for all other uses. In every small anchor type
reserve the specified number of small pivots from the largest remaining
items. These requests all end at the end of the type. The same prefix
argument leaves the pair requests feasible. All small pivots in a
given type are interchangeable at the rounded size charge.

Fractionally assign the remaining high anchor requests to the remaining
items within their type deadlines. When a large pivot is assigned by
fractions, split its profile multiplicity accordingly, retaining its
original charge, credit and flexible deadlines. For a pair profile, couple
the assignments of its two endpoints in any way preserving the marginals,
for example by their normalized product. Every crossing pair so obtained
fits, since both endpoint sizes can only decrease. Only the total small
item consumption matters for a small--small pair. This fractional argument
does not require two copies of a physical item in the final packing.

\topic{Crossing pairs}
Let $q$ be the number of crossing pairs, and $q_0$ the number of small--small
pairs. After small pivots are reserved at least $q+2q_0$ small anchors remain.
Choose the $q$ smallest across all types for the crossing pairs. Each chosen
size $x$ needs a large partner of size at most $1-x$. For each such cutoff $t$,
the number of deadlines at most $t$ equals
\[
        D_\times(t)=\max\{0,q-\#\{\text{remaining small anchors of size }<1-t\}\}.
\]
Any fractional realization of $q$ crossing pairs uses at least this much
large mass of size at most $t$. Indeed, any larger partner requires a small
anchor of size strictly less than $1-t$. This also handles size ties.

Let $J(t)$ count large anchors through $t$ after medium and marked large
pivot assignments. For the remaining large-pivot variables $y$, each
attached to a physical item $j(y)$, impose
\begin{equation}\label{mms:cross}
       \sum_{y:\,s_{j(y)}\le t}y\le J(t)-D_\times(t).
\end{equation}
Indeed, each selected large pivot through $t$ leaves one fewer
potential partner for the $D_\times(t)$ pairs requiring a large item
of size at most $t$. The fractional assignment just constructed
satisfies \eqref{mms:cross} and the bound
of one on the total attached to each item. Both kinds of sets are laminar
in the single order of large items by size, irrespective of value type.

\topic{High profiles}
Keep the marked high profiles fixed. For unmarked profiles other than
pairs impose the residual integral totals for profiles without pivots,
for each small pivot type and for all large pivots together. These sets
remain laminar with~\eqref{mms:cross} and the per-item bounds. Round
these variables as above, now counting flexible requests. Splitting
the profiles by their large pivots preserves all fractional counts of
flexible requests. Thus~\eqref{mms:bound} applies with $\rho=1$, including
the contributions of the fixed profiles.

The selected large pivots are distinct. By~\eqref{mms:cross}, unused
large items can be assigned to the $q$ crossing pairs by prefix matching.
Use any $2q_0$ other small anchors to form the remaining pairs. Each
pair fits and has value at least one. Assign the reserved small pivots
to the selected profiles within each type.

\topic{Flexible requests}
All anchors are now assigned. The remaining demands of the high
profiles are flexible. For a long prefix,~\eqref{mms:bound} allows
an excess of $D/(4B)$ requests. We remove this excess simultaneously
from all chains. Apply Lemma~\ref{lem:delete} with $K=B$ to the flexible requests in
all chains, including those of the marked copies. Every high profile
other than a pair can lose any one flexible request, whose credit is
at most $.5$. For a prefix of $U$ rounded flexible requests there remain at
most $U-\floor{U/B}$ requests. This is at most $D$ for $D<R$. For
$D\ge R$, \eqref{mms:bound} gives
\[
             U-\floor{U/B}
                \le (1-1/B)(1+1/(4B))D+1\le D .
\]

\topic{Restoring feasibility for small pivots}
After this deletion each nonpair high profile has credit at least $1.43$.
Only a small pivot can cause overflow, since its charge was rounded up
to the end of its size class. If the charge still exceeds one,
the first deletion, if any, removed less than $.001$ of size and hence
at most $.4$ of credit by the small-pivot condition.
Remaining credit is at least $1.53$, and nonpivot
charge exceeds $.5$. Drop any nonpivot request of charge at least $.001$
if one exists. Otherwise form 100 disjoint groups of nonpivot requests
by accumulating charge to $.001$ each. Each group costs less than $.002$
of size, so there is enough charge. Drop the group of least credit, at
most $3/100$. Either way the charge now fits and credit is at least $1.03$.

\topic{Filling the remaining requests}
On each nonanchor chain, selected medium and surviving high counts together
are at most their original LP prefix counts. Assign ordinary items integrally
by deadline. For light tokens assign mass fractionally, using items of
no larger size per unit of credit than the deadline. This respects each
profile's residual capacity. In the fractional assignment, $v$ units of
credit taken from light item $j$ mean a fraction $v/w_j$ of that item.
Use one knapsack per profile needing tokens, its residual size bound, and
its total token credit as value requirement. Lemma~\ref{mms:light}
makes these assignments integral at a loss of at most $2\lambda$ per
profile, as actual values dominate credits. Since
$2\lambda<.9\eta$ and $2\lambda<.03$, all reach value one.

\subsection{Proof of the residual packing lemma}\label{mms:end}

\begin{proof}[Proof of Lemma~\ref{mms:pack}]
After removing the singletons, enumerate the scales, counts, profiles
and marked copies of Sections~\ref{mms:scales} and~\ref{mms:lp}. Reject
inconsistent guesses, including those violating~\eqref{mms:scale} when
$u>0$. Solve the linear program directly if $u\le0$, and otherwise
apply Lemma~\ref{mms:price}. For each solution obtained, first select
and assign the weak bundles as in Section~\ref{mms:weak}. Then round
the medium profiles, assign their anchors, reserve the pivots and
complete the high and medium bundles as in Section~\ref{mms:round}.
Check the number, disjointness, sizes and actual values of the bundles
and return the required number together with the singletons. If all
guesses fail, report failure.

For any witness to~\eqref{mms:promise}, the construction in
Section~\ref{mms:scales} gives a choice of the parameters satisfying
the stronger promise of Lemma~\ref{mms:price} whenever weak bundles
are needed. Claim~\ref{clm:weak} preserves the required prefix
supplies when $u>0$. For $u\le0$ no item is set aside for weak
bundles. The rounding in Section~\ref{mms:round}
therefore yields $h$ high and $L$ medium bundles, bringing the total
to $h+L+\max\{u,0\}\ge r$ for the residual instance.

The enumeration uses only the coarse chains. There are $100$
choices of $\eta$. For each choice, the number of
ordinary types, the bound $B$ on the number of requests and the bound
on the number of marked copies are constants. Each profile specifies
at most $B$ deadlines in lists of length at most $m$. The light items
use a single chain for the enumeration. The finer chains needed for
weak bundles are never used for guessing marked copies.
By~\eqref{mms:scale} there are $O(1+\log m)$ choices of $\delta$, and
$\delta^{-1}$ is polynomially bounded whenever $u>0$. All LP solutions,
geometric grids and conditional expectations have polynomial bit length.
In the iterative rounding of Lemma~\ref{mms:light} the right sides are
the initial ones less the contributions of committed items. Thus the
algorithm is polynomial in the binary input length, although the
absolute constants in the degree are large. In particular, the
algorithm uses no lower bound on the smallest positive excess of a
witness bundle. When weak bundles are needed, the number of items
itself bounds the resolution required to find enough of them.
\end{proof}

%% file: ai-use.tex
\pdfbookmark[1]{Declaration of Generative AI Use}{aiuse}
\section*{Declaration of Generative AI Use}
The authors used Astra 6.3 to help develop the approximation algorithms.
They used OpenAI's Codex to check intermediate arguments and numerical
bounds, test small instances, and search the literature. Codex also
helped organize the proofs and revise the \LaTeX{} manuscript.

%% file: main.bbl
\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt plus .5pt}
\setlength{\parskip}{0pt}

\bibitem{envy}
E.~Aigner-Horev and E.~Segal-Halevi.
\href{https://doi.org/10.1016/j.ins.2021.11.059}{Envy-free matchings in bipartite graphs and their applications to fair division}.
\emph{Information Sciences}, 587:164--187, 2022.
\href{https://arxiv.org/abs/1901.09527v6}{Corrected version, arXiv:1901.09527v6}.

\bibitem{azar}
Y.~Azar and L.~Epstein.
\href{https://doi.org/10.1007/BFb0053962}{Approximation schemes for covering and scheduling in related machines}.
In \emph{APPROX 1998}, LNCS 1444, pages 39--47, 1998.

\bibitem{bansal}
N.~Bansal and M.~Sviridenko.
\href{https://doi.org/10.1145/1132516.1132522}{The Santa Claus problem}.
In \emph{STOC 2006}, pages 31--40, 2006.

\bibitem{behrend}
R.~E.~Behrend.
\href{https://doi.org/10.1016/j.laa.2013.10.001}{Fractional perfect $b$-matching polytopes I: General theory}.
\emph{Linear Algebra and its Applications}, 439(12):3822--3858, 2013. \href{https://arxiv.org/abs/1301.7356}{Preprint, arXiv:1301.7356}.

\bibitem{berczi}
K.~B\'erczi, A.~Berger, M.~Mnich, and R.~Vincze.
\href{https://arxiv.org/abs/1911.09890}{Degree-bounded generalized polymatroids and approximating the metric many-visits TSP}.
Preprint, arXiv:1911.09890, 2019.

\bibitem{biswas}
A.~Biswas and S.~Barman.
\href{https://doi.org/10.24963/ijcai.2018/13}{Fair division under cardinality constraints}.
In \emph{IJCAI 2018}, pages 91--97, 2018.

\bibitem{budish}
E.~Budish.
\href{https://doi.org/10.1086/664613}{The combinatorial assignment problem: Approximate competitive equilibrium from equal incomes}.
\emph{Journal of Political Economy}, 119(6):1061--1103, 2011.

\bibitem{caprara}
A.~Caprara, H.~Kellerer, and U.~Pferschy.
\href{https://doi.org/10.1137/S1052623498348481}{The multiple subset sum problem}.
\emph{SIAM Journal on Optimization}, 11(2):308--319, 2000.

\bibitem{capraraDiff}
A.~Caprara, H.~Kellerer, and U.~Pferschy.
\href{https://doi.org/10.1016/S0020-0190(00)00010-7}{A PTAS for the multiple subset sum problem with different knapsack capacities}.
\emph{Information Processing Letters}, 73(3--4):111--118, 2000.

\bibitem{chakrabarty}
D.~Chakrabarty, J.~Chuzhoy, and S.~Khanna.
\href{https://doi.org/10.1109/FOCS.2009.51}{On allocating goods to maximize fairness}.
In \emph{FOCS 2009}, pages 107--116, 2009.

\bibitem{chekuri}
C.~Chekuri and S.~Khanna.
\href{https://doi.org/10.1137/S0097539700382820}{A polynomial time approximation scheme for the multiple knapsack problem}.
\emph{SIAM Journal on Computing}, 35(3):713--728, 2005.

\bibitem{chen}
L.~Chen, T.~Hu, Y.~Mao, Y.~Chen, L.~Mei, A.~Zhang, G.~Chen, and G.~Zhang.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2026.60}{Near-tight approximation algorithms for bottleneck multiple knapsack problems}.
In \emph{53rd International Colloquium on Automata, Languages, and Programming (ICALP 2026)}, volume 374 of LIPIcs, pages 60:1--60:19, 2026.
\href{https://arxiv.org/abs/2605.05233}{Full version, arXiv:2605.05233}.

\bibitem{deng}
B.~Deng and W.~Li.
\href{https://doi.org/10.1007/s11590-024-02145-6}{The budgeted maximin share allocation problem}.
\emph{Optimization Letters}, 19(5):955--968, 2025.
For the hardness construction, see also
\href{https://www.researchsquare.com/article/rs-3333303/v1}{Theorem~4 of the 2023 preprint}.

\bibitem{edmonds}
J.~Edmonds.
\href{https://nvlpubs.nist.gov/nistpubs/jres/69B/jresv69Bn1-2p125_A1b.pdf}{Maximum matching and a polyhedron with 0,1-vertices}.
\emph{Journal of Research of the National Bureau of Standards, Section B},
69B(1--2):125--130, 1965.

\bibitem{friesen}
D.~K.~Friesen and M.~A.~Langston.
\href{https://doi.org/10.1007/BF01934179}{Bin packing: On optimizing the number of pieces packed}.
\emph{BIT}, 27(2):148--156, 1987.

\bibitem{gourves}
L.~Gourvès and J.~Monnot.
\href{https://doi.org/10.1016/j.tcs.2018.05.018}{On maximin share allocations in matroids}.
\emph{Theoretical Computer Science}, 754:50--64, 2019.

\bibitem{gls}
M.~Gr\"otschel, L.~Lov\'asz, and A.~Schrijver.
\href{https://doi.org/10.1007/978-3-642-78240-4}{\emph{Geometric Algorithms and Combinatorial Optimization}}.
Springer, second edition, 1993.

\bibitem{hall}
P.~Hall.
\href{https://doi.org/10.1112/jlms/s1-10.37.26}{On representatives of subsets}.
\emph{Journal of the London Mathematical Society}, s1-10(1):26--30, 1935.

\bibitem{hochbaum}
D.~S.~Hochbaum and D.~B.~Shmoys.
\href{https://doi.org/10.1145/7531.7535}{Using dual approximation algorithms for scheduling problems: Theoretical and practical results}.
\emph{Journal of the ACM}, 34(1):144--162, 1987.

\bibitem{hu}
T.~Hu, L.~Mei, Z.~Wang, and G.~Zhang.
\href{https://doi.org/10.1016/j.tcs.2026.116036}{Nearly tight bounds on the price of fairness for indivisible items under budget constraints}.
\emph{Theoretical Computer Science}, 1080:116036, 2026.

\bibitem{huEF}
T.~Hu, L.~Mei, and G.~Zhang.
\href{https://arxiv.org/abs/2611.12740}{Computing EF1 allocations under budget constraints in polynomial time}.
Preprint, arXiv:2611.12740, 2026.

\bibitem{hummel}
H.~Hummel.
\href{https://doi.org/10.1145/3727149}{Maximin shares in hereditary set systems}.
\emph{ACM Transactions on Economics and Computation}, 13(3):12:1--12:33, 2025.
\href{https://arxiv.org/abs/2404.11582}{Preprint, arXiv:2404.11582}.

\bibitem{hummelCard}
H.~Hummel and M.~L.~Hetland.
\href{https://doi.org/10.1007/s10458-026-09731-1}{Maximin shares under cardinality constraints}.
\emph{Autonomous Agents and Multi-Agent Systems}, 40:9, 2026.

\bibitem{jansen}
K.~Jansen.
\href{https://doi.org/10.1137/080731207}{Parameterized approximation scheme for the multiple knapsack problem}.
\emph{SIAM Journal on Computing}, 39(4):1392--1412, 2009.

\bibitem{jansenFast}
K.~Jansen.
\href{https://doi.org/10.1007/978-3-642-27660-6_26}{A fast approximation scheme for the multiple knapsack problem}.
In \emph{SOFSEM 2012}, LNCS 7147, pages 313--324, 2012.

\bibitem{kellerer}
H.~Kellerer.
\href{https://doi.org/10.1007/978-3-540-48413-4_6}{A polynomial time approximation scheme for the multiple knapsack problem}.
In \emph{RANDOM--APPROX 1999}, LNCS 1671, pages 51--62, 1999.

\bibitem{kripner}
M.~Kripner, V.~Rozho\v{n}, R.~\v{S}\'amal, M.~\v{S}indel\'a\v{r}, and A.~Z\'ame\v{c}n\'ik.
\href{https://hexagonmath.org/pdf/2611.00054v1}{The exact one-half threshold for arbitrary-capacity bottleneck multiple subset sum}.
Preprint, Hexagon 2611.00054v1, 2026.

\bibitem{woeginger}
G.~J.~Woeginger.
\href{https://doi.org/10.1016/S0167-6377(96)00055-7}{A polynomial-time approximation scheme for maximizing the minimum machine completion time}.
\emph{Operations Research Letters}, 20(4):149--154, 1997.

\bibitem{wu}
X.~Wu, B.~Li, and J.~Gan.
\href{https://doi.org/10.24963/ijcai.2021/65}{Budget-feasible maximum Nash social welfare is almost envy-free}.
In \emph{IJCAI 2021}, pages 465--471, 2021.

\end{thebibliography}
\endgroup
